\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,longtable,array,geometry,xcolor,calc,hyperref,enumitem}
\newcommand{\latinfont}{\rmfamily}
\hypersetup{colorlinks=true,allcolors=black,breaklinks=true,pdftitle={Existence of circulant Butson-Hadamard matrices},pdfauthor={Xi Ge, Xiaodong Niu, Zihong Tian}}

\theoremstyle{definition}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{definition}[theorem]{Definition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{remark}{Remark}

\newcommand{\CBH}{\operatorname{CBH}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\OO}{\mathcal O}
\newcommand{\Nrm}{\mathcal N}
\newcommand{\meantr}{\mathcal T}
\newcommand{\QQ}{\mathbb Q}

\newcommand{\SzoName}{{\latinfont Sz\"oll\H{o}si}}

\providecommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}
\newcommand{\studycode}{}

\newcommand{\sect}[2]{\par\smallskip}

\definecolor{ink}{HTML}{000000}
\definecolor{sea}{HTML}{000000}
\definecolor{navy}{HTML}{000000}
\definecolor{teal}{HTML}{000000}
\definecolor{graytext}{HTML}{000000}

\providecommand{\C}{\mathbb C}
\providecommand{\oo}{\mathcal O}

\begin{document}
\begin{center}
{\LARGE\bfseries Existence of Circulant Butson--Hadamard Matrices\par}
\vspace{0.85em}
{\large Xi Ge\qquad Xiaodong Niu\qquad Zihong Tian\par}
\end{center}
\begin{abstract}
Circulant Butson--Hadamard matrices are equivalent to perfect polyphase sequences on cyclic groups, and their existence is subject to arithmetic restrictions relating the phase parameter to the order. Motivated by the necessary condition $n\mid h^2$ in Do Duc's conjecture, we study circulant Butson--Hadamard matrices of composite orders using local valuations in cyclotomic fields, normalized traces, and Fourier decompositions. Write $\CBH(n,h)$ for a circulant Butson--Hadamard matrix of order $n$ with entries that are $h$th roots of unity. For general orders $dp^r$, where $p$ is an odd prime and $p\nmid d$, we prove the necessity of $p^{\lceil r/2\rceil}\mid h$ under several conditions on $d,p,r$. We show that $\CBH(2p^2,h)$ exists if and only if $4p\mid h$, and, for $p>3$, that $\CBH(3p^2,h)$ exists if and only if $3p\mid h$. For orders $4p^r$ ($p$ an odd prime, $r\ge1$), $8p^r$ ($p\ge5,r\ge2$), and $16p^2$ ($p\ge7$), we establish the corresponding divisibility conditions for powers of the odd prime factor. Combined with known constructions, these give necessary and sufficient conditions for the fourfold orders when $2\mid h$, and for the eightfold and sixteenfold orders when $4\mid h$. We further prove the nonexistence of $\CBH(36,21)$ and $\CBH(99,77)$, and show that $\CBH(100,2^c5^aq^b)$ exists if and only if $c\ge1$, where $q\ne5$ is an odd prime and $a,b\ge1,c\ge0$. In particular, $\CBH(100,55)$ does not exist. For order 400, let $h=2^am$, $a\ge0$, and let $m$ be a positive odd integer coprime to 5. Put $S_0=\{3,7,11,13,17,19,23,29,31,41,43,61,71,101,241,257\}$, $N_0=3^2\cdot7\cdot11\prod_{q\in S_0}q$, $b=\gcd(m,N_0)$, and $D(b)=\{11,31,41,61,71,101\}\cap\{q:q\mid b\}$. We prove that $\CBH(400,h)$ does not exist if $b$ has at most two distinct prime factors, or $b\le1271$, or all prime factors of $b$ lie in $\{3,11,31\}$, or $D(b)$ is empty or equals one of $\{61\},\{71\},\{101\}$. These exclusions constrain the reduced factor $b$, rather than the magnitude or number of distinct prime factors of the original odd part $m$. Some boundary cases rely on exact finite checks after theoretical reductions. These results extend the range for which Do Duc's conjecture is established.
\end{abstract}
\noindent\textbf{Keywords:} circulant Butson--Hadamard matrix; perfect sequence; existence; cyclotomic field; Do Duc's conjecture

\section{Introduction}
Hadamard matrices and their complex generalizations play an important role in combinatorial design, coding theory, and communications. Butson \cite{Butson} restricted the entries of complex Hadamard matrices to roots of unity of finite order. Let $n,h$ be positive integers, $\zeta_h=\exp(2\pi i/h)$, and $\mu_h=\langle\zeta_h\rangle$. Let $a_0,\ldots,a_{n-1}\in\mu_h$. If the matrix $H=(a_{j-i\bmod n})_{0\le i,j<n}$ satisfies
\[
 HH^*=nI_n,
\]
where $H^*$ is the conjugate transpose of $H$ and $I_n$ is the identity matrix of order $n$, then $H$ is called a circulant Butson--Hadamard matrix, denoted by $\CBH(n,h)$. Orthogonality of the matrix is equivalent to the vanishing of the periodic autocorrelations of its first row at all nonzero shifts. The existence problem is therefore closely related to the perfect polyphase sequences studied by Frank, Zadoff, and Heimiller \cite{FrankZadoffHeimiller}. We consider only matrices that are circulant as a whole; the existence of general Butson matrices or block-circulant matrices is not taken to imply the existence of circulant matrices.

In 2000, Lam and Leung \cite{LL} studied the possible lengths and structure of vanishing sums of roots of unity. In 2016, Hiranandani and Schlenker \cite{HS} used vanishing sums and intersection constraints to prove the nonexistence of $\CBH(p+q,pq)$ for distinct primes $p,q\ge5$ and investigated several small-order circulant Butson matrices. In 2019, Tai Do Duc and Bernhard Schmidt \cite{DS} used bilinear forms on finite abelian groups to show that $\CBH(n,h)$ exists if $v_p(h)\ge\lceil v_p(n)/2\rceil$ for every prime $p\mid n$, and $4\mid h$ whenever $n\equiv2\pmod4$. They also determined necessary conditions for pure prime-power orders and explicitly noted that $\CBH(2p^2,2p)$ does not exist for odd primes $p$. In 2020, Tai Do Duc \cite[Conjecture 3.1]{D} further proposed that
\begin{equation}\label{conjecture}
 \CBH(n,h)\text{ exists}\quad\Longleftrightarrow\quad
 n\mid h^2,\qquad (n\equiv2\pmod4\Rightarrow4\mid h).
\end{equation}
The sufficiency in this conjecture is known, and the difficulty lies mainly in establishing necessity. Do Duc derived several necessary conditions using self-conjugacy in cyclotomic fields. In 2022, Ka Hin Leung and Bernhard Schmidt \cite{Unique} studied unique sums and unique differences in finite abelian groups, providing tools for sparse-support analysis. Meng Zhao's 2024 doctoral thesis \cite{ZhaoThesis} concerns the classification of group-invariant Butson matrices. In 2025, Ka Hin Leung, Jun Heng Edmil Chue, and Meng Zhao \cite{LCZ} studied circulant Butson matrices of prime order, order $2p$, and order 6. In 2026, Domonkos Czifra, Máté Matolcsi, and Ferenc \SzoName{} \cite{CMS} established necessary conditions for general Butson matrices using positive definite functions. The publicly available prime-divisor-once criterion \cite{PrimeOnce} addresses primes occurring with exponent exactly 1 in the order. The Q2 series and the E1 criterion \cite{Qseries} concern several odd-phase subfamilies, and Shi Ying and Yingpu Deng \cite{YD} proved the necessity of $4\mid h$ when $n\equiv2\pmod4$. Ka Hin Leung, Bernhard Schmidt, and Meng Zhao \cite{LSZ} combined polynomial methods in local group rings, descent in cyclotomic fields, and block analysis in affine planes to prove that $\CBH(p^2,h)$ exists if and only if $p\mid h$, and obtained a classification of these matrices. Jeffery Kline \cite{Kline} proved the nonexistence of four-phase circulant Butson--Hadamard matrices whose order has exactly one distinct odd prime factor, and established several necessary conditions for power-of-two phase parameters. The classifications for pure prime-power orders and these results for particular phase parameters do not directly extend to arbitrary composite orders and arbitrary phase parameters.

This paper focuses on the necessity in Conjecture \eqref{conjecture}. Using local valuations of cyclotomic integers and normalized traces, together with sparse supports of Fourier coefficients and Galois actions, we establish necessary conditions for general orders $dp^r$. Combined with the constructions in \cite{DS}, our results give necessary and sufficient existence conditions in several ranges of orders equal to two, three, four, eight, or sixteen times an odd prime power. Table~\ref{tab:results} lists the main criteria. In particular, our results exclude parameters such as $\CBH(36,21)$, $\CBH(99,77)$, and $\CBH(100,55)$, and cover 509 fixed odd-part families of order 400. These parameters are particular applications of the theorems, not independent theorems. For the necessity associated with higher prime powers in composite orders, and for odd phase parameters of fourfold orders, the present work extends the range in which the conjecture is established. The two-odd-prime phase families of order 100 and the cyclotomic reductions for order 400 give criteria for infinite phase families. In particular, Theorem~\ref{CBH-F-TH} extends the exclusion conditions for phases $h=2^am$ not divisible by 5 from the original odd part $m$ to $b=\gcd(m,N_0)$. Consequently, even if $m$ contains arbitrarily many other prime factors to arbitrarily high powers, nonexistence still follows when $b$ satisfies any condition of that theorem.

Section 2 introduces perfect polyphase sequences, cyclotomic fields, and known criteria. Section 3 establishes necessary conditions for general orders $dp^r$, and Section 4 studies existence for orders equal to two, three, four, eight, and sixteen times an odd prime power. Section 5 summarizes the parameters determined and the remaining open problems. Finite computations are used only for exact checks following theoretical reductions. The complete auxiliary proofs, certificates, and fixed parameter tables are given in the English supplementary materials \cite{Supp}.

\begin{table}[htbp]
\centering\small
\caption{Main necessary conditions and existence criteria}\label{tab:results}
\begin{tabular}{@{}p{.50\linewidth}p{.31\linewidth}p{.11\linewidth}@{}}
\toprule
Order and additional conditions & Necessary or necessary and sufficient conditions & Result\\\midrule
$dp^r$, under the conditions on $d,p,r$ in the theorems & Necessary: $p^{\lceil r/2\rceil}\mid h$ & \ref{ext:2:t5}, \ref{ext:2:t4}\\
$dp^2$, under the interval conditions in the theorem & Necessary: $p\mid h$ & \ref{ext:1:t5}\\
$2p^2$, $p$ an odd prime & $4p\mid h$ & \ref{T2p}\\
$3p^2$, $p>3$ a prime & $3p\mid h$ & \ref{T3p}\\
$4p^r$, $p$ an odd prime, $r\ge1$, $2\mid h$ & $2p^{\lceil r/2\rceil}\mid h$ & \ref{cbh-main4}\\
$4p^2$, $h=2^cp^aq^b$, $p\ge7$ a prime, $q\ne p$ an odd prime; $p\equiv3\pmod4$, $\ord_q(p)\equiv2\pmod4$; integers $a,b\ge1,c\ge0$ & $c\ge1$ & \ref{Todd}\\
36, $h=2^c3^am$ under the stated conditions, including self-conjugacy & $c\ge1$ & \ref{T36odd}\\
100, $h=2^c5^aq^b$, $q\ne5$ an odd prime, integers $a,b\ge1,c\ge0$ & $c\ge1$ & \ref{T100}\\
$8p^r$, $p\ge5,r\ge2,4\mid h$ & $p^{\lceil r/2\rceil}\mid h$ & \ref{class8}\\
$16p^2$, $p\ge7,4\mid h$ & $p\mid h$ & \ref{class16}\\
400, $h=2^am$, $5\nmid m$, $b=\gcd(m,N_0)$ satisfies at least one of: at most two distinct prime factors; $b\le1271$; all prime factors in $\{3,11,31\}$; $D(b)=\varnothing$ or equals one of $\{61\},\{71\},\{101\}$ & Nonexistence & \ref{CBH-F-TH}\\
400, $h=2^am$ with $m=1$ or an odd prime power & $20\mid h$ & \ref{class400}\\
750, 1375, 72283 & $300\mid h$, $275\mid h$, \newline $1763\mid h$, respectively & \ref{classpoints}\\
\bottomrule
\end{tabular}
\par\smallskip\footnotesize In the order-400 rows, $a\ge0$ is an integer and $m$ a positive odd integer; $N_0$ and $D(b)$ are defined in the discussion preceding Theorem~\ref{CBH-F-TH} (see also its statement). The two rows marked \emph{Necessary} give only necessary conditions; the row marked \emph{Nonexistence} gives sufficient exclusion conditions; all other rows give necessary and sufficient conditions in the indicated ranges. Sufficiency for existence comes from known constructions, and the main focus of this paper is necessity.
\end{table}
\section{Notation and preliminaries}
\subsection{Perfect polyphase sequences and Fourier transforms}

Throughout, write $C_n=\Z/n\Z$, using additive notation. Let $\F_p=\Z/p\Z$ denote the finite field of prime order $p$, and let $\langle a\bmod m\rangle$ denote the multiplicative subgroup generated by the unit $a$ modulo $m$. The symbols $\operatorname{lcm}$ and $\gcd$ denote the least common multiple and greatest common divisor, respectively. For a finite set $S$, write $|S|$ for its cardinality. For a prime $p$, let $v_p(n)$ denote the exponent of $p$ in the prime factorization of a positive integer $n$, and let $\varphi(n)$ denote Euler's totient function. For coprime positive integers $a,m$, write $\ord_m(a)$ for the multiplicative order of $a$ modulo $m$, with the convention $\ord_1(a)=1$. Let $\delta_{s,0}$ denote the Kronecker delta. We retain the notation $\zeta_h$, $\mu_h$, and $\CBH(n,h)$ from the introduction. All phases are allowed to be taken from $\mu_h$; it is not required that every $h$th root of unity occur.

\begin{definition}
Let $G$ be a finite abelian group, and let $\widehat G$ be the character group of $G$, that is, the group of all homomorphisms from $G$ to $\C^\times$ (all their values are roots of unity). For a function $A:G\to\C$, define its Fourier transform and periodic autocorrelation, respectively, by
\[
 \widehat A(\chi)=\sum_{x\in G} A(x)\chi(x),\quad \chi\in\widehat G,
\]
\[
 R_A(s)=\sum_{x\in G} A(x+s)\overline{A(x)},\quad s\in G.
\]
Write $\supp(A)=\{x\in G:A(x)\ne0\}$ for the support of $A$.
\end{definition}

\begin{definition}
Let $A:G\to\mu_h$. If $R_A(s)=0$ for every nonzero element $s\in G$, then $A$ is called a perfect polyphase sequence on $G$. The case of cyclic groups corresponds to circulant Butson--Hadamard matrices as described in the introduction.
\end{definition}

By character orthogonality,
\[
 |\widehat A(\chi)|^2=\sum_{s\in G}R_A(s)\chi(s),
 \qquad
 R_A(s)=\frac{1}{|G|}\sum_{\chi\in\widehat G}|\widehat A(\chi)|^2\overline{\chi(s)} .
\]
Since the values of $A$ are roots of unity, $R_A(0)=|G|$, and hence
\begin{equation}\label{perfect}
 R_A(s)=|G|\delta_{s,0}\quad(s\in G)
 \quad\Longleftrightarrow\quad
 |\widehat A(\chi)|^2=|G|\quad(\chi\in\widehat G).
\end{equation}
Taking $G=C_n$, the inner product of two rows of the matrix $(A(y-x))_{x,y\in C_n}$ equals the periodic autocorrelation at the corresponding shift. Thus $\CBH(n,h)$ exists if and only if there is a perfect polyphase sequence on $C_n$ with values in $\mu_h$.
For any $A:G\to\C$, the character orthogonality relations also give Parseval's identity
\[
\sum_{\chi\in\widehat G}|\widehat A(\chi)|^2=|G|\sum_{x\in G}|A(x)|^2.
\]
For $G=C_n$, take $\chi_v(x)=\zeta_n^{vx}$. When $p$ is an odd prime, write $\operatorname{AG}(2,p)$ for the affine plane, whose points are $(t,c)\in\F_p^2$. The nonvertical lines are $c=l-kt$ ($k,l\in\F_p$), and the vertical lines correspond to fixed values of $t$. For $t\in\F_p$, write $[t]=t^p\bmod p^2$ for its Teichmüller representative (using any integer representative on the right-hand side), so that $[t][k]=[tk]\bmod p^2$.

\subsection{Cyclotomic fields and algebraic integers}

\begin{definition}
Let $K$ be a number field and $\OO_K$ its ring of integers. For $x\in K$, define the normalized trace and normalized absolute norm by
\[
 \meantr_K(x)=\frac{\Tr_{K/\Q}(x)}{[K:\Q]},
 \qquad
 \Nrm_K(x)=|N_{K/\Q}(x)|^{1/[K:\Q]},
\]
where $\Tr_{K/\Q}$ and $N_{K/\Q}$ denote the field trace and field norm, respectively. If $\sigma(x)$ is a positive real number for every embedding $\sigma:K\hookrightarrow\C$, then $x$ is called totally positive.
\end{definition}
For a totally positive element $x$, the arithmetic--geometric mean inequality gives
\[
 \meantr_K(x)\ge\Nrm_K(x),
\]
with equality if and only if $x$ is a positive rational number. In particular, if $x$ is a totally positive algebraic integer, then $\Nrm_K(x)\ge1$.

\begin{definition}
(See \cite{D}.) Let $\ell$ be a prime and $M$ a positive integer, and put $M_{\ell'}=M/\ell^{v_\ell(M)}$. If there exists a positive integer $j$ such that
\[
 \ell^j\equiv-1\pmod{M_{\ell'}},
\]
then $\ell$ is said to be self-conjugate modulo $M$.
\end{definition}

The following basic facts about cyclotomic fields are used in the proofs; see Washington \cite{Wash}. Let $K=\Q(\zeta_M)$, and let $\mathfrak p$ be a prime ideal of $K$ lying above the rational prime $p$. The Galois automorphisms fixing $\mathfrak p$ form its decomposition group; those inducing the identity on the residue field $\OO_K/\mathfrak p$ form its inertia group. Complex conjugation commutes with all Galois automorphisms of $K$. Write $v_{\mathfrak p}$ for the valuation associated with $\mathfrak p$; an element is locally integral at $\mathfrak p$ if this valuation is nonnegative.
\begin{enumerate}[label=(\roman*),leftmargin=2.5em]
\item $\OO_K=\Z[\zeta_M]$. When $p\nmid M$, the prime $p$ is unramified in $K$, and reduction modulo $\mathfrak p$ is injective on $\mu_M$.
\item When $p\nmid M$ and $r\ge1$, the extension $K(\zeta_{p^r})/K$ is totally ramified above $p$. If the valuation $v$ above $p$ in this extension is normalized by $v(1-\zeta_{p^r})=1$, then
\[
 v(p)=\varphi(p^r)=p^{r-1}(p-1).
\]
\item If $p\nmid M$ and $1\le s<r$, then the extension $\Q(\zeta_M,\zeta_{p^r})/\Q(\zeta_M,\zeta_{p^s})$ has degree $p^{r-s}$, and the corresponding relative integral basis is $1,\zeta_{p^r},\ldots,\zeta_{p^r}^{p^{r-s}-1}$. Indeed, the upper ring of integers is generated by the lower ring of integers and $\zeta_{p^r}$, and the minimal polynomial is $Z^{p^{r-s}}-\zeta_{p^s}$.
\item If $M=p^s m$ and $p\nmid m$, the Galois group of the cyclotomic field decomposes according to the coprime conductors. The decomposition group of a prime ideal above $p$, acting on the $m$th roots of unity, is generated by the automorphism given by raising to the $p$th power. Automorphisms acting on the roots of unity of $p$-power order belong to the inertia group. In particular, the self-conjugacy in Definition 2.4 ensures that complex conjugation fixes every prime ideal above $p$.
\item For any positive integers $u,v$, one has $\Q(\zeta_u)\cap\Q(\zeta_v)=\Q(\zeta_{\gcd(u,v)})$.\cite{Wash}
\end{enumerate}
We also use Kronecker's theorem: a nonzero algebraic integer whose images under all complex embeddings have absolute value 1 is a root of unity (see \cite{Wash,Kline}). In a cyclotomic field, if all valuations of a principal fractional ideal are zero, its generating element is an algebraic unit.

\subsection{Vanishing sums of roots of unity}
Let $h$ be a positive integer. If $u_1,\ldots,u_s\in\mu_h$ and $\sum_i u_i=0$, then the sum is called a vanishing sum of roots of unity of length $s$ (repeated terms are allowed).
\begin{lemma}\label{vanishing}
(Lam and Leung \cite{LL}.) Let $p_1,\ldots,p_k$ be all distinct prime factors of $h$. If there is a vanishing sum of $h$th roots of unity of length $s$, then $s\in p_1\mathbb Z_{\ge0}+\cdots+p_k\mathbb Z_{\ge0}$. When $h$ has only two distinct prime factors $p,q$, every such vanishing sum can be decomposed as a sum of full $p$-cycles and $q$-cycles, with each cycle allowed to be multiplied by an $h$th root of unity.
\end{lemma}

\subsection{Known existence criteria}

\begin{lemma}\label{directprod}
If $A_i$ is a perfect polyphase sequence on $G_i$ ($i=1,2$), then the function $(x,y)\mapsto A_1(x)A_2(y)$ is a perfect polyphase sequence on $G_1\times G_2$, whose phases can be taken from $\mu_{\operatorname{lcm}(h_1,h_2)}$, where the phases of $A_i$ belong to $\mu_{h_i}$. This gives a circulant matrix when the orders of the two cyclic groups are coprime. Furthermore, if $h\mid h'$, then $\mu_h\subseteq\mu_{h'}$, so the existence of $\CBH(n,h)$ implies the existence of $\CBH(n,h')$.
\end{lemma}
\begin{proof}
At shift $(s,t)$, the periodic autocorrelation of the product function is $R_{A_1}(s)R_{A_2}(t)$. The conclusions follow from the Chinese remainder theorem and the inclusion of the sets of roots of unity.
\end{proof}
\begin{lemma}\label{knownsuff}
(Do Duc and Schmidt \cite[Corollary 2.5]{DS}.) Let $n,h$ be positive integers. If $n\mid h^2$ and $4\mid h$ whenever $n\equiv2\pmod4$, then $\CBH(n,h)$ exists.
\end{lemma}

\begin{lemma}\label{primeonce}
(\cite{PrimeOnce}.) Let $\ell$ be a prime with $\ell\mid n$ and $\ell^2\nmid n$. If $\ell$ is unramified in $\Q(\zeta_h)$, then $\CBH(n,h)$ does not exist. In particular, if $n\equiv2\pmod4$ and $\CBH(n,h)$ exists, then $4\mid h$.
\end{lemma}
The first assertion is the cyclic-group case of Theorem S$\prime$ in \cite{PrimeOnce}. The second is given in Corollary 1 of \cite{YD}; it also follows from the first assertion, because for $4\nmid h$ the field $\Q(\zeta_h)$ is a cyclotomic field of odd conductor.

\begin{lemma}\label{frank}
(\cite{FrankZadoffHeimiller,DS}.) For any prime $p$, define on $C_{p^2}$
\[
 f(t+py)=\zeta_p^{ty},\qquad 0\le t,y<p.
\]
Then $f$ is a perfect polyphase sequence. Furthermore, $(1,i)$, $(1,\zeta_3,\zeta_3)$, and $(1,1,1,-1)$ are perfect polyphase sequences on $C_2,C_3,C_4$, respectively.
\end{lemma}
\begin{proof}
For any $v\in C_{p^2}$,
\[
 \sum_{t,y=0}^{p-1}\zeta_p^{ty}\zeta_{p^2}^{v(t+py)}
 =\sum_{t=0}^{p-1}\zeta_{p^2}^{vt}\sum_{y=0}^{p-1}\zeta_p^{(t+v)y}.
\]
On the right-hand side, only the term with $t\equiv-v\pmod p$ is nonzero, so its absolute value is $p$. By \eqref{perfect}, $f$ is a perfect polyphase sequence. The autocorrelations at all nonzero shifts of the other three sequences vanish.
\end{proof}

\section{Necessary conditions for the existence of circulant Butson--Hadamard matrices}

This section investigates necessary divisibility conditions for orders of the form $dp^r$ with an odd prime-power factor, where $p\nmid d$. We first establish lower bounds using normalized traces in cyclotomic fields, and then use Fourier decompositions to study higher prime-power factors and several boundary orders. The following lemma will be used to estimate totally positive elements arising from Fourier coefficients.

\begin{lemma}\label{traceineq}
Let $p\ge5$ be a prime, $p\nmid M$, $K=\Q(\zeta_M,\omega)$, $\omega=\zeta_p$, and $\lambda=1-\omega$. If $x\in K$ is totally positive and $\lambda x\in\OO_K$, then
\[
 \meantr_K(x)\ge1 .
\]
For $p\ge7$, equality holds only if $x=1$. For $p=5$, equality is possible only for the following values:
\[
 x\in\left\{1,1+U,1-U,1+V,1-V\right\},\quad
 U=\sqrt{\frac{5+\sqrt5}{10}},\quad V=\sqrt{\frac{5-\sqrt5}{10}}
\]

\end{lemma}
\begin{proof}
\par\medskip\noindent\textbf{Step 1.}\quad
Let $\tau$ fix $\zeta_M$ and send $\omega$ to $\omega^{-1}$, and set $y=\tau(x)$. Then $\tau$ belongs to the inertia group above $p$, and $\tau(\lambda)=-\omega^{-1}\lambda$. At each prime ideal above $p$, if $a=\lambda x$, the reduction of $a-\omega\tau(a)$ is zero. Hence
\[
 s=x+y=(a-\omega\tau(a))/\lambda
\]
is a totally positive algebraic integer. Here we use the fact that $\lambda$ is a local uniformizer at every prime ideal above $p$ in $\Q(\zeta_M,\zeta_p)$ and $\lambda$ is a unit at every other prime ideal.

If $x=y$, integrality of $2x$ and $\lambda x$ (and the fact that $p$ is odd) implies that $x$ is integral. The arithmetic--geometric mean inequality gives the desired result and its equality condition. Otherwise $\lambda x,\lambda y,\lambda(x-y)$ are all nonzero algebraic integers, and hence
\[
 \Nrm_K(x),\ \Nrm_K(y),\ \Nrm_K(x-y)\ge p^{-1/(p-1)}.
\]
Here $\Nrm_K(1-\omega)=p^{1/(p-1)}$. Under every embedding, $(xy)^2|x-y|\le s^5/(25\sqrt5)$, as follows by setting $d=|x-y|/s$ and maximizing $d(1-d^2)^2/16$. Thus
\[
 \Nrm_K(s)\ge \sqrt5\,p^{-1/(p-1)}\ge5^{1/4}.
\]

\par\medskip\noindent\textbf{Step 2.}\quad
We use the auxiliary-polynomial method for the trace problem for totally positive algebraic integers (see \cite{Smyth,AguirrePeral}), choosing the following seven polynomials and corresponding weights for the present norm constraint:
\[
\begin{array}{c|r}
 P_j(z)&w_j\\\hline
 z&380\\ z-1&266\\ z-2&76\\
 z^2-3z+1&110\\ z^2-4z+2&24\\
 z^3-5z^2+6z-1&33\\
 z^3-6z^2+9z-3&20
\end{array}
\]
For every positive real number $z$ such that $P_j(z)\ne0$ for all $j$, we have
\begin{equation}\label{auxiliary}
 500z+95\log5-\sum_{j=1}^7w_j\log|P_j(z)|>1010 .
\end{equation}
A rigorous rational certificate for this inequality is given in Appendix A of the English supplementary material \cite{Supp}. If $P_j(s)\ne0$ for every $j$, averaging \eqref{auxiliary} over all embeddings and using $\Nrm_K(s)\ge5^{1/4}$ and the norm lower bound of 1 for nonzero algebraic integers $P_j(s)$ gives
\[
 500\meantr_K(s)>1010-95\log5+380\log(5^{1/4})=1010.
\]
Consequently, $\meantr_K(x)=\meantr_K(s)/2>1$.

\par\medskip\noindent\textbf{Step 3.}\quad
If some $P_j(s)=0$, first exclude $s=0$. The two quadratic and two cubic polynomials are monic with integer coefficients and have no rational roots by the rational root test; hence they are irreducible. Other than $s=2$, the normalized absolute norms of their roots are $1$, $1$, $2^{1/2}$, $1$, or $3^{1/3}$, all less than $5^{1/4}$ (since $4<5$ and $3^4<5^3$). Thus only $s=2$ is possible. Set $u=(x-1)^2$. Because $x+y=2$, both $x,y$ are totally positive, and $x\ne y$, we have $0<u<1$ under every embedding, and
\[
 \Nrm_K(u),\Nrm_K(1-u),\Nrm_K(1-2u)\ge p^{-2/(p-1)} .
\]
Indeed, $\lambda^2u,\lambda^2(1-u),\lambda^2(1-2u)$ are all nonzero algebraic integers; $u=1/2$ is impossible because denominators of $u$ can occur only above $p$. If $p\ge7$, then
$\Nrm_K(u(1-u))\ge p^{-4/(p-1)}>1/4$, contradicting $u(1-u)\le1/4$ (the function $p^{-4/(p-1)}$ is strictly increasing for $p>1$). If $p=5$, take the normalized trace of
$4u(1-u)+(1-2u)^2=1$. Since $\Nrm_K(u(1-u))\ge 1/5$ and $\Nrm_K((1-2u)^2)\ge1/5$, the arithmetic--geometric mean inequality implies that the normalized traces of these two terms are at least $4/5$ and $1/5$, respectively. As their sum is 1, both inequalities must be equalities, and the equality condition in the arithmetic--geometric mean inequality gives $u(1-u)=1/5$. Solving yields $u=(5\pm\sqrt5)/10$, precisely the listed possible equality cases.
\end{proof}

\begin{lemma}\label{ext:1:t4}
Let $p\ge5$ be a prime, let $d,r,h$ be positive integers with $p\nmid d$ and $r\ge3$, and set $a=\lfloor(r-1)/2\rfloor$, $P=p^a$, and $T=p^{r-2a}$. Suppose that $\CBH(dp^r,h)$ exists and $v_p(h)\le a$. Set $H=\operatorname{lcm}(h,d,P)$, $M=PT$, $\eta=\zeta_d$, $\lambda=1-\zeta_P$, and $K=\Q(\zeta_H)$. Express the first row of the matrix as a function $A$ on $C_d\times C_{p^r}$. For $g\in C_d$, $0\le t<M$, $k\in C_P$, and $s\in C_d$, define
\[
 b_{gtk}=\frac1P\sum_{y=0}^{P-1} A(g,t+My)\zeta_P^{ky},\quad
 z_{stk}=\sum_{g=0}^{d-1} b_{gtk}\eta^{sg},\quad W_{tk}=\sum_g|b_{gtk}|^2.
\]
Then
\begin{equation}
 \begin{aligned}
 \sum_{k\in C_P} W_{tk}&=d &&(0\le t<M),\\
 \sum_{t=0}^{M-1} W_{tk}&=dT &&(k\in C_P,\ p\nmid k),\\
 \lambda W_{tk}/T&\in\oo_K &&(0\le t<M,\ k\in C_P,\ p\nmid k).
 \end{aligned}\label{energy}
\end{equation}
For every nonzero $W_{tk}/T$ with $p\nmid k$, the normalized trace over all embeddings is at least $1$. If, in addition, $d<3T$, every nonzero $b_{gtk}$ with $p\nmid k$ has modulus $1$, and $T\mid W_{tk}$.

\end{lemma}
\begin{proof}
Enlarge the allowed phase order to $H$. Since $p\nmid d$, the product-group coordinates of the first row are given by the Chinese remainder theorem. Set $\xi=\zeta_{p^r}$ and $L=K(\xi)$.
The first identity in \eqref{energy} is the vertical Parseval identity. For $p\nmid k$, set $X=\sum_t\xi^{kt}z_{stk}$. Then $PX$ is a Fourier coefficient and $X\bar X=dT$. Under the relative conjugations, $\xi^k$ is multiplied by all $M$th roots of unity. Consequently $\sum_t|z_{stk}|^2=dT$, and applying the horizontal Parseval identity yields the second identity.
\par Take a valuation above $p$, normalized by $v(1-\xi)=1$. As $L/K$ is totally ramified there, $v(K^\times)=M\Z$ and $v(\lambda)=M$. Expand $X$ in powers $(\xi^k-1)^j$. The valuations of the terms are distinct modulo $M$, and the change of basis is an invertible integral triangular transformation. Thus
\[
 v(z_{stk})\ge M\lfloor v(X)/M\rfloor .
\]
For the conjugate, use $\xi^{-k}-1$ in the same way. Adding the bounds, since $v(X)+v(\bar X)=v(T)$ is a multiple of $M$, the loss is at most $M$. The equality $d W_{tk}=\sum_s |z_{stk}|^2$, the condition $p\nmid d$, and the fact that only $p$ can occur in the denominators give the integrality assertion in \eqref{energy}.
\par Fix $t$ and let $\mathcal U_t=\{k:p\nmid k,\ W_{tk}\ne0\}$. When $a=1$, applying Lemma~\ref{traceineq} to the totally positive number $W_{tk}/T$ shows that its normalized trace is at least 1.

\label{ext:1:s7}
When $a\ge2$, the normalized trace can be estimated directly. For $k\in\mathcal U_t$, set $x=W_{tk}/T\ne0$ and let $\tau$ fix $\zeta_{H/P}$ and invert $\zeta_P$, with $y=\tau x$. Since $\tau$ belongs to the inertia group above $p$, we have $\lambda x\equiv\tau(\lambda x)$ modulo every prime ideal above $p$. Moreover, $\zeta_P\equiv1$ modulo these prime ideals, and $\lambda$ has valuation exactly 1 at each such ideal (using here the integer-normalized valuation in the base field); at every other prime ideal $\lambda$ is a unit. Hence $x+y=(\lambda x-\zeta_P\tau(\lambda x))/\lambda$ is an algebraic integer. If $x=y$, the integrality of both $2x,\lambda x$ implies that $x$ is integral and its normalized trace is at least 1. Otherwise $(xy)^2|x-y|\le(x+y)^5/(25\sqrt5)$ under every embedding, as may be verified by setting $u=|x-y|/(x+y)$ and maximizing $u(1-u^2)^2/16$. The elements $\lambda x,\lambda y,\lambda(x-y)$ are nonzero algebraic integers. Taking the geometric mean over all embeddings, the left-hand side is at least $p^{-5/\varphi(P)}$, whereas the right-hand side is at most $(2\operatorname{Tr}_{K/\Q}x/[K:\Q])^5/(25\sqrt5)$. We obtain
\[
 \frac{\operatorname{Tr}_{K/\Q}x}{[K:\Q]}
 \ge \frac{\sqrt5}{2}p^{-1/\varphi(P)}>1 .
\]
The last step uses $p\ge5,\ a\ge2$ and the decreasing nature of $\log p/(p(p-1))$. The normalized trace lower bound is thus established in both cases. Now suppose $d<3T$. Since $\sum_k W_{tk}=d$, the inequality $|\mathcal U_t|\ge3$ would imply $d\ge3T$, a contradiction. Hence $|\mathcal U_t|\le2$.
Fix $g,t$ and restrict $y$ to $y_0+jP/p$, with $j\in C_p$. These modulus-one values have Fourier support in $j$ contained in the zero class and at most two nonzero residue classes. Their constant modulus forces every nontrivial periodic autocorrelation of the Fourier coefficients to vanish. A two-point subset of $C_p$ has a uniquely represented directed difference. If a three-point subset had no uniquely represented difference, its six differences would take at most three values; pairing positive and negative differences reduces the number to at most two, giving $3u=0$ for some nonzero $u$, a contradiction. Thus for each $y_0$ at most one Fourier coefficient is nonzero.
\par If two unit frequencies are distinct modulo $p$, the moduli of their respective coefficients do not depend on $y_0$, so for any fixed $g$ at most one is active. If two distinct frequencies $k_1,k_2$ are congruent modulo $p$ and both coefficients are nonzero, then
\[
 \left| b_{gtk_1}+b_{gtk_2}\zeta_P^{(k_1-k_2)y_0}\right|^2\in\{0,1\}.
\]
The phase ranges over at least five distinct values. A nonzero complex number multiplied by points on the unit circle can have its real part take two prescribed values at no more than four points, a contradiction. Therefore, for each $g$, every nonzero unit-frequency coefficient must have modulus 1. Since $b_{gtk}$ is the arithmetic mean of $P$ $H$th roots of unity, the equality condition in the triangle inequality shows that all $P$ terms coincide. Thus every nonzero $b_{gtk}$ is itself an $H$th root of unity.
\par Consequently $W_{tk}$ is an integer for each unit frequency. From \eqref{energy} and $v_p(\lambda)=1/\varphi(P)<1$ (where $v_p(p)=1$), it follows that $T\mid W_{tk}$. This proves the divisibility assertion of the lemma.
\end{proof}

\begin{remark}
When $d<3T$, summing blockwise gives $\varphi(P)dT\le MT\lfloor d/T\rfloor$ (using the total energy over unit frequencies and the $T$-divisibility in each block). Substitution of $M=PT$ gives the necessary condition in Theorem~\ref{ext:2:t5}. Below we apply the common energy and trace estimates from the lemma to three boundary orders; the subsequent theorem treats the full range of Theorem~\ref{ext:2:t5}.
\end{remark}

\label{ext:2:s10}
\begin{lemma}\label{difflemma}
Let $\xi=\zeta_{p^r}$, let $F$ be a cyclotomic field with conductor coprime to $p$, and set $F_1=F(\zeta_p)$. Suppose $X=\sum_{j=1}^m c_j\xi^{e_j}$, where $c_j\in F_1^\times$, the $e_j$ are pairwise distinct modulo $p^{r-1}$, and $X\bar X$ is rational. Then the subgroup of $C_{p^{r-1}}$ generated by the $e_j-e_1$ has order at most $2^{m-1}$. Retaining the hypothesis that the exponents are distinct as above, if the sum of weighted coefficients for every nonzero actual exponent difference modulo $p^r$ vanishes, then the same conclusion holds in $C_{p^r}$.
\end{lemma}
\begin{proof}
Use $B=p^{r-1}$, or $B=p^r$ in the stronger case, for the modulus. For every pair of directed differences equal modulo $B$, introduce the equation $v_i-v_j=v_k-v_l$. For each nonzero difference class the sum of the corresponding $c_i\bar c_j\xi^{e_i-e_j}$ vanishes. This follows in the first case from the basis expansion of $\xi$ over $F(\zeta_p)$ and in the second case from the hypothesis.
\par If the system of equations admits a nonconstant real solution, take the sets of indices of the maximum and minimum entries. All ordered pairs from the maximum set to the minimum set comprise a union of complete nonzero difference classes. Hence the product of the corresponding two partial sums, with the second conjugated, is zero. But the $\xi^{e_j}$ are linearly independent over $F_1$ (since $[F_1(\xi):F_1]=p^{r-1}$ and the exponents are distinct modulo $p^{r-1}$), a contradiction. Thus the system has rank $m-1$.

\par Set $v_1=0$, choose $m-1$ independent equations, and denote the determinant of the resulting square matrix by $D'$. The adjugate identity gives $D'(e_j-e_1)=0\bmod B$. Each row is the difference of two directed incidence vectors. Expanding multilinearly in the rows yields $2^{m-1}$ determinants, each consisting of directed incidence vectors. Every square minor of such a matrix is $0$ or $\pm1$: if some row has at most one nonzero entry, one can expand along that row and use induction; otherwise each row has one positive and one negative nonzero entry, so the sum of all columns is zero. Therefore $0<|D'|\le2^{m-1}$. This proves the difference lemma.
\end{proof}

\label{ext:2:s15}
\begin{lemma}\label{sparselemma}
Let $f$ be a modulus-one function on $C_{p^c}$ whose Fourier expansion has $m$ nonzero algebraic coefficients. If $2^{m-1}<p$, then $m=1$.
\end{lemma}
\begin{proof}
First we prove a product property. The product of two nonzero group-algebra elements with algebraic coefficients is nonzero if the sum of their support sizes is at most $p$. Take a number field containing all coefficients and, at a prime ideal above $p$, divide each element by a coefficient of minimum valuation and reduce. Neither reduction is zero, and the supports do not increase. The group algebra over the residue field is the polynomial ring modulo $(X-1)^{p^c}$. A nonzero polynomial with support size $h_0$ has multiplicity at 1 at most $(h_0-1)p^{c-1}$.
\par Indeed, set $D=p^{c-1}$. The polynomial is uniquely expressed as $\sum_{i<D} X^i F_i(X^D)$, with each $F_i$ having degree less than $p$. If $F_i$ has $h_i$ terms, its multiplicity at 1 is at most $h_i-1$, since the binomial-coefficient matrix formed from the first $h_i$ coefficients of the expansion is invertible (the columns correspond to distinct exponents, yielding a Vandermonde determinant). Let $b$ be the smallest multiplicity. After factoring out $(X-1)^{bD}$, the remainder modulo $(X-1)^D$ is a nonzero polynomial of degree less than $D$. If at least two of the $F_i$ are nonzero, then $b\le h_0-2$; after factoring out the common factor, the nonzero remainder has degree at most $D-1$, so the total multiplicity is at most $(h_0-1)D-1$. When only one is nonzero, the multiplicity is exactly $bD$. Thus the sum of the multiplicities of the two polynomials is strictly less than $p^c$, proving the product property.
\par We now form the system of difference equations in the preceding lemma on differences of short sums for all equal directed differences of the $m$ frequencies modulo $p^c$. If there were a nonconstant real solution, the group-algebra element of the Fourier coefficients from the maximum set multiplied by the conjugate-reversed element from the minimum set would vanish. Indeed, the correlation sum for each nonzero difference vanishes because $|f|=1$, and the extremal pairs comprise complete difference classes. The sum of the support sizes is at most $m\le p$, a contradiction. Thus if $m>1$, the same determinant argument gives $p\le2^{m-1}$, proving the assertion.
\end{proof}

\begin{theorem}\label{ext:2:t5}
Let $p\ge5$ be a prime, let $d,r,h$ be positive integers with $p\nmid d$ and $r\ge3$, and set
\[
 a=\lfloor (r-1)/2\rfloor,\quad P=p^a,\quad T=p^{r-2a},\quad M=PT,\quad L=\lfloor d/T\rfloor .
\]
If $2^L<p$ and $\CBH(dp^r,h)$ exists, then
\[
 \qquad p^{\lceil r/2\rceil}\mid h\quad\text{or}\quad
 d\le\frac{pT}{p-1}\left\lfloor \frac dT\right\rfloor .\qquad
\]

\label{ext:2:s16}
\end{theorem}
\begin{proof}
Suppose instead that $v_p(h)\le a$. Set $H=\operatorname{lcm}(h,d,P)$, $K'=\Q(\zeta_H)$, $\lambda=1-\zeta_P$, $\xi=\zeta_{p^r}$, and $\eta=\zeta_d$. Use the general parameters in the theorem, namely $a=\lfloor(r-1)/2\rfloor$, $P=p^a$, $T=p^{r-2a}$, and $M=PT=p^{r-a}$; when $r$ is odd, $T=p$, and when $r$ is even, $T=p^2$. For $0\le t<M$ and $k\in C_P$, use the definitions of Lemma~\ref{ext:1:t4},
\[
 b_{gtk}=\frac1P\sum_{y=0}^{P-1}A(g,t+My)\zeta_P^{ky},\qquad W_{tk}=\sum_g|b_{gtk}|^2 .
\]
By the Parseval identities, valuations, and trace estimates of Lemma~\ref{ext:1:t4} (which do not require $d<3T$),
\[
 \sum_k W_{tk}=d,\qquad \sum_t W_{tk}=dT\ \ (p\nmid k),\qquad
 \lambda W_{tk}/T\in\oo_{K'}\ \ (p\nmid k).
\]
For $p\nmid k$, each nonzero $W_{tk}/T$ has normalized trace at least 1, so for a fixed $t$ there are at most $L$ such unit frequencies.
\par Fix $g,t$ and restrict $y\mapsto A(g,t+My)$ to $y=y_0+jP/p$, with $j\in C_p$. The Fourier support in $j$ has at most $L+1$ terms, including the zero residue class. Lemma~\ref{sparselemma} implies that each restriction has exactly one term, of modulus 1. Consequently, for each nonzero residue class $u$ modulo $p$,
\[
 F_u(y)=\sum_{k\equiv u\bmod p} b_{gtk}\zeta_P^{-ky}
 \quad\text{satisfies}\quad |F_u(y)|^2\in\{0,1\}.
\]
If $L=0$, the total energy of the unit frequencies already gives a contradiction. For $L\ge1$, the Fourier support of $|F_u|^2$ has at most $1+L(L-1)\le2^L<p$ terms. A nonconstant rational-valued nonnegative function on $C_P$ has Fourier support containing at least the zero frequency and every Galois conjugate of some nonzero frequency, hence at least $1+(p-1)=p$ terms. Therefore $F_u$ is identically zero or has constant modulus 1. Applying the assertion on sparse constant-modulus functions again, in the latter case there is only one nonzero coefficient.
\par Hence, for $p\nmid k$, all nonzero $b_{gtk}$ have modulus 1. It follows that $W_{tk}$ is integral, and integrality of $\lambda W_{tk}/T$ gives $T\mid W_{tk}$. Thus
\[
 \varphi(P)dT=\sum_t\sum_{p\nmid k} W_{tk}\le MT\lfloor d/T\rfloor,
\]
Simplifying proves the theorem.
\end{proof}
\begin{remark}
For $d=1$, the above necessity was established in \cite[Theorem 3.6]{DS}; pure prime-power orders are not counted again as original results. We henceforth focus on $d>1$. For example, when $p=17$ and $r$ is odd, $L$ may be as large as 4. In the range $3p<d<5p$, we additionally obtain the necessity of $17^{(r+1)/2}\mid h$ for the two intervals $55\le d\le67$ and $73\le d\le84$.
\end{remark}

\begin{theorem}\label{ext:1:t5}
Let $p$ be a prime and let $d,h$ be positive integers with $p\nmid d$. Under either of the following conditions, existence of $\CBH(dp^2,h)$ implies $p\mid h$:
\[
 \begin{aligned}
  &p\ge17,\qquad p<d\le 9(p-1)/8,\\
  &p\ge41,\qquad p<d\le 5(p-1)/4 .
 \end{aligned}
\]

\label{ext:1:s8}
\end{theorem}
\begin{proof}
Suppose instead that $p\nmid h$. Take $H=\operatorname{lcm}(d,h,p)$ and $K=\Q(\zeta_H)$, and retain the definitions of Lemma~\ref{ext:1:t4} with $P=M=p,\ T=1,\ \xi=\zeta_{p^2}$. The proof of \eqref{energy} is unchanged. Set $x_t=W_{t1}$ and $\lambda=1-\zeta_p$. Then $\lambda x_t$ is integral and $\sum_t x_t=d$. Since the original phase order does not contain $p$, an automorphism fixing $\zeta_{H/p}$ and sending $\zeta_p$ to each primitive $p$th root sends $W_{t1}$ to the corresponding $W_{tk}$. Writing $\mathcal T$ for the normalized trace, we have
\[
 (p-1)\mathcal T(x_t)=\mathcal T\Big(\sum_{k=1}^{p-1}W_{tk}\Big)\le d .
\]
There are $p$ positions and $d>p$, so some $x=x_t$ is nonzero and different from 1. Set $b=\mathcal T(x)$ and $\rho=p^{-1/(p-1)}$. Since $\lambda x,\lambda(x-1)$ are both nonzero algebraic integers, the normalized absolute norms of $x$ and $x-1$ are both at least $\rho$.
\par For real $u>0$, Jensen's inequality gives
\[
 u-1-\log u=(u-1)^2\int_0^1\frac{t\,dt}{1+t(u-1)}
 \ge\frac{3(u-1)^2}{2(1+2u)} .
\]
Applying the inequality to each conjugate of $x$ and averaging, then using the Cauchy and arithmetic--geometric mean inequalities on the right-hand side, we obtain
\begin{equation}
 b-1-\log\rho\ge\frac{3(\mathcal T(|x-1|))^2}{2(1+2b)}
 \ge\frac{3\rho^2}{2(1+2b)}. \label{jensen}
\end{equation}
Here $\mathcal T(|x-1|)$ is the average absolute deviation of the conjugates. The left side of \eqref{jensen} is increasing in $b$, whereas the right side is decreasing. For $p\ge17$, we have $\rho>5/6$ and $-\log\rho<19/100$. Taking $b\le9/8$, the left side of \eqref{jensen} is less than $63/200$, while the right side exceeds $25/78>63/200$, a contradiction. For $p\ge41$, we have $\rho>10/11$ and $-\log\rho<1/10$. Taking $b\le5/4$, the left side is less than $7/20$, while the right side exceeds $300/847>7/20$, again a contradiction. These numerical bounds follow from $(6/5)^{16}>17$, $(11/10)^{40}>41$, $\exp(19/100)>1+19/100+(19/100)^2/2>6/5$, and $\log(1+t)<t$, respectively.
\end{proof}
\begin{remark}
Taking $p=41$ and $42\le d\le50$ gives the necessity of $41\mid h$. In particular, when $d=43$ we also have $43\mid h$ by the criterion for a prime factor dividing the order exactly once.
\end{remark}
\begin{theorem}\label{ext:2:t4}
Let $p\ge5$ be a prime, let $a,h$ be positive integers, and set $r=2a+1$. In each row of the following table, if any listed condition holds, existence of $\CBH(dp^r,h)$ implies $p^{a+1}\mid h$.
\begin{center}\begin{tabular}{ll}
\toprule $d$&Condition\\\midrule
$p+1$&$p+1$ is a power of 2, or $p^{a+2}>2^p$\\
$2p+1$&$2p+1$ is a prime power, or $p^{a+1}>2^{2p}$\\
$2p+2$&$p^a>2^{dp-1}$\\\bottomrule
\end{tabular}\end{center}
\noindent Thus, for fixed $p$, the necessary condition holds at all three boundary orders for sufficiently large odd $r$. In particular, for $p=5,d=6$, necessity holds for every odd $r\ge3$.
\label{ext:2:s11}
\end{theorem}
\begin{proof}
\par\medskip\noindent\textbf{Step 1.}\quad
Suppose instead that $v_p(h)\le a$. Set $P=p^a,M=p^{a+1},H=\operatorname{lcm}(h,d,P)$, $K'=\Q(\zeta_H)$, $\xi=\zeta_{p^r}$, $\lambda=1-\zeta_P$, and $\eta=\zeta_d$. Use the conclusions for unit frequency $k=1$ from the proof of Lemma~\ref{ext:1:t4}. More explicitly, write the first row as $A$ on $C_d\times C_{p^r}$ and define
\[
 b_{gt}=P^{-1}\sum_{j=0}^{P-1} A(g,t+Mj)\zeta_P^j,\quad
 z_{st}=\sum_g b_{gt}\eta^{sg},\quad X_s=\sum_{t=0}^{M-1}\xi^tz_{st}.
\]
When $d<3p$, each $b_{gt}$ is zero or an $H$th root of unity, $W_t=\sum_g|b_{gt}|^2\in\{0,p,2p\}$, and
\[
 \sum_t W_t=dp,\qquad X_s\bar X_s=\sum_t|z_{st}|^2=dp.
\]
To clarify the argument, the preceding proof first establishes integrality of $\lambda W_{tk}/p$ for all unit frequencies $k$. Lemma~\ref{traceineq} and the trace estimate for higher powers then show that there are at most two active unit frequencies for each $t$. Constant modulus upon restriction to a subgroup of order $p$ forces every nonzero unit-frequency coefficient to have modulus 1; the equality condition therefore identifies it as the product of an original root of unity and a $P$th root. Integrality then yields $p\mid W_t$.
\par\medskip\noindent\textbf{Step 2.}\quad
For $C_{tu}(i)=\sum_g b_{g+i,t}\bar b_{g,u}$ we have $\lambda C_{tu}(i)/p\in\oo_{K'}$. Indeed, with a valuation above $p$ normalized by $v(1-\xi)=1$, we have $v(\lambda)=M$, and the value group of the base field $K'$ is $M\Z$. Expanding $X_s$ in powers $(\xi-1)^j$, the valuations of nonzero terms are distinct modulo $M$, and the change of basis is integrally invertible. Thus $v(z_{st})\ge M\lfloor v(X_s)/M\rfloor$. The conjugate formula is treated similarly. Since $v(X_s\bar X_s)=v(p)$, adding the bounds loses at most $M$, so $\lambda z_{st}\bar z_{su}/p$ is integral. The horizontal inversion involves $p\nmid d$, and the denominator of $C_{tu}(i)/p$ contains only $p$, proving the claim.
\par If $W_t=p$, then $|C_{tu}(i)|\le p$ under each embedding because at most $p$ terms can be nonzero. For $p\ge7$, set $v_0=|C_{tu}(i)/p|^2$. If $v_0\ne0,1$, all its conjugates are in $(0,1)$, and $\lambda^4v_0(1-v_0)$ is integral. Taking normalized absolute norms gives $1/4\ge p^{-4/\varphi(P)}>1/4$, a contradiction. The inequality also holds for $p=5,a\ge2$.

\label{ext:2:s12}
\par For $p=5,a=1$, write $C=C_{tu}(i)$ as $\sum_{j=0}^4 c_j\zeta_5^j$, where the $c_j$ are sums of roots of unity of conductor coprime to 5, with at most 5 terms in total. Since $(1-\zeta_5)C\in5\oo_{K'}$, the differences $c_j-c_{j-1}$ are congruent modulo 5 in the integers of the base field $\Q(\zeta_{H/5})$. If their common difference is nonzero, at most one $c_j$ is empty and at least three of the groups contain exactly one term each. Any three points modulo 5 can be ordered as an arithmetic progression; hence the second difference of the three terms is divisible by 5 and all of its conjugates have absolute value at most 4, so it must be zero. Three points on the unit circle satisfying a midpoint relation must coincide, a contradiction. Hence the common difference is zero, and $C/5$ is an algebraic integer. Each of its conjugates has modulus at most 1, so once again $|C|\in\{0,5\}$.
\par Fix a column $b_t$ with $W_t=p$. If its nontrivial cyclic autocorrelation had modulus $p$, its support would be invariant under that translation, contradicting the fact that its support size $p$ is coprime to $d$. Hence $|z_{st}|^2=p$ for every $s$. The cyclic translates of $b_t$ form an orthogonal basis. Every nonzero coefficient of any $b_u$ in this basis has modulus 1, and equality in the triangle inequality shows that it is an $H$th root of unity. There are $W_u/p$ nonzero coefficients. If there are two, the supports of the corresponding two translates are disjoint; otherwise their union would have size less than $2p=W_u$.
\par Consequently $Y_s=X_s/z_{st}$ satisfies $Y_s\bar Y_s=d$ and can be expressed as a sum of $d$ terms of the form $\xi^u c$, with $c$ an $H$th root of unity. Each nonzero column position $u$ corresponds to one or two terms; if the two terms cancel, that position is not counted in the nonzero support of the current $Y_s$. For $d=p+1$, there are exactly $p+1$ positions, each with one term. For $d=2p+1$, at least one column has weight $p$, there are at least $p+1$ positions in total, and the fixed position $t$ is active for every $s$.
\par\medskip\noindent\textbf{Step 3.}\quad
If $d=l^e$ is a prime power, take the automorphism $\beta$ fixing the roots of $l$-power order and raising the remaining roots of unity, whose orders are coprime to $l$, to the $l$th power. It fixes every prime ideal above $l$. Since $Y_s$ is integral and $Y_s\bar Y_s=d$, the quotient $\beta(Y_s)/Y_s$ is a unit all of whose conjugates have modulus 1, hence a root of unity.
\par We next compare sums of roots of unity. Separate the $p$-power part $\xi^j$ of each term; the remaining coefficients belong to $F=\Q(\zeta_{H/P})$. Group the terms first by exponent modulo $M$; these groups are linearly independent over $K'$. In the equality $\beta(Y_s)=\epsilon Y_s$, each side has at most two terms in any group, so after moving terms to one side there are at most four. Combining terms with the same exponent modulo $p^r$, every coefficient must vanish, because a nontrivial relation over $F$ must contain all $p$ exponents in some coset modulo $p^{r-1}$.

\label{ext:2:s13}
\par Thus, for fixed $s$, the set of nonzero exponents after combining terms is invariant under $j\mapsto lj+c_0$. For $d=p+1$ we have $l=2$ and $v_p(l^e-1)=1$; for $d=2p+1$ we likewise have $v_p(l^e-1)=1$. Given any active position $u$, choose $s$ with $z_{su}\ne0$, so that both $u,t$ occur in that $Y_s$. If their difference modulo $M$ had order greater than $p$, the difference between the corresponding two exponents modulo $p^r$ would have order at least $p^{a+2}$. Under the $e$th power of the affine permutation, the least common multiple of the orbit lengths of the two exponents would have to be divisible by $p^{a+1}$, because $l^e$ has order $p^{a+1}$ modulo $p^{a+2}$. Hence at least one orbit would have length at least $p^2>d$, a contradiction. Thus all positions lie in the coset of the subgroup of order $p$ containing $t$, contradicting the presence of at least $p+1$ positions.
\par\medskip\noindent\textbf{Step 4.}\quad
For the first two rows of the table, fix $t$ in the same way. There are more than $p$ active positions, so we can choose $u$ with $u-t$ of order at least $p^2$ modulo $M$, and then choose $z_{su}\ne0$. Absorb the $p$-parts of the terms of $Y_s$ into their exponents and combine terms congruent modulo $p^{r-1}$; their coefficients may lie in $F(\zeta_p)$. The proof of the first form of the difference lemma still applies to these coefficients, because the required linear independence holds over $F(\zeta_p)$. Each of the two selected positions retains at least one term. The difference between their exponents has order at least $p^{a+1}$ modulo $p^{r-1}$, so $p^{a+1}\le 2^{d-1}$. This already gives the exponent bound in the second row.
\par For $d=p+1$, each position has just one term. Let $S$ be the set of positions. Each nonzero difference modulo $M$ has fewer than $p$ representations. Otherwise, in the directed cycles formed by the corresponding step, $S$ would contain at most one incomplete consecutive segment, because $|S|=p+1$. If it contains a complete cycle, it can only consist of a cycle of $p$ points and an isolated point. The cross-cycle differences have opposite and distinct directions in the quotient group, and each directed difference has just one representation. If there is no complete cycle, the set is a consecutive segment of length $p+1$, the step has order at least $p^2$, and the endpoint difference is unique. Both cases contradict cancellation at the nonzero differences modulo $M$ in $Y_s\bar Y_s=d$.
\par Hence every relation at a nonzero difference modulo $M$ has fewer than $p$ terms and must cancel separately at each actual difference modulo $p^r$. The zero difference comes only from diagonal terms. The stronger form of the difference lemma gives $p^{a+2}\le 2^p$, proving the first row.
For the third row, expand $X_s$ directly; it contains at most $dp$ root-of-unity terms. If there were two distinct positions $t,u$ with $z_{st}z_{su}\ne0$, the difference between their exponents would have order at least $p^a$ modulo $p^{r-1}$. Combining terms as above and applying the difference lemma would give $p^a\le2^{dp-1}$, a contradiction. Hence for each $s$ there is only one nonzero position.

\label{ext:2:s14}
Fix a nonzero column $b_t$ and set $S_t=\{s:z_{st}\ne0\}$. Each nonzero $z_{st}$ then satisfies $|z_{st}|^2=dp$, so Parseval's identity gives
\[
 |S_t|=W_t/p\in\{1,2\}.
\]
If $|S_t|=1$, every component of $b_t$ is nonzero, contradicting $W_t=p<d$. If $|S_t|=2$, Fourier inversion shows that the zeros of $b_t$ are the positions at which the quotient of two characters attains a specified value; when nonempty, their number is $\gcd(d,s_1-s_2)$, where $s_1,s_2$ are the two frequencies. Because $d=2p+2$ and $W_t=2p$, there are exactly two zeros. The quotient therefore ranges over the $p+1$st roots of unity. The two Fourier coefficients have equal modulus, and away from the zeros the moduli are proportional to $|1-\zeta_{p+1}^j|$ for $1\le j\le p$, giving at least two distinct nonzero values. This contradicts the fact that all nonzero components of $b_t$ have modulus 1 and completes the proof of Theorem~\ref{ext:2:t4}.
\end{proof}
\begin{remark}
The third row of Theorem~\ref{ext:2:t4} applies only for sufficiently large odd exponents. The prime-power conditions in the first and second rows impose no additional arithmetic restrictions beyond the lower bound on the exponent. For $p=5,d=6$, the criterion for primes dividing the order exactly once also gives $4\mid h,3\mid h$.
\end{remark}
\begin{theorem}\label{classboundary}
Let $p\ge5$ be a prime and $a\ge1$. If $2p+1$ is prime, then
\[
 \CBH((2p+1)p^{2a+1},h)\text{ exists}\iff (2p+1)p^{a+1}\mid h.
\]
Furthermore, $\CBH(6\cdot5^{2a+1},h)$ exists if and only if $12\cdot5^{a+1}\mid h$.
\end{theorem}
\begin{proof}
The necessity for the odd prime-power factor follows from Theorem~\ref{ext:2:t4}, and the necessity for the other prime factors follows from Lemma~\ref{primeonce}. For sufficiency one may use \cite[Corollary 2.5]{DS}, or directly form a product of sequences of coprime lengths. For length $p^{2a+1}$ take $A(t+p^a y)=\zeta_{p^{a+1}}^{ty}\zeta_p^{y^2}$, where $0\le t<p^a$ and $0\le y<p^{a+1}$. At frequency $k$, write $y=j+pz$ and sum over $z$ to first impose $t\equiv-k\bmod p^a$; the remaining quadratic Gauss sum of length $p$ has modulus $\sqrt p$, so the full modulus is $p^a\sqrt p$. If the other factor $2p+1$ is prime, take the quadratic-phase sequence $z\mapsto\zeta_{2p+1}^{z^2}$ of that length. If $p=5,d=6$, use $C_6\cong C_2\times C_3$ and take the product of $(1,i)$ and $(1,\zeta_3,\zeta_3)$ from Lemma~\ref{frank}; the phases of the resulting length-6 sequence belong to $\mu_{12}$. Taking the product of either of these sequences with the length-$p^{2a+1}$ sequence on the coprime cyclic groups yields the matrix with the required phase order.

\end{proof}
\begin{corollary}\label{classpoints}
The following equivalences hold:
\[
\begin{array}{rl}
\CBH(750,h)\text{ exists}&\Longleftrightarrow 300\mid h,\\
\CBH(1375,h)\text{ exists}&\Longleftrightarrow 275\mid h,\\
\CBH(72283,h)\text{ exists}&\Longleftrightarrow 1763\mid h .
\end{array}
\]
\end{corollary}
\begin{proof}
The first two assertions follow directly from Theorem~\ref{classboundary}. For the third, take $p=41,d=43$. Theorem~\ref{ext:1:t5} and Lemma~\ref{primeonce} yield $41\mid h,43\mid h$. The product of the length-$41^2$ sequence $f(t+41y)=\zeta_{41}^{ty}$ and the length-$43$ sequence $g(z)=\zeta_{43}^{z^2}$ proves sufficiency. Theorem C of the public source \cite{PrimeOnce} explicitly excludes $\CBH(1375,11)$; this special case is not claimed again as new.
\end{proof}
The constructions at orders 750, 1375 and 72283 can be verified directly by theoretical arguments; the exact phase-difference counting program serves only as an independent check.
\begin{theorem}\label{Tdp}
Let $p$ be an odd prime, let $r,d,h$ be positive integers with $r\ge2$, $d\ge2$, $p\nmid dh$, and set $M=\operatorname{lcm}(d,h)$. For each prime divisor $q\mid d$, let $m_q$ be the largest divisor of $M$ coprime to $q$, with the convention $\ord_1(q)=1$. Suppose that every $q\mid d$ satisfies at least one of the following conditions:
\begin{itemize}
\item[(i)] $q^{p-1}\not\equiv1\pmod{p^2}$ and $p\nmid\ord_{m_q}(q)$;
\item[(ii)] $-1\in\langle q\bmod m_qp^r\rangle$,
\end{itemize}
Define
\[
 L_\ell(1)=\ell,\quad L_\ell(2u)=\ell^u\ (u\ge1),\quad
 L_\ell(2u+1)=\left\lceil\frac{(\ell+1)\ell^u}{2}\right\rceil\ (u\ge1),
 \qquad B(d)=\prod_{\ell^e\parallel d}L_\ell(e).
\]
If $p^{r-2}(p-1)B(d)>d$, or if $p=3$ and
$(2\cdot3^{r-2}+1)B(d)>d$, then $\CBH(dp^r,h)$ does not exist.
In particular, when $d$ is square-free or $(p,d)=(3,8)$, the stated arithmetic conditions suffice for nonexistence.
\end{theorem}

\begingroup

\begin{proof}
\par\medskip\noindent\textbf{Step 1.}\quad
Set $b=p^{r-1}$, $\xi=\zeta_{p^r}$, $\omega=\xi^b$, $K=\Q(\zeta_M,\omega)$, and $L=K(\xi)$.
Suppose the first row of a counterexample is $A(g,x)$ on $C_d\times C_{p^r}$, and define
\[
X_s=\sum_{g,x}A(g,x)\zeta_d^{sg}\xi^x\quad(s\in C_d).
\]
By \eqref{perfect}, we have $X_s\overline{X_s}=dp^r$. Let $\sigma$ fix $\zeta_M$ and send $\xi$ to $\xi^{1+p}$. Then $\sigma$ generates $\operatorname{Gal}(L/K)$ and has order $b$. Above $p$, $\sigma$ belongs to the inertia group. If $q\mid d$ satisfies condition (i), then
$q^{(p-1)\ord_{m_q}(q)}$ generates the subgroup $1+p\Z$ modulo $p^r$ and equals 1 modulo $m_q$. Thus some power of $q$ equals $1+p$ modulo $p^r$ and equals 1 modulo $m_q$, so $\sigma$ belongs to the decomposition group above $q$: on the $q$-power part, the inertia group completes it to the identity. Under condition (ii), complex conjugation fixes every prime ideal above $q$; the valuations of $X_s$ at these ideals are half those of $dp^r$, and hence are also invariant under $\sigma$.
Therefore $\sigma(X_s)/X_s$ is an algebraic unit of modulus 1 under all embeddings, hence a root of unity. Its product along the $\sigma$-orbit is 1, so its part of order coprime to $p$ must be 1. Writing the $p$-power part as $\xi^a$, the relation
\[
 v_p\left(\sum_{j=0}^{b-1}(1+p)^j\right)=r-1
\]
gives $p\mid a$. Hence there exists $t$ such that $\sigma(X_s)/X_s=\xi^{pt}$, that is, $X_s\in\xi^t K$.

\par\medskip\noindent\textbf{Step 2.}\quad
Expand in the integral basis $1,\xi,\ldots,\xi^{b-1}$ and set
\[
 B_t(g)=\sum_{y=0}^{p-1}A(g,t+by)\omega^y,\quad
 P_t(Z)=\sum_{g=0}^{d-1}B_t(g)Z^g .
\]
For every $s$ there is exactly one $t$ such that $P_t(\zeta_d^s)\ne0$, and the square of the modulus of that value is $dp^r$. Denote the corresponding frequency sets by $S_t$; they partition $C_d$. If $S_t$ is empty, Fourier inversion gives $B_t(g)=0$ identically; because $p\nmid M$, the polynomial $\Phi_p$ is irreducible over $\Q(\zeta_M)$, so $A(g,t+by)$ is constant in $y$. On the other hand, applying Parseval's identity to all characters of the quotient group $C_d\times C_b$ gives
\[
\sum_{t,g}\left|\sum_y A(g,t+by)\right|^2=dp^r.
\]
Each empty block contributes $dp^2$, so at least $p^{r-2}(p-1)$ of the sets $S_t$ are nonempty.

If $p=3$, the number of empty blocks is strictly less than $3^{r-2}$. Otherwise their contribution would exhaust the right side of the Parseval identity, forcing all three-term sums of roots of unity in the other blocks to vanish. This requires ratios that are third roots of unity, contradicting $3\nmid h$. Hence in this case there are at least $2\cdot3^{r-2}+1$ nonempty blocks.

\par\medskip\noindent\textbf{Step 3.}\quad
Fix $s\in S_t$ and consider the frequencies in the coset of the subgroup of order $\ell^e$ containing $s$. Divide $P_t$ successively by the monic linear factors corresponding to its zeros. The coefficients of the quotient remain algebraic integers. Use the normalized valuation $v_\ell(\ell)=1$; the valuation lower bound contributed by each zero is the same as that contributed by its conjugate. Since the valuations of a nonzero value and its conjugate sum to exactly $e$, the sum of the valuation lower bounds from the zeros is at most $e/2$.
In the coset, there are $\varphi(\ell^j)$ frequencies whose difference from $s$ has order $\ell^j$, and each contributes $1/\varphi(\ell^j)$ to the valuation sum. The total contribution for $j=1,\ldots,e$ is $e$, so the points of $S_t$ other than $s$ in the coset must contribute at least $e/2$. To minimize the number of points, first select the points with the greatest contributions. If $e=2u$, the first $u$ layers together with $s$ contain $\ell^u$ points. If $e=2u+1$, at least $\lceil\varphi(\ell^{u+1})/2\rceil$ additional points are required. Hence every nonempty section has size at least $L_\ell(e)$.
\par If $e=1$, every nonempty section occupies more than half the coset. Since the sets $S_t$ partition the frequencies, the entire coset must belong to one $S_t$, so $L_\ell(1)$ may be replaced by $\ell$. By the Chinese remainder theorem the prime-power directions are direct-product coordinates. Starting from one point of $S_t$, allow one coordinate at a time to vary. Distinct prefixes already obtained give disjoint sections in the new direction, each with at least the corresponding $L_\ell(e)$ points. Induction gives $|S_t|\ge B(d)$. Multiplying this by the lower bound on the number of nonempty blocks proves Theorem~\ref{Tdp}.
\end{proof}

\begin{theorem}\label{T9977}
$\CBH(99,77)$ does not exist.
\end{theorem}

\begin{proof}
Take $p=3,r=2,d=11,h=77$, retain the notation $K,L,\xi,\omega,\sigma,X_s$ from the preceding proof, and set $R_s=\sigma(X_s)/X_s$. We first show that $R_s=R_0$.
Fix any prime ideal above 11 and use $\pi=\zeta_{11}-1$ as local uniformizer, with $v(\pi)=1$. The conductor contains 11 to the first power only. Set $z_s=(\zeta_{11}^s-1)/\pi$, so $z_s$ has residue $s$. Write $X_s$ and $\overline{X_s}$ as $F(z_s)$ and $H(z_s)$ respectively, where $F,H$ have degree at most 10. Expanding $(1+\pi z_s)^g$ and $(1+\pi z_s)^{(-g)\bmod11}$ shows that the valuation of the coefficient of degree $k$ is at least $k$. Let $a,b$ be the minimum coefficient valuations of the two polynomials. Since $F(z_s)H(z_s)=99$, we have $a+b\le10$. Divide each polynomial by the corresponding power of the uniformizer and reduce, obtaining nonzero polynomials of degrees at most $a,b$, respectively. If $a+b<10$, their product vanishes at 11 points, a contradiction. Thus $a+b=10$, and the product takes the same nonzero constant value at all 11 points. Its degree is at most 10, so it is identically that constant, and both factors are constant. Therefore $X_s/X_0$ is a unit at every prime ideal above 11 and reduces to 1 there.

It follows that $R_s/R_0=\sigma(X_s/X_0)/(X_s/X_0)$ is a unit above 11 and reduces to 1; it is also a unit above 3 because $\sigma$ belongs to the inertia group, and is automatically a unit at every other prime. Its modulus is 1 under all complex embeddings, so it is a root of unity. Denote this quotient by $u$. As the product of its three $\sigma$-conjugates is 1, $N_{L/K}(u)=1$. The part of the root-of-unity group of order coprime to 3 is fixed by $\sigma$, so the cube of that part is 1 and its order is coprime to 3; it must be 1. Write the remaining part as $u=\xi^e$ (the 3-part of the conductor of $L$ is 9). From $\sigma\xi=\xi^4$ we obtain $N_{L/K}(u)=\xi^{(1+4+7)e}=\xi^{12e}=1$, so $3\mid e$, that is, $u\in\mu_3$. Reduction above 11 is injective on $\mu_3$, and hence $R_s=R_0$.
Fourier inversion in $g$ gives $Y_g=\sum_x A(g,x)\xi^x$ satisfying $\sigma(Y_g)=R_0Y_g$. If any nonzero $Y_g$ contained just one basis coefficient, then $R_0$ would be a third root of unity and all $X_s$ could have only the same single label, contradicting the lower bound on nonempty blocks in the preceding proof.
Write a nonzero $Y_g=a+b\xi+c\xi^2$, where $a,b,c$ are nontrivial length-3 Fourier sums of three 77th roots of unity. The three relative conjugates have equal modulus, and the length-3 autocorrelation gives
\begin{equation}\label{99eq}
 b\bar a+c\bar b+\omega^{-1}a\bar c=0.
\end{equation}
If exactly two basis coefficients were nonzero, \eqref{99eq} would have exactly one nonzero term, which is impossible. Therefore $a,b,c$ are all nonzero.

The following finite-field certificate excludes \eqref{99eq}. Take either prime $P=700001149$ or $840002857$, both satisfying $231\mid P-1$ and $9\nmid P-1$. Let $R$ be a primitive 231st root, and send $\omega,\zeta_{77}$ to $R^{77},R^3$, respectively. Denote the formal conjugates (invert each root before reduction) by $A,B,C$, respectively. Normalize each nonconstant triple by a common phase and cyclic shifts, choosing its lexicographically least representative $(1,\zeta_{77}^i,\zeta_{77}^j)$; there are 1976 classes. Multiplication by $\mu_{231}$ recovers every possible coefficient. The certificate checks that every representative and its formal conjugate are nonzero. Since the equation is homogeneous, the root-of-unity factor of $a$ can be fixed, and only the 231 factors of $b$ need be enumerated.

Set $u=\omega^{-1}$ and $D=bB-aA$. Equation \eqref{99eq} and its formal conjugate form linear equations in $c,C$. If $D=0$, then $bB=aA$. Compatibility requires $b^2A=ua^2B$; substituting $B=aA/b$ and cancelling the nonzero factors gives $(b/a)^3=u$. Since $u$ is a primitive third root, this would require a ninth root in the multiplicative group, contradicting $9\nmid P-1$. Otherwise Cramer's rule gives
\[
 c=\frac{-b^2 A+ua^2 B}{D},\qquad
 C=\frac{-B^2a+\omega A^2b}{D}.
\]
The program \texttt{verify99.cpp} enumerates all classes of $a,b$ and factors of $b$; it uses $cC$ to look up candidates and checks whether the quotient of $c$ by a candidate representative is a 231st root (a necessary condition, requiring no converse). Neither prime yields a candidate. The verification package accompanying the English supplementary material contains \texttt{CBH\_A/audit/verify99.cpp} and the logs for both moduli documenting the replay. Since the cyclotomic integral-coefficient relation would still hold in the residue field, the original equation has no solution.
\end{proof}
\endgroup

\section{Existence of circulant Butson--Hadamard matrices}
This section applies the local divisibility and support restrictions in Section 3, together with known constructions, to discuss existence for the respective composite orders. Auxiliary arguments used for more than one order are given at their first occurrence.
\subsection{\texorpdfstring{{\normalsize Orders $2p^2$ and $3p^2$}}{Orders 2p2 and 3p2}}
\begin{lemma}\label{descent}
Let $p\ge5$ be prime, with $p\nmid M$. Put $K=\Q(\zeta_M,\zeta_p)$, $L=K(\xi)$, and $\xi=\zeta_{p^2}$. If $X\in\OO_L$ satisfies
\[
 X\overline X=Dp^2,\qquad D\in\{3,4\},
\]
then there exist $0\le t<p$ and $Y\in\OO_K$ such that $X=\xi^tY$.
\end{lemma}
\begin{proof}
\par\medskip\noindent\textbf{Step 1}\quad
Since $\OO_L=\OO_K[\xi]$ and $[L:K]=p$, there is a unique expansion
$X=\sum_{t=0}^{p-1}b_t\xi^t$, $b_t\in\OO_K$. Put $\omega=\xi^p$, $\lambda=1-\omega$, and write $c_t=b_t\xi^t$. Applying the $p$ automorphisms of $L/K$ to the norm relation gives
$|\sum_t c_t\omega^{ut}|^2=Dp^2$ ($u\in C_p$). Thus $c_t$ is a sequence with constant spectral modulus, allowing zero entries. By the Fourier calculation in \eqref{perfect},
\begin{equation}\label{supportEq}
 \sum_t b_t\overline{b_t}=Dp^2,\qquad
 \sum_t c_{t+v}\overline{c_t}=0\quad(0\ne v\in C_p).
\end{equation}
Choose any prime ideal above $p$ and normalize $v(\xi-1)=1$. Then $v(\lambda)=p$, $v(p)=p(p-1)$, and $v(K^\times)=p\Z$. Write
\[
 X=\sum_{j=0}^{p-1}d_j(\xi-1)^j,\qquad A_0=v(X)=p m+r,\quad 0\le r<p.
\]
The valuations $v(d_j)+j$ of the nonzero terms are distinct modulo $p$, so their minimum is exactly $A_0$ and occurs only at index $r$. Hence $v(d_j)\ge pm$ for every $j$ and $v(d_r)=pm$. The binomial change of basis from $\{\xi^t\}$ to $\{(\xi-1)^j\}$ is an invertible triangular transformation over the integers, so $\min_t v(b_t)=pm$ and
\[
 B(Z)=\lambda^{-m}\sum_{t=0}^{p-1}b_tZ^t
\]
is integral in the local base field, while the residual polynomial has a zero of multiplicity exactly $r$ at $Z=1$.
By $X\bar X=Dp^2$ and $p\nmid D$, we have $v(\bar X)=2p(p-1)-A_0$. Apply the same argument to $\bar X=\sum_t\bar b_t\xi^{-t}$ using $\xi^{-1}-1$ as a uniformizer, and write
\[
 A_1=v(\bar X)=p m'+r',\quad 0\le r'<p.
\]
Then $v(\bar b_t)\ge pm'$, and the normalized residual polynomial has multiplicity $r'$ at 1. If $r=0$, then $r'=0$ and $m+m'=2(p-1)$; if $r>0$, then $r'=p-r$ and $m+m'=2(p-1)-1$. Consequently for
\[
 \beta_t=\frac{b_t\bar b_t}{p^2}
\]
we have $v(\beta_t)\ge0$ (when $r=0$) or $v(\beta_t)\ge-p$ (when $r>0$). Since the uniformizer $\lambda$ has valuation $p$ and this argument applies at every prime ideal above $p$, it follows that $\lambda\beta_t\in\OO_K$; integrality at other prime ideals follows because the denominator contains only the prime $p$. By Lemma \ref{traceineq} and $\sum_t\beta_t=D$,
\begin{equation}\label{supportBD}
 |\supp(c)|\le D.
\end{equation}

\par\medskip\noindent\textbf{Step 2}\quad
A two-point support has a uniquely represented nonzero directed difference. If a three-point support has no such difference, its six nonzero ordered differences must lie in a single pair of opposite nonzero elements (the difference set is symmetric and each difference occurs at least twice). Translating one point to 0, the set must be $\{0,d,-d\}$, where $2d\in\{d,-d\}$, and hence $3d=0$ ($d\ne0$); this is impossible for $p\ge5$. A unique directed difference corresponds to a single nonzero product in \eqref{supportEq}, so neither a two-point nor a three-point support is possible. This completes the proof when $D=3$.

Now suppose $D=4$ and the support has four points. The normalized trace of every nonzero $\beta_t$ is then 1.

\smallskip
\par\medskip\noindent\textbf{Case 1 ($p\ge7$)}\quad
First assume $p\ge7$.
Lemma \ref{traceineq} gives $\beta_t=1$, so the four terms have equal modulus. First consider whether the four-point set has a unique directed difference. For $p\ge11$, this combinatorial conclusion follows from the unique-difference result cited by Leung and Schmidt \cite{Unique}; we include a short proof to handle $p=7$ as well. If there is a three-term arithmetic progression, an affine transformation gives $\{0,1,2,b\}$. If difference 2 is not unique, then $b\in\{-2,-1,3,4\}$. For $p\ge11$, each of these four sets has a unique extreme directed difference (the span of the integer representatives is at most 4, so there is no identification modulo $p$). If there is no three-term arithmetic progression but a directed difference is repeated, the support is a parallelogram, which can be translated to $\{\pm u,\pm v\}$. If neither $2u,2v$ is a unique difference, then $v=\pm3u$ and $u=\pm3v$, forcing $p$ to divide 8 or 10, a contradiction.

For $p=7$, in the arithmetic-progression case above, $b=-1,3$ yields four consecutive points with a unique difference; $b=-2,4$ both yield $\{0,1,2,4\}$ under affine transformations. In the case without an arithmetic progression there is also a unique difference. For the remaining set $\{0,1,2,4\}$, the four nonzero coefficients have modulus 1 after division by the first. Since autocorrelations at differences 1 and 2 vanish, they are respectively
\[
 1,\quad r,\quad -r^2,\quad -r^4.
\]
The two cross terms at difference 3 sum to $-r^3-r^{-4}=0$, i.e., $r^7=-1$. But the original coefficients have the form $\xi^t b_t$, and after the affine transformation and overall normalization we have $r\in\xi^uK$, where $u\not\equiv0\pmod7$. From $r^7=-1$ we obtain $r\in\mu_{14}\subset K$, a contradiction.

\smallskip
\par\medskip\noindent\textbf{Case 2 ($p=5$)}\quad
Now assume $p=5$.
The support is precisely $C_5$ with one point removed. If some $\beta_t$ is not an algebraic integer, then $r\ne0$ at some prime ideal above $5$. By the exact valuation calculation above, the two normalized residual polynomials have multiplicities $r$ and $5-r$ at 1. A nonzero residual polynomial of degree less than 5 with a zero of multiplicity $j$ at 1 must have at least $j+1$ nonzero terms. Indeed, if it has only $s\le j$ terms with distinct exponents $m_i\in\{0,\ldots,4\}$, setting its first $s$ Taylor coefficients to zero yields the matrix $(\binom{m_i}{k})_{0\le k<s,\,1\le i\le s}$. Its determinant is $\prod_{i<i'}(m_{i'}-m_i)/\prod_{k=0}^{s-1}k!$, nonzero in the residue field of characteristic 5, forcing all coefficients to vanish, a contradiction. Thus the two polynomials have supports of size at least $r+1$ and $6-r$ respectively. Both lie within the four-point support, so their intersection contains at least three points. At the intersection $v(\beta_t)=-5$, so at least three of the $\beta_t$ are nonintegral.

By Lemma \ref{traceineq}, the four deviations $\beta_t-1$ are all among $0,\pm U,\pm V$, where $(U/V)^2=(3+\sqrt5)/2$ is irrational. Thus $U/V$ is irrational and the deviations sum to zero. Consequently, if at least three terms are nonintegral, then all four are nonintegral and form two pairs of opposite deviations.

If the two pairs of deviations coincide, an appropriate Galois conjugation yields two pairs $\pm U$ ($U,V$ arise from the same irreducible quartic equation $5X^4-5X^2+1=0$; $U^2$ has degree 2, and if $U\in\Q(\sqrt5)$, the square of its rational norm would have to equal $1/5$, a contradiction). Choose the directed difference $d\ne0$ between the two larger terms. Removing the missing vertex from the directed five-cycle with step $d$ in $C_5$ produces a four-vertex path. There are therefore exactly three autocorrelation terms: the modulus of the large--large term (divided by $25$) is $1+U$, while each of the other two edges meets at least one small term, so the sum of their moduli is at most $2\sqrt{1-U^2}$, strictly less than the former.

If the two pairs of deviations differ, again choose the directed difference between the two large terms. The modulus of the large--large term is $\sqrt{(1+U)(1+V)}$. The other two path edges either each join a large and a small term, or one joins large--small and the other small--small. Write the square roots of the large terms as $a=\sqrt{1+U}>b=\sqrt{1+V}$ and those of the small terms as $d=\sqrt{1-V}>c=\sqrt{1-U}$. The sum of the products on the two edges is at most $ad+bc$: if both edges are large--small, since the path already contains the large--large edge, they must use different large and different small vertices, so the rearrangement inequality applies. If one edge is small--small, its product is at most $bc$ and that of the other is at most $ad$. Hence the sum of the moduli of the other two terms is at most
$\sqrt{(1+U)(1-V)}+\sqrt{(1+V)(1-U)}$. Since
\[
 \sqrt{(1+U)(1+V)}>
 \sqrt{(1+U)(1-V)}+\sqrt{(1+V)(1-U)},
\]
the zero autocorrelation condition is again violated. Rational checks of these two strict inequalities are given in Appendix A of the supplementary material\cite{Supp}.

If all four $\beta_t$ are integral, the equality condition for integers in Lemma \ref{traceineq} gives that all equal 1. Translate the support to $\{1,2,3,4\}$, and denote the three successive ratios by $r_1,r_2,r_3$. Autocorrelation at difference 1 gives $r_1+r_2+r_3=0$. Since all three moduli are 1, the ratios are a permutation of $r,r\nu,r\nu^2$, where $\nu$ is a primitive cube root of unity. Autocorrelation at difference 2 gives
\[
 r_1r_2+r_2r_3+(r_1r_2r_3)^{-1}=0.
\]
Using $r_1+r_2+r_3=0$, this becomes $-r_2^2+(r_1r_2r_3)^{-1}=0$. Since $r_1r_2r_3=r^3$ and $r_2/r\in\mu_3$, we obtain $r^5\in\mu_3$, and hence $r^{15}=1$. But the three successive ratios belong to $\xi K$, so $r\in\xi K$. Now $\mu_{15}$ is contained in $K(\zeta_3)$, whose conductor still has exponent 1 at 5 and thus cannot contain $\xi=\zeta_{25}$, a contradiction.

Thus only a singleton support remains in \eqref{supportBD}, so $X=\xi^tY$.
\end{proof}
\begin{lemma}\label{T4p}
Let $D\in\{3,4\}$, and let $p\ge5$ be prime. If $\CBH(Dp^2,h)$ exists, then $p\mid h$.
\end{lemma}
\begin{proof}
Let $D=3$ or $4$, $p\ge5$, and let $A$ be a perfect $h$-phase sequence on $C_D\times C_{p^2}$. Suppose to the contrary that $p\nmid h$. For $0\le s<D$, define
\[
 f_s(x)=\sum_{j=0}^{D-1}A(j,x)\zeta_D^{sj},\qquad
 X_s=\sum_{x=0}^{p^2-1}f_s(x)\xi^x .
\]
where $\xi=\zeta_{p^2}$. Set $M=\operatorname{lcm}(D,h)$; then $p\nmid M$ and $|X_s|^2=Dp^2$. Write
\[
 X_s=\sum_{t=0}^{p-1}\xi^t\sum_{y=0}^{p-1}f_s(t+py)\omega^y,\qquad \omega=\zeta_p.
\]
Lemma \ref{descent} shows that for each $s$ the inner sum is nonzero for just one $t$. Since $\Phi_p$ is irreducible over $\Q(\zeta_M)$, the vanishing of the inner sum is equivalent to $f_s(t+py)$ being constant in $y$. Thus the four or three frequencies together are nonconstant on at most $D$ blocks.

On the other hand, put $B_{t,j}=\sum_y A(j,t+py)$. Summing the autocorrelations at shifts in the subgroup $\{(0,pk):0\le k<p\}$ of $C_D\times C_{p^2}$ gives
\begin{equation}\label{blockenergy}
 \sum_{t,j}|B_{t,j}|^2
 =\sum_{k=0}^{p-1}R_A(0,pk)=Dp^2.
\end{equation}
The first equality sums each ordered pair $(y,y+k)$ once for fixed $(t,j)$; in the second equality only the zero shift contributes. The identity also holds for $p=3$.
For any wholly constant block (i.e., all $f_s$ are constant at that $t$), Fourier inversion shows that each $A(j,t+py)$ is constant in $y$, already contributing $Dp^2$. There is at most one wholly constant block, giving $p\le D+1$. For $D=3$, this contradicts $p\ge5$. It also contradicts $D=4$ and $p\ge7$.

When $D=4,p=5$, exactly one of the five blocks is wholly constant, and the other four correspond to four distinct nonconstant frequencies. In the remaining four blocks, \eqref{blockenergy} forces all $B_{t,j}$ to vanish. Thus the other three frequencies are identically zero in each remaining block. By four-point Fourier inversion, the only nonzero frequency has value $4u_y$, where $u_y=A(0,t+5y)$ is a root of unity. For this frequency, $X_s=\xi^t4\sum_yu_y\omega^y$, while $|X_s|^2=100$, so
\[
 \left|\sum_y u_y\omega^y\right|^2=25/4 .
\]
The left-hand side is an algebraic integer, but the right-hand side is a nonintegral rational number, a contradiction.

Hence in both cases $p\mid h$.
\end{proof}
\begin{theorem}\label{T2p}
Let $p$ be an odd prime and let $h$ be a positive integer. Then
\[
\CBH(2p^2,h)\text{ exists}\quad\Longleftrightarrow\quad 4p\mid h.
\]
\end{theorem}

\begin{proof}
\par\medskip\noindent\textbf{Necessity}\quad
Let $A$ be a perfect sequence of phase order $h$ on $C_2\times C_{p^2}$. Assume to the contrary that $p\nmid h$. Write
\[
 f_\pm(x)=A(0,x)\pm A(1,x),\quad
 \xi=\zeta_{p^2},\quad \omega=\xi^p,\quad
 X_\pm=\sum_{x=0}^{p^2-1}f_\pm(x)\xi^x .
\]
We have $X_\pm\overline{X_\pm}=2p^2$. Let $K=\Q(\zeta_h)$, choose $\mathcal P\mid p$, and extend its valuation to $K(\xi)$, normalized by $v(1-\xi)=1$. Put $e=p(p-1)$, so $v(p)=e$.

\par\medskip\noindent\textbf{Step 1}\quad
First prove the following local restriction: for each $t\in\{0,\ldots,p-1\}$, the ordered pair
\begin{equation}\label{twovalues}
  (A(0,t+py),A(1,t+py)),\qquad 0\le y<p
\end{equation}
takes at most two values. For either sign, since $v(X_\pm)+v(\overline{X_\pm})=2e$, the valuation on at least one side is not less than $e$. If $F(Z)=\sum_{x=0}^{p^2-1}c_xZ^x$ ($c_x\in\OO_K$) and $v(F(\xi))\ge e$, then
\[
 (Z-1)^e\mid F(Z)\pmod{\mathcal P}.
\]
Indeed, on expansion in $Z-1$, the valuations of the coefficients are multiples of $e$; the nonzero terms of degree less than $e$ remaining after reduction have different valuations less than $e$ and cannot be canceled by other terms. In characteristic $p$,
\[
 (Z-1)^e=1+Z^p+\cdots+Z^{(p-1)p}.
\]
Since the degree of the quotient is at most $p-1$, for fixed $t$ all the $c_{t+py}$ have the same reduction. Apply this conclusion to $X_\pm$. If the conjugate has the higher valuation, replace $\xi$ by $\xi^{-1}$ with coefficients $\overline{f_\pm(x)}$; the same argument applies.

Write the reduced ordered pair as $(u,v)$ ($u,v\ne0$). For the plus and minus signs, respectively, one obtains one of the conditions in the original or inverse coordinates, namely
\[
 u+v=C\ \text{or}\ u^{-1}+v^{-1}=C',\qquad
 u-v=D\ \text{or}\ u^{-1}-v^{-1}=D'.
\]
If both conditions use either original or inverse coordinates, $(u,v)$ is unique. In a mixed case, for instance $u+v=C$ and $u^{-1}-v^{-1}=D'$, substituting $v=C-u$ gives
\[
 D'u(C-u)=C-2u.
\]
Over a field of odd characteristic this is a nonzero equation of degree at most two (linear when $D'=0$). Apply the same argument to $(u^{-1},v^{-1})$ for the other mixed case. Since reduction is injective on $\mu_h$, the pair in \eqref{twovalues} takes at most two values.

\par\medskip\noindent\textbf{Step 2}\quad
Now fix one sign. Write $f_\pm(t+py)=c_t+d_t\mathbf 1_{S_t}(y)$. In a constant block put $d_t=0$; in a nonconstant block take $1\le |S_t|\le p-1$. Since $X_\pm\ne0$, at least one $d_t\ne0$. We have
\[
 X_\pm=\sum_t \xi^t d_t\sum_{y\in S_t}\omega^y.
\]
The inner sum is congruent to $|S_t|$ modulo $1-\xi$, so it is a unit. Let
\[
 m_0=\min_{d_t\ne0}v_{\mathcal P}(d_t),\qquad
 m_1=\min_{d_t\ne0}v_{\mathcal P}(\overline{d_t}),
 \quad v_{\mathcal P}(p)=1 .
\]
After dividing $X_\pm$ by $p^{m_0}$ in the local ring of the chosen prime ideal, its expansion modulo $(\xi-1)^p$ agrees with the expansion at $\xi$ of the polynomial of degree at most $p-1$ with coefficients $(d_t/p^{m_0})|S_t|$, since $v(1-\omega)=p$. The reduced polynomial is nonzero and its root multiplicity at 1 is at most $p-1$. Hence
\[
 v(X_\pm)=em_0+r_0,\qquad
 v(\overline{X_\pm})=em_1+r_1,\qquad 0\le r_0,r_1\le p-1 .
\]
More precisely, at least one of the coefficients $(d_t/p^{m_0})|S_t|$ is a unit, and all coefficients lie in the local integer ring of the unramified base field. The degree of the first nonzero reduced coefficient in the expansion at $Z=1$ is $r_0$. Lower-degree coefficients with positive $p$-valuation have valuation at least $e$, and errors from replacing $\omega^y$ by 1 have valuation at least $p$; neither can cancel the leading term. The second expression follows similarly by using the conjugate coefficients and expanding in $\xi^{-1}$. Substitution into the product norm yields
$e(m_0+m_1)+r_0+r_1=2e$. Since $2(p-1)<e$, we obtain $m_0+m_1=2$ and $r_0=r_1=0$. Therefore each $d_t\overline{d_t}$ has valuation at least 2 at $\mathcal P$. This holds for every $\mathcal P\mid p$, so
\[
 (f_\pm(t+py)-f_\pm(t+pz))
 \overline{(f_\pm(t+py)-f_\pm(t+pz))}\in p^2\OO_K .
\]
\par\medskip\noindent\textbf{Step 3}\quad
The first row cannot have nonzero period $p$. Thus two different ordered pairs $(a,b)$ and $(c,d)$ occur within the same block. Summing the squared moduli of the differences for both signs and using the parallelogram identity gives $2(|a-c|^2+|b-d|^2)\in p^2\OO_K$. Since $p$ is odd, 2 is invertible in $\OO_K/p^2\OO_K$, and hence
\[
 \beta=\frac{|a-c|^2+|b-d|^2}{p^2}\in\OO_K .
\]
Under every embedding $0<\sigma(\beta)\le 8/p^2<1$ (including $p=3$), contradicting the fact that the norm of a nonzero algebraic integer is a nonzero integer. This proves $p\mid h$. Lemma \ref{primeonce} also gives $4\mid h$, hence $4p\mid h$.

\par\medskip\noindent\textbf{Sufficiency}\quad
Conversely, if $4p\mid h$, use Lemma \ref{frank} and take the direct product of the sequence $(1,i)$ and $f$ on $C_2\times C_{p^2}\cong C_{2p^2}$.
\end{proof}

\begin{remark}
The existing literature\cite{DS} explicitly excludes $\CBH(2p^2,2p)$; the necessity of $4\mid h$ is given in \cite{YD}. The four-phase and related pure power-of-two phase special cases were treated by Kline \cite{Kline} and are not counted as new results here. The key independently established here is $p\mid h$ for general phases.
\end{remark}
\begin{theorem}\label{T3p}
Let $p>3$ be prime, and let $h$ be a positive integer. Then
\[
\CBH(3p^2,h)\text{ exists}\quad\Longleftrightarrow\quad 3p\mid h.
\]
\end{theorem}
\begin{proof}
Taking $D=3$ in Lemma\ref{T4p} yields $p\mid h$, and Lemma\ref{primeonce} yields $3\mid h$. Conversely, if $3p\mid h$, take the direct product of the two perfect sequences in Lemma\ref{frank} on $C_3\times C_{p^2}\cong C_{3p^2}$. All the resulting phases belong to $\mu_h$, so the matrix exists.
\end{proof}
For example, the phase conditions for orders 18, 50, and 98 are $12\mid h$, $20\mid h$, and $28\mid h$, respectively; the condition for order 75 is $15\mid h$. These are merely direct consequences of the general theorems.
\subsection{\texorpdfstring{{\normalsize Order $4p^r$}}{Order 4pr}}
\begin{lemma}\label{CBH-B-L3} In a cyclic group of odd prime-power order, a three-point set with no unique nonzero directed difference must be a coset of a subgroup of order 3. If a four-point set has no unique nonzero directed difference, the subgroup generated by its differences can have order only 5 or 7.

\end{lemma}
\begin{proof}
There are six differences among three points. If the differences occur in opposite pairs and each occurs at least twice, there can be only one pair of distinct opposite differences. After translation the points are \(0,d,-d\) with \(3d=0\).

If the four points contain a three-term arithmetic progression, write them as \(0,d,2d,b\). If \(b\notin\langle d\rangle\), the three directed differences from the first three points to \(b\) are distinct and are separated, in the quotient group, from the differences in the opposite direction and the internal differences. Hence we may write \(d\) as 1 in \(\langle d\rangle\). When the order is at least 9, repetition of the difference 2 forces the fourth point to be one of \(-2,-1,3,4\). In each case the span of the integer representatives is at most 4, and the difference between the two extremes is unique. A group of order 3 cannot contain four points.

If there is no three-term arithmetic progression, a repeated difference involves four points. After translation the support is \(\{u,-u,v,-v\}\). Repetition of the difference \(2u\) forces \(v=\pm3u\), and repetition of \(2v\) forces \(u=\pm3v\). Thus \(8u=0\) or \(10u=0\), which in a group of odd order permits only order 5.
\end{proof}
\begin{lemma}\label{CBH-B-L2}
Let $p$ be an odd prime, $r\ge3$, $a=\lfloor(r-1)/2\rfloor$, $P=p^a$, $m=p^{r-a}$, and $T=p^r/P^2$. Suppose that $\CBH(4p^r,h)$ exists and $v_p(h)\le a$. Put $H=\mathrm{lcm}(4,h,P)$, $K=\Q(\zeta_H)$, $\xi=\zeta_{p^r}$, and $\lambda=1-\zeta_P$. Write the first row as a function $A(j,x)$ on $C_4\times C_{p^r}$. Define
\[
 B_{j,t,k}=\sum_{y=0}^{P-1}A(j,t+my)\zeta_P^{ky},\qquad
 b_{s,t,k}=\sum_j i^{sj}B_{j,t,k},\qquad
 W_{t,k}=P^{-2}\sum_j|B_{j,t,k}|^2,
\]
where $0\le t<m$, $k\in C_P$, $s\in C_4$, and $i=\zeta_4$. For each $t$ we have $\sum_k W_{t,k}=4$; for $p\nmid k$, we have
\[
 \sum_tW_{t,k}=4T,\qquad \lambda W_{t,k}/T\in\OO_K,
\]
and every autocorrelation of the vector $(\xi^{kt}b_{s,t,k})_{t\in C_m}$ at a nonzero shift vanishes.
\end{lemma}
\begin{proof}
For $p\ge5$, the energy and integrality equalities follow directly from Lemma\ref{ext:1:t4} (take $d=4$ and note that $B$ and $b$ here are not normalized by $P^{-1}$). To treat $p=3$ and the autocorrelation property simultaneously, we give a common derivation. The first equality is the \(P\)-point Parseval identity. Fix a unit \(k\). We have \(X_{s,k}=\sum_t b_{s,t,k}\xi^{kt}\), where $X_{s,k}=\sum_{j,x}i^{sj}A(j,x)\xi^{kx}$. The extension \(L/K\) ($L=K(\xi)$) has degree and ramification index at \(p\) both equal to \(m\). The relative automorphisms send \(\xi^k\) to \(\xi^k\zeta_m^v\), with \(v\) ranging over \(C_m\). All these conjugates have squared modulus \(4p^r\). Hence \(\sum_t|b_{s,t,k}|^2=4p^r\), and \(c_t=\xi^{kt}b_{s,t,k}\) has zero nontrivial periodic autocorrelations in \(C_m\). Applying Parseval over \(s\) yields \(\sum_t W_{t,k}=4T\).

Take any valuation above \(p\), normalized by \(v(1-\xi)=1\). Then \(v(K^\times)=m\mathbb Z\), \(v(\lambda)=m\), and \(v(p)=me\) ($e=\varphi(P)$). Expand \(X_{s,k}\) in \((\xi^k-1)^j\), \(0\le j<m\). The nonzero terms have distinct valuations modulo \(m\); the change of basis is an integral invertible triangular transformation. Hence each \(b_{s,t,k}\) has valuation at least \(m\lfloor v(X_{s,k})/m\rfloor\). Expand the conjugate similarly in powers of \(\xi^{-k}-1\). The sum of the original valuations on the two sides is \(rme\), and rounding down loses at most \(m\) in total. Thus \(\lambda |b_{s,t,k}|^2/p^r\) is an algebraic integer. There is no denominator issue away from \(p\). Sum and use \(\sum_s|b_{s,t,k}|^2=4P^2 W_{t,k}\); at \(p\) we may divide by 4, and the denominator of \(W_{t,k}\) contains only \(p\); hence the claim holds.

\end{proof}

\begin{lemma}\label{highpower}
Let $p$ be an odd prime, and let $r\ge3$ and $h\ge1$ be integers. If $\CBH(4p^r,h)$ exists, then $p^{\lceil r/2\rceil}\mid h$.
\end{lemma}
\begin{proof}
\par\medskip\noindent\textbf{Step 1}\quad
Using \(C_{4p^r}\cong C_4\times C_{p^r}\), write the first row as \(A(j,x)\in\mu_h\). Perfection means that every nonzero shift has zero periodic autocorrelation. Fourier transformation of the autocorrelation followed by inversion shows that this is equivalent to all character values having squared modulus \(4p^r\). Put \(i=\zeta_4\), \(\xi=\zeta_{p^r}\), and write \[
f_s(x)=\sum_{j=0}^3 i^{sj}A(j,x),\qquad
X_{s,k}=\sum_x f_s(x)\xi^{kx},\qquad |X_{s,k}|^2=4p^r.
\]
Suppose \(v_p(h)<\lceil r/2\rceil\). Enlarge the permitted phase order to \(H=\operatorname{lcm}(4,h,p^a)\), where \[
a=\lfloor(r-1)/2\rfloor\ge1,\quad P=p^a,\quad m=p^{r-a},\quad
T=p^r/P^2,\quad e=\varphi(P).
\] Here \(v_p(H)=a\), and \(T=p\) or \(p^2\). Take \(K=\mathbb Q(\zeta_H)\), \(L=K(\xi)\), and \(\lambda=1-\zeta_P\). For \(0\le t<m\) and \(k\in C_P\), put \[
B_{j,t,k}=\sum_{y=0}^{P-1} A(j,t+my)\zeta_P^{ky},\quad
b_{s,t,k}=\sum_j i^{sj}B_{j,t,k},\quad
W_{t,k}=P^{-2}\sum_j |B_{j,t,k}|^2.
\]

By Lemma\ref{CBH-B-L2}, we may now use the energy, local integrality, and autocorrelation properties directly.

Let \(\mathcal T\) denote the average over all embeddings and \(\mathcal N\) the degree-normalized absolute norm. For \(p\nmid k\), Lemma~\ref{CBH-B-L2} shows that \(W_{t,k}\) is divisible above \(p\) by \(\lambda^{(r-2a)e-1}\), hence is an algebraic integer reducing to zero modulo \(\lambda\). If it is nonzero, all its conjugates are positive, so \[
\mathcal T(W_{t,k})\ge\mathcal N(W_{t,k})\ge T p^{-1/e}.
\] For each \(t\), \(R_t=4-\sum_{p\nmid k}W_{t,k}\) is the sum of the energies at nonunit frequencies. It is an algebraic integer congruent to 4 modulo the prime ideals above \(p\), so it is nonzero and totally positive, with \(\mathcal T(R_t)\ge1\). Thus the total mean energy at unit frequencies is at most 3.

\par\medskip\noindent\textbf{Step 2}\quad
If \(r\) is even, \(T=p^2\), giving a lower bound of at least \(3^{3/2}>3\). If \(p\ge5\), the lower bound is at least \(5^{3/4}>3\). Both contradict \(\sum_t W_{t,1}=4T\). It remains that \(p=3\), \(r=2a+1\). Every nonzero unit frequency contributes at least \(\sqrt3\), and \(2\sqrt3>3\). Thus for each \(t\), at most one unit frequency \(k\) satisfies \(W_{t,k}>0\).

\par\medskip\noindent\textbf{Step 3}\quad
Fix such \(t,k\). For every \(j\), \(P\)-point Fourier inversion expresses \(A(j,t+my)\) as the sum of a function of period \(P/3\) and \(c_j\zeta_P^{-ky}\), where \(c_j=B_{j,t,k}/P\). If \(c_j\ne0\), at \(y,y+P/3,y+2P/3\) we obtain an equilateral triangle on the unit circle. Therefore its center is zero and \(|c_j|=1\). Thus \(W_{t,k}\) is one of \(1,2,3,4\). Since it reduces to zero above 3, it must equal 3.

Fix \(k=1\). By the energy sum \(12\), there are exactly four active values of \(t\), forming a set \(S\). For each \(s\), the vector \((\xi^t b_{s,t,1}/P)_t\) has squared norm 12, each squared modulus is at most \(3^2=9\), and all nontrivial autocorrelations vanish. Its support therefore has at least two points and no nonzero directed difference occurring only once.

In \(C_{3^{a+1}}\), a two-point set has a unique difference; a three-point set without a unique difference must be a coset of the subgroup of order three; and a four-point set must have a unique difference (see Lemma~\ref{CBH-B-L3}). Thus the support for each \(s\) is a coset of the subgroup of order three within \(S\). Two distinct cosets are disjoint and four points cannot contain two, so the four supports coincide. Inversion over \(s\) yields that \(S\) has at most three points, a contradiction. 
\par

\end{proof}
\begin{lemma}\label{CBH-B-TD}
If $\CBH(36,h)$ exists, then $3\mid h$.
\end{lemma}
\begin{proof}
Suppose $3\nmid h$ and enlarge the phase order to $H=\operatorname{lcm}(h,560)$. Write the perfect sequence on $C_4\times C_9$ as $A(j,t+3y)$, where $j\in C_4$ and $t,y\in C_3$. Put $i=\zeta_4$, $\omega=\zeta_3$, and $\xi=\zeta_9$, and write
\[
 b_{s,t}=\sum_{j,y}i^{sj}\omega^y A(j,t+3y),\quad E_{s,t}=|b_{s,t}|^2,\quad
 P_t=\sum_j\left|\sum_y A(j,t+3y)\right|^2.
\]
By Fourier orthogonality,
$\sum_tP_t=36$; for every $s$, $\sum_tE_{s,t}=36$, and
\[
 b_{s,1}\overline{b_{s,0}}+b_{s,2}\overline{b_{s,1}}+
 \omega^{-1}b_{s,0}\overline{b_{s,2}}=0.
\]
Lemma E.1 of the supplementary material\cite{Supp} (and its proof) gives a complete proof of the following key steps: (1) simultaneous reduction in all residue fields above 3, combined with a classification of root-of-unity ratios, restricts the candidates in each block to a fixed finite set of phases; (2) exact finite-field and ring-of-integer checks give $\meantr(P_t)\ge12$, so equality holds in each of the three blocks; (3) for $X=\sum_t\xi^tb_{s,t}$, a comparison of the unit ratios of relative automorphisms and the field constraints on each nonzero coefficient excludes the possibility that all three $b_{s,t}$ are nonzero simultaneously. The finite verification is used only for (1), (2), and the corresponding equality constraints and applies to all $3\nmid h$, without an upper bound on $h$. Exactly two nonzero terms are also incompatible with the autocorrelation equation above. Thus for each $s$, there is exactly one $t$ such that $E_{s,t}=36$.

In each fixed block, the sum of the squared moduli of the twelve Fourier coefficients on $C_4\times C_3$ is 144. The corresponding energies at frequencies $+1,-1$ are equal (the automorphism fixing $\zeta_H$ and inverting $\omega$ fixes 0 and 36), and the total energy at zero frequency is $4P_t>0$ (by the trace equality constraints). If the same block had two values of $s$ with $E_{s,t}=36$, these two frequency directions alone would contribute 144, a contradiction. Hence the four transverse frequencies must be injected into the three blocks, which is impossible. This proves the conclusion.
\end{proof}
\begin{theorem}\label{cbh-main4}
Let $p$ be an odd prime and let $r,h$ be positive integers. If $\CBH(4p^r,h)$ exists, then $p^{\lceil r/2\rceil}\mid h$. When $h$ is even, existence is equivalent to $2p^{\lceil r/2\rceil}\mid h$.
\end{theorem}
\begin{proof}
When $r=1$, apply Lemma\ref{primeonce}; when $r=2$, use Lemma\ref{T4p} for $p\ge5$ and Lemma\ref{CBH-B-TD} for $p=3$; when $r\ge3$, apply Lemma\ref{highpower}. Thus $p^{\lceil r/2\rceil}\mid h$. For even $h$, the necessary condition becomes $2p^{\lceil r/2\rceil}\mid h$; conversely, the prime-by-prime sufficient condition in \cite[Corollary 2.5]{DS} is satisfied, so existence follows.
\end{proof}
\noindent When $h$ is odd, this theorem gives only the necessary divisibility condition on the odd prime power and does not assert sufficiency. We next determine several families with odd phase orders.
\begin{lemma}\label{support36}
Let $G$ be a finite abelian group with $5\nmid |G|$, and let $S\subset G$ satisfy $|S|=4$. Then some nonzero $d\in G$ satisfies $|S\cap(S+d)|\in\{1,2,4\}$.
\end{lemma}
\begin{proof}
Otherwise every nonzero difference has multiplicity zero or three. Since $\sum_{d\ne0}|S\cap(S+d)|=12$, we have $|S-S|=5$. The order of the stabilizer $H=\{g\in G:(S-S)+g=S-S\}$ divides both five and $|G|$, so $H=\{0\}$. Kneser's theorem\cite{Kneser} gives $|S-S|\ge2|S|-1=7$, a contradiction.
\end{proof}
\begin{theorem}\label{Todd}
Let $p\ge7$ be a prime with $p\equiv3\pmod4$, and let $q\ne p$ be an odd prime satisfying $\ord_q(p)\equiv2\pmod4$. If $a,b\ge1$, $c\ge0$ are integers, then
\[
\CBH(4p^2,2^cp^aq^b)\text{ exists}\quad\Longleftrightarrow\quad c\ge1.
\]
\end{theorem}

\begin{proof}
Let $p,q,a,b$ satisfy its assumptions. Since existence for even phase orders has already been established by Lemma \ref{frank}, it suffices to exclude odd phase orders $h=p^aq^b$. By $\mu_{pq^b}\subset\mu_{p^2q^b}$, we may assume $a\ge2$.

\par\medskip\noindent\textbf{Step 1}\quad
Write
\[
 \eta=\zeta_{p^a},\quad \xi=\eta^{p^{a-2}},\quad
 \omega=\xi^p,\quad \rho=\zeta_{q^b},\quad i=\zeta_4 .
\]
Take the hypothetical perfect sequence $A(j,x)$, $j\in C_4,\ x\in C_{p^2}$, and define
\[
 X_{v,s}=\sum_{x,j} A(j,x)\xi^{vx}i^{sj}.
\]
Then $X_{v,s}\overline{X_{v,s}}=4p^2$.

Since $\ord_{q^b}(p)/\ord_q(p)$ is a power of $q$, we have $\ord_{q^b}(p)\equiv2\pmod4$. Hence there exists an odd integer $u$ with $p^u\equiv-1\pmod{q^b}$, and also $p^u\equiv-1\pmod4$. In $\Q(i,\eta,\rho)$, complex conjugation belongs to the decomposition group of $p$ on the unramified part $\Q(i,\rho)$, and its action on the $p$-power part belongs to the inertia group. Therefore it fixes every prime ideal above $p$. By the norm relation $X_{v,s}\overline{X_{v,s}}=4p^2$, for every $v,s$ we obtain
\[
 X_{v,s}\in p\OO_{\Q(i,\eta,\rho)}.
\]
For fixed $j$, four-point Fourier inversion gives $Y_{v,j}=\sum_x A(j,x)\xi^{vx}=\tfrac14\sum_s i^{-sj}X_{v,s}$. Since $p\nmid4$ and $Y_{v,j}$ is integral,
\begin{equation}\label{pdivphys}
 Y_{v,j}\in p\OO_{\Q(\eta,\rho)}.
\end{equation}

\par\medskip\noindent\textbf{Step 2}\quad

Use $[t]=t^p\bmod p^2$ for the Teichmüller representative of $\F_p$, so $[t][k]=[tk]$. Write $x$ as $[t]+py$, $t,y\in\F_p$. For fixed $j$, each term has the unique representation
\[
 A(j,[t]+py)=\eta^d\xi^{[c]}\rho^z\omega^e,\ 
 0\le d<p^{a-2},\quad c,e\in\F_p,\quad 0\le z<q^b.
\]
If $a=2$, only $d=0$ occurs. The set $\{\eta^d\xi^{[l]}:d,l\}$ is an integral basis of $\OO_{\Q(\eta,\rho)}$ over $\OO_{\Q(\omega,\rho)}$, because the exponents of $\eta$ are distinct modulo $p^{a-1}$.

Fix $j,d$ and place terms with the same $(t,c)$ at that point of the affine plane $\operatorname{AG}(2,p)$. For direction $k\in\F_p$, let $v=[k]+pu$ and define the label $l=c+kt$. The coefficients in the integral basis can be written as
\begin{equation}\label{FH}
 F_u(d,l;k)=\sum_t H_t(d,l;k)\omega^{ut},\qquad
 H_t(d,l;k)=\omega^{C(t,k,l)}\sum_{\substack{y\text{ at this point}\\c=l-kt}}\rho^z\omega^{e+ky},
\end{equation}
where $C(t,k,l)=([l-kt]+[k][t]-[l])/p\bmod p$. By \eqref{pdivphys}, $F_u/p$ is integral, so
\begin{equation}\label{inverseH}
 H_t=\sum_u (F_u/p)\omega^{-ut}.
\end{equation}

At any prime ideal above $p$, put $\pi=\omega-1$. In the local ring, the base field $\Q(\rho)$ is unramified, $\pi$ is a uniformizer, and $p$ is associated with $\pi^{p-1}$. Choose residue field representatives in the local ring of integers of the base field and extract successive $\pi$-adic coefficients. The difference between addition or multiplication of representatives and lifting the corresponding residue is divisible by $p$, so it does not affect coefficients below order $p-1$. By \eqref{inverseH}, for $0\le r\le p-2$, the coefficient of order $r$ in the expansion of $H_t\bmod\pi^{r+1}$, reduced modulo $\pi$, becomes a polynomial in $t$ of degree at most $r$. Indeed, the coefficient $\binom{-ut}{m}$ of order $m$ in $\omega^{-ut}=(1+\pi)^{-ut}$ is modulo $p$ a polynomial in $t$ of degree at most $m$ ($m<p$). Multiply by the local expansion of $F_u/p$ and sum by order. In particular, the reduction of the zeroth moment $M_0(t,c)=\sum \rho^z$ is constant along every nonvertical line. Choosing any two distinct slopes and using their line intersections shows that the constant is the same throughout the plane.

If this constant is nonzero in some residue field, each of the $p^2$ points for fixed $j,d$ contains at least one term. But there are only $p$ terms for each $t$, so each point contains exactly one term, and its $\rho^z$ is the same at all points (reduction is injective on $\mu_{q^b}$). Its $e$ and $y$ can therefore be represented by functions $U(t,c),V(t,c)\in\F_p$, respectively, with $c\mapsto V(t,c)$ a permutation for each $t$. Dividing by the common $\rho^z$, the first-order coefficient constraint from \eqref{inverseH} becomes
\begin{equation}\label{carrylinear}
 U(t,l-kt)+kV(t,l-kt)+C(t,k,l)\quad\text{has degree at most 1 in }t.
\end{equation}
By the definition of Teichmüller representatives and the binomial theorem,
\[
 C(t,k,l)=-\sum_{r=1}^{p-1}\frac{k^rt^rl^{p-r}}r\quad\text{in }\F_p.
\]
Indeed, using integer representatives we may replace $[l-kt]$ by $([l]-[k][t])^p\bmod p^2$ and expand, noting that $(-1)^r\binom pr/p\equiv-1/r\pmod p$.

Represent all functions of $t,c,k,l$ by their unique reduced polynomials of degree at most $p-1$ in each variable. Compare the coefficient of $k^2t^2l^{p-2}$ in \eqref{carrylinear}. To contribute $k^2l^{p-2}$, the term $U$ would require degree $p$ in $c$, which is impossible. The only possible contribution from $kV$ is the coefficient of $tc^{p-1}$ (the highest possible degree in $k$ is $p$, and reduction by $k^p=k$ cannot contribute to $k^2$). But $\sum_c V(t,c)=0$, so the coefficient of $c^{p-1}$ in $V$ vanishes identically. Finally this coefficient of $C$ is $-1/2\ne0$, contradicting \eqref{carrylinear}. Therefore the zeroth moment at each point vanishes at every prime ideal above $p$.

\par\medskip\noindent\textbf{Step 3}\quad

For any fixed $t,j,d,c$, the preceding paragraph shows that the sum of $\rho^z$ at the corresponding point belongs to $p\Z[\rho]$. Write the nonnegative multiplicities $m_z$ of the exponents $z$. Since
\[
 \Phi_{q^b}(Z)=1+Z^{q^{b-1}}+\cdots+Z^{(q-1)q^{b-1}},
\]
the polynomial $\sum_{z=0}^{q^b-1}m_zZ^z$ is divisible by $\Phi_{q^b}$ modulo $p$, the $q$ coefficients whose indices are congruent modulo $q^{b-1}$ are equal modulo $p$. Each multiplicity is the common least nonnegative residue plus a nonnegative integer multiple of $p$. Across all labels for fixed $t,j$, there are a total of $p$ terms, so
\[
 p=pu+qv,\qquad u,v\in\Z_{\ge0}.
\]
Since $p\ne q$ are primes, the only possibility is $u=1,v=0$. Hence the $p$ terms for fixed $t,j$ have the same $(d,c,z)$. Thus
\begin{equation}\label{singlelabel}
 A(j,[t]+py)=a_{t,j}\omega^{e_{t,j}(y)},\qquad a_{t,j}=\eta^d\xi^{[c]}\rho^z\in\mu_h .
\end{equation}

Fix $j,d$. The point support has size at most $p$ (at most one point for each $t$). In the residue field define the weighted moment at each point by
\[
 M_r(t,c;k)=\rho^z\sum_{y\in\F_p}(e_{t,j}(y)+ky)^r,
\]
with value zero off the support ($\rho^z$ denotes its reduction). Suppose there is a smallest $r\in\{1,\ldots,(p-1)/2\}$ such that some moment is nonzero. Since all lower moments vanish, the lower powers in the expansion of \eqref{FH}, including the carry term $C(t,k,l)$, do not contribute to the coefficient of order $r$. Thus the reduced coefficient of order $r$ is $M_r(t,l-kt;k)/r!$. The lifts of zero lower-order residues do not affect the expansion for $r\le p-2$, because a factor of $p$ in the unramified part corresponds to order $p-1$ in $\pi$. By \eqref{inverseH}, along each line the moment is a polynomial in $t$ of degree at most $r$.

At a point where a moment is nonzero, since $\sum_y y^r=0$, this moment is a polynomial of degree at most $r-1$ in the direction parameter $k$. Hence it is nonzero for at least $p-r+1$ directions. In each such direction the line through the point contains at least $p-r$ nonzero points (a nonzero polynomial of degree at most $r$ has at most $r$ roots). Lines with distinct directions are disjoint except at the given point, so the total number of active points is at least
\[
 1+(p-r+1)(p-r-1)=(p-r)^2
 \ge (p+1)^2/4>p,
\]
contradicting the support size. Thus all these moments vanish.

Since the reduction of $\rho^z$ is a unit, for every $t,j$ we obtain
\[
 \sum_y(e_{t,j}(y)+ky)^r=0\quad (1\le r\le (p-1)/2,\ k\in\F_p).
\]
Expanding the polynomial in $k$, whose degree is less than $p$, further gives
$\sum_y e(y)^i y^j=0$ ($1\le i+j\le(p-1)/2$; here $i,j$ are only power exponents, and $e=e_{t,j}$). Represent the function $e$ by a polynomial of degree at most $p-1$. Taking $i=1$, $j=0,\ldots,(p-3)/2$, and using $\sum_y y^l=0$ ($0\le l< p-1$), $\sum_y y^{p-1}=-1$, yields $\deg e\le (p-1)/2$. If $D_0=\deg e\ge2$, write $p-1=uD_0+v$, $0\le v<D_0$. Since $u\ge2$, when $D_0\ge3$ we have $u(D_0-2)\ge 2D_0-4\ge D_0-1\ge v$; when $D_0=2$ we have $v=0$, so again $u(D_0-2)\ge v$. Therefore $u+v\le(p-1)/2$. But $e(y)^uy^v$ has degree exactly $p-1$ and nonzero leading coefficient, so its sum over $y$ is nonzero, a contradiction.

Consequently every exponent function $e_{t,j}$ has degree at most one. Absorbing its constant term into $a_{t,j}$, we have
\begin{equation}\label{linear}
 A(j,[t]+py)=a_{t,j}\omega^{-k_{t,j}y},\qquad k_{t,j}\in\F_p,\quad a_{t,j}\in\mu_h .
\end{equation}

\par\medskip\noindent\textbf{Step 4}\quad

For each $k\in\F_p$, define on $C_p\times C_4$
\[
 B_k(t,j)=
 \begin{cases} a_{t,j}\xi^{[k][t]}, & k_{t,j}=k,\\
 0,& k_{t,j}\ne k.
 \end{cases}
\]
By \eqref{linear}, its Fourier transform is exactly $X_{[k]+pu,s}/p$, of modulus 2 at all frequencies. By Parseval's identity,
$\sum_{t,j}|B_k(t,j)|^2=4$, so its support $S$ has exactly four points. All nonzero coefficients are roots of unity of odd order.

Since $p\ge7$, we have $5\nmid4p$. Lemma \ref{support36} gives a nontrivial autocorrelation containing one, two or four odd-order roots of unity. The length criterion for vanishing sums\cite{LL} implies it cannot be zero, a contradiction.

Therefore odd phase orders are impossible, completing the proof.
\end{proof}
\begin{lemma}\label{fiveDescent}
Let $q\ne5$ be an odd prime, $b\ge1$, $n\ge2$, $E=\Q(\zeta_{q^b},\zeta_{5^n})$, and $E_0=\Q(\zeta_{q^b},\zeta_{5^{n-1}})$. If $X\in\OO_E$ and $X\bar X=100$, then $X=\zeta_{5^n}^{t}Y$, where $0\le t<5$ and $Y\in\OO_{E_0}$. Iteration reduces the field to $\Q(\zeta_{q^b},\zeta_5)$.
\end{lemma}
\begin{proof}

\par\medskip\noindent\textbf{Step 1}\quad
We establish the local valuation and equality constraints required for descent. Let \(q\ne5\) be an odd prime, \(b\ge1\), and \(\rho=\zeta_{q^b}\). In \(E=\mathbb Q(\rho,\zeta_{5^n})\), \(n\ge2\), suppose \(X\bar X=100\), with \(X\) an algebraic integer. Expand \(X=\sum_{t=0}^4 b_t\theta^t\) in an integral basis over \(E_0=\mathbb Q(\rho,\zeta_{5^{n-1}})\), where \(\theta=\zeta_{5^n}\). By the relative conjugates \(\theta\mapsto\theta\omega^u\), the sequence \(b_t\theta^t\) has vanishing nontrivial periodic autocorrelations and the sum of \(\beta_t=|b_t|^2/25\) is 4.

Let \(\lambda=1-\theta^5\), \(e=4\cdot5^{n-2}\). At 5 write \(v(X)=A/(5e)\). The valuations of the five terms in the expansion in \(\theta-1\) are distinct modulo \(1/e\), so each \(b_t\) has \(ev\) at least \(\lfloor A/5\rfloor\) (the binomial transformation is invertible). Expanding the conjugate side in \(\theta^{-1}-1\) gives the lower bound \(\lfloor(10e-A)/5\rfloor\). Hence \(\lambda\beta_t\) is an algebraic integer.

\par\medskip\noindent\textbf{Step 2}\quad
Below let \(N,T\) denote the degree-normalized absolute norm and normalized trace, respectively. If \(x\in E_0\) is totally positive with \(\lambda x\) an algebraic integer, then \(T(x)\ge1\). When \(n=2\), this is precisely the \(p=5\) case of Lemma~\ref{traceineq}, with equality possible only for
\[
 x\in\{1,1+U,1-U,1+V,1-V\},\qquad
 U=\sqrt{(5+\sqrt5)/10},\quad V=\sqrt{(5-\sqrt5)/10}.
\]
See Appendix A of the supplementary material\cite{Supp} for the complete auxiliary-polynomial argument and rational certificate. When \(n\ge3\), let \(\tau\) fix \(\rho\) and invert \(\theta^5\), and put \(y=\tau(x)\). The automorphism \(\tau\) belongs to the inertia group above 5, and \(\tau(\lambda)=-\theta^{-5}\lambda\). If \(a=\lambda x\), then \(s=x+y=(a-\theta^5\tau(a))/\lambda\) is a totally positive algebraic integer: the numerator reduces to zero at every prime ideal above 5, while \(\lambda\) is a local uniformizer at these ideals and a unit elsewhere. If \(x=y\), integrality of both \(2x\) and \(\lambda x\) implies integrality of \(x\); the arithmetic--geometric mean inequality gives \(T(x)\ge1\), with equality only for \(x=1\). Otherwise
\[
 N(x),N(y),N(x-y)\ge5^{-1/e},\qquad
 (xy)^2|x-y|\le (x+y)^5/(25\sqrt5).
\]
The second inequality follows by putting \(d=|x-y|/(x+y)\) and maximizing \(d(1-d^2)^2/16\) on \([0,1]\). Taking geometric means over all embeddings and then applying the arithmetic--geometric mean inequality gives
\[
 T(x)=T(s)/2\ge N(s)/2\ge\tfrac{\sqrt5}{2}5^{-1/e}>1.
\]
The final strict inequality follows from \(e\ge20\) and \(5^9>2^{20}\). Hence equality for higher powers occurs only when \(x=1\); the five possible equality values listed above remain valid for all \(n\ge2\).

\par\medskip\noindent\textbf{Step 3}\quad
Thus there are at most four support points. Two- and three-point supports have a unique difference (see the proof of Lemma \ref{descent}). With four points, each nonzero \(\beta_t\) attains equality in the trace bound. If a noninteger occurs, then at some prime \(A\bmod5=r\ne0\). Dividing each side by its own lowest-valuation power of the uniformizer, the reduced coefficient polynomials have zeros at 1 of multiplicities \(r,5-r\), respectively, by uniqueness of the lowest term above. The Vandermonde minors of the binomial coefficient matrix show that the supports have sizes at least \(r+1,6-r\), with intersection of size at least three. Their products all attain the lower bound allowing a loss of one valuation. Hence at least three terms are nonintegral. Since \(U/V\) is irrational and the deviations sum to zero, all four terms are nonintegral and occur in opposite pairs.

If the two pairs are identical, conjugating permits two pairs \(\pm U\). Use the difference between the two large terms: one autocorrelation term has modulus \(1+U\) (after division by 25), while the modulus of the sum of the other two terms is at most \(2\sqrt{1-U^2}\), a contradiction. If the two pairs differ, use similarly \[
\sqrt{(1+U)(1+V)}>\sqrt{(1+U)(1-V)}+\sqrt{(1+V)(1-U)}.
\] Indeed, the four points form a path for that difference, and the other two edges either both join a large and a small term or one is small--small. The rearrangement inequality suffices. The strict inequality above can be checked using \(0.85<U<0.86,\ 0.52<V<0.53\).

If the four terms all have the same modulus, translate the support to \(1,2,3,4\) (after translation the terms are still \(\theta^t\) times coefficients in the base field). From autocorrelation at difference 1, the successive ratios \(r_1,r_2,r_3\) are \(r,r\nu,r\nu^2\), where \(\nu\) is a suitable primitive cube root. Difference 2 gives \(r_1r_2+r_2r_3+(r_1r_2r_3)^{-1}=0\), so \(r^{15}=1\). But \(r\) is \(\theta\) times an element of the base field, and adjoining a cube root does not increase the ramification index of the 5-part, a contradiction. Thus the support is a singleton, and iteration gives the required descent.

\end{proof}
\begin{theorem}\label{T100}
Let $q\ne5$ be an odd prime and let $a,b\ge1$, $c\ge0$ be integers. Then
\[
\CBH(100,2^c5^aq^b)\text{ exists}\quad\Longleftrightarrow\quad c\ge1.
\]
\end{theorem}
\begin{proof}
If $c\ge1$, existence follows by taking the direct product of the sequences on $C_4$ and $C_{25}$ in Lemma \ref{frank}. Below let $c=0$ and suppose for contradiction that a perfect sequence exists.

\par\medskip\noindent\textbf{Case 1 ($q>20$)}\quad
A pure $5$-power phase order is impossible: 2 generates the entire unit group modulo $5^{\max(a,2)}$, so by Do Duc \cite[Theorem 3.3]{D}, there is no $\CBH(100,5^a)$.

If $q>20$, then by Lemma\ref{vanishing}, the autocorrelation at every nonzero shift is a union of complete 5-cycles and complete $q$-cycles, each cycle possibly multiplied by an overall root of unity. If the numbers of cycles are $u,v$, respectively, then $100=5u+qv$, so $5\mid v$; since $q>20$, we obtain $v=0$. Projecting all phases to their 5-power parts preserves the vanishing autocorrelations and gives the nonexistent $\CBH(100,5^a)$, a contradiction. It remains only to handle $q\in\{3,7,11,13,17,19\}$. We give a common proof and the necessary finite-field certificates below.

\par\medskip\noindent\textbf{Case 2 ($q\le19$)}\quad
By enlarging the permitted phase group, we may assume \(a\ge2\). Put \(\rho=\zeta_{q^b},\eta=\zeta_{5^a},\xi=\zeta_{25},\omega=\zeta_5\), choosing compatible roots of unity. Write the first row of a counterexample as \(A(x,j)\), \(x\in C_{25},j\in C_4\). Let \[
f_s(x)=\sum_j i^{sj}A(x,j),\qquad X_{v,s}=\sum_x f_s(x)\xi^{vx}.
\] Perfect periodic autocorrelation is equivalent to \(X\bar X=100\) for every such value. Except for the final step concerning 3, we use only \(s=0,2\), so \(X\in L=\mathbb Q(\rho,\eta)\). Set \(K=\mathbb Q(\rho,\omega)\). Lemma~\ref{fiveDescent} establishes \[
X=\eta^rY,\quad Y\in\mathcal O_K,\qquad 0\le r<5^{a-1}.
\]

\par\medskip\noindent\textbf{Step 1}\quad
The objective is to prove \(5\mid X_{v,s}\) for all even \(s\). For \(q=3,7,13,17\), the orders of 5 modulo \(q\) are respectively \(2,6,4,16\), and its order modulo \(q^b\) is also even. Thus \(-1\) is a power of 5 modulo \(q^b\). Complex conjugation preserves each prime ideal above 5, and the objective already follows from \(X\bar X=100\). The finite-field checks below concern only \(q=11,19\).

The order of \(5\) modulo \(q^b\) is \((q-1)q^{b-1}/2\), and the order of 2 is \((q-1)q^{b-1}\), by checking the orders modulo \(q\) and modulo \(q^2\) and applying the exponent-lifting formula. Therefore 5 has two conjugate prime ideals in \(K\), with uniformizer \(\pi=\omega-1\) at both. Denote the valuations by \(w,w'\), normalized to give \(\pi\) valuation 1, so \(w(5)=4\). For the single nonzero basis coefficient \(Y\), the two valuations sum to 8.

In \(K\), take \(\gamma\) fixing \(\omega\) with \(\rho\mapsto\rho^5\). It fixes the prime ideals above 5, and also those above 2 because \(5\) belongs to \(\langle 2^4\rangle\) modulo \(q^b\). Thus \(\gamma(Y)/Y\) is a unit, and all its conjugates have modulus 1, so it is a root of unity. If \(q=19\), the order of \(\gamma\) is coprime to 10, so the ratio is a \(q^b\)-th root of unity. If \(q=11\), let \(\tau\) fix \(\rho\) and invert \(\omega\). It belongs to the inertia group at 5 and the decomposition group at 2, because \(2^{10\cdot11^{b-1}}\equiv-1\bmod5\). Similarly \(\tau(Y)/Y\) is a root of unity, and since \(\tau^2=1\), it equals \(\pm\omega^j\). Adjusting by a fifth root of unity, we may assume \(\tau Y=\pm Y\). Then \(\gamma(Y)/Y\) is fixed by \(\tau\), and since the order of \(\gamma\) is odd, the ratio is again a \(q^b\)-th root. In both cases multiplying by a power of \(\rho\) makes \(\gamma Y=Y\), because \(5-1\) is invertible modulo \(q^b\).

The adjusted \(Y\) therefore lies in \(\mathbb Q(\omega,\sqrt{-q})\), because \(\gamma\) generates the index-2 subgroup on the \(q\)-part. Also \(-q\) is a square modulo 5. Thus after dividing the original \(Y\) by the appropriate power of \(\pi\) at either prime, its first nonzero residue coefficient belongs to \(\mathbb F_5^\times\mu_{q^b}\). For \(q=11\), we can also exclude \(\tau Y=-Y\): otherwise \(Z=Y/(\omega-\omega^{-1})\) lies in \(\mathbb Q(\sqrt5,\sqrt{-11})\), with \(Z\bar Z=50\pm10\sqrt5\). Modulo 11, \(Z\) is integral and conjugation is the identity on the residue field, yet the right-hand side equals 2 or 10, both nonsquares. Consequently both valuations are even for \(q=11\).

Choose a primitive \(q\)-th root \(z\) in characteristic 5. The accompanying program \texttt{CBH100\_\allowbreak all\_\allowbreak q\_\allowbreak verify.py} performs integer-coefficient arithmetic modulo 5 in quotient rings. Their degrees are respectively \(\ord_{11}(5)=5\), \(\ord_{19}(5)=9\), and the program checks that the roots have orders 11 and 19, respectively; thus the quotient rings are indeed the corresponding finite fields. The program verifies:

\begin{itemize}
\tightlist
\item
  For \(q=19\), any at most five distinct \(z^j\) are linearly independent (over \(\mathbb F_5\)); for \(q=11\), the corresponding bound is four.
\item
  Let \(v=e_i+e_j\pm(e_k+e_l)\) range over all indices (repetitions allowed), where \(e_i\) are standard basis vectors. Group the vectors into fibers according to \(\sum v_jz^j\), counting each integer vector only once. For \(q=19\), the two signs give 7315 and 29755 vectors, respectively, all in singleton fibers. For \(q=11\), the numbers of fibers of sizes 1, 2, and 3 are respectively \((891,55,0)\) and \((1211,660,220)\). Choosing \(v_0\) in each fiber, the \(\mathbb F_5\)-space spanned by \(\sum(v_j-v_{0j})z^{-j}\) contains no \(z^h\).
\item
  For \(q=11\), multisets of the same length at most 3 with equal sums must be identical.
\end{itemize}

Replacing the primitive root merely permutes the indices. We show how the preceding finite checks extend to arbitrary \(q^b\). Let \(z_b\) be a primitive \(q^b\)-th root in characteristic 5, and \(z_1=z_b^{q^{b-1}}\). By the multiplicative-order formula,
\[
 [\mathbb F_5(z_b):\mathbb F_5(z_1)]=q^{b-1}.
\]
Thus \(1,z_b,\ldots,z_b^{q^{b-1}-1}\) is a relative basis. Group exponents by their residues modulo \(q^{b-1}\), with evaluation coefficients in \(\mathbb F_5(z_1)\) in each block. Vanishing relations in distinct blocks are independent. Moving terms in the difference of two integer vectors gives an equality with four roots on each side. In each block, first cancel common roots term by term, then combine equal exponents. Because each side initially has four terms, the nonzero integer coefficients have absolute value at most 4 and do not vanish modulo 5. By linear independence of four distinct roots, any nontrivial block occupies at least five distinct positions (at least six for 19); thus among eight terms there is at most one nontrivial block. The two sides of every other block cancel term by term, and the remaining block necessarily has the same number of terms on each side, at most four.
For \(q=19\), add identical terms to both sides to make four terms, then apply injectivity of the fibers of the same sign to exclude a nontrivial block. For \(q=11\), if each side has at most three terms, the multiset check above already excludes it. Thus a nontrivial block must contain four terms on each side, exhausting all eight. The difference of distinct vectors in the same fiber is nonzero only in one block. Fix one vector; if two differences occurred in distinct blocks, subtracting them would produce two nontrivial blocks, a contradiction. Hence all differences in a nonsingleton fiber are concentrated in a single block. On evaluation at inverse roots, this block is only multiplied by a common factor \(z_b^{-j_0}\), where \(j_0\) represents its residue modulo \(q^{b-1}\). If their span contained some \(z_b^j\), uniqueness of the relative basis would force \(j\equiv-j_0\pmod{q^{b-1}}\). Canceling the common factor gives a power of \(z_1\) in \(\mathbb F_5(z_1)\), violating the inverse-root evaluation check above. This proves the required lifting.

If, for fixed \(s\), some frequency is a unit at one prime, all frequencies are units there (all 5-power roots reduce to 1), and at the other prime all are divisible by 25. Inversion \(f_s(x)=\sum_v(X_{v,s}/25)\xi^{-vx}\) shows that all \(f_s(x)\) have equal residues at the latter prime, i.e., the 25 vectors are in the same fiber. At the unit prime, \(X_{v,s}\) reduces to the sum of the inverse-root evaluations of these 25 vectors, from which one common vector may first be subtracted in characteristic 5. By the fiber property this cannot belong to \(\mathbb F_5^\times\mu_{q^b}\), a contradiction.

\par\medskip\noindent\textbf{Step 2}\quad
Now \(w(Y)\ge1\) at each prime. Put \([t]=t^5\bmod25\) and \(x=[t]+5y\). For each of the two values of \(s\), take the \(j\)-th forward difference of the frequency values at 0, namely \(\sum_x f_s(x)(\xi^x-1)^j\). Normalizing by \(v(5)=1\), this difference has valuation at least \(1/4\), whereas \(v(\xi-1)=1/20\). Dividing by \((\xi-1)^j\) leaves positive valuation for \(0\le j\le4\). Reduction and the Vandermonde matrix, followed by taking the sum and difference of the two values of \(s\) and dividing by 2, show that for each row \(t\), in each of the two pairs \(\{0,2\},\{1,3\}\), the sum of the ten powers of \(\rho\) vanishes at both primes. It is thus divisible by 5 in the unramified ring \(\mathbb Z[\rho]\). By \(\Phi_{q^b}\), the multiplicities of all elements in a single \(q\)-cycle agree modulo 5. Since \(q>10\), all multiplicities are multiples of 5. Each row has at most four different roots, and there are at most 20 groups of five globally.

Write each term as \(\eta^d\xi^{[c]}\rho^h\omega^e\), \(0\le d<5^{a-2}\). Fix even \(s\) and \(k\in\mathbb F_5\), and expand \(X_{[k]+5u,s}\) in the basis \(\eta^d\xi^{[l]}\). This is an integral basis because its exponents are distinct modulo \(5^{a-1}\) and \(\mathcal O_L=\mathcal O_K[\eta]\). The coefficient at label \((d,l)\) is \[
F_u=\sum_t H_t\omega^{ut},\quad H_t=\omega^{C(t,k,l)}\sum_{c=l-kt}\epsilon\rho^h\omega^{e+ky},
\] where the inner sum has fixed \(t,d\), \(\epsilon=i^{sj}\), and \(C=([l-kt]+[k][t]-[l])/5\bmod5\). By field descent, for each \(u\) only one label is nonzero. Let \(M_j(t,c;k)=\sum\epsilon\rho^h(e+ky)^j\) be the moment over the residue field with fixed \(s,d\). If the lower moments vanish, the \(\pi^j\) coefficient of \(H_t\) is \(M_j/j!\) (\(j\le3\)), since we may expand the unramified coefficients modulo 5 and \(5\) is associated with \(\pi^4\).

Call a line high at a prime if all \(F_u\) for that label are divisible by \(\pi^4\). On a high line, inversion \(H_t=\sum(F_u/5)\omega^{-ut}\) shows that the zeroth moment is constant and the first coefficient of the expansion is affine in \(t\). More generally, if the minimum valuation on the line at some prime is \(r<4\), then \(F_u/\pi^r\) modulo \(\pi\) is a polynomial of degree at most \(r\) (the forward difference of order \(r+1\) is divisible by \(\pi^{r+1}\)), so at least \(5-r\) values of \(u\) attain this valuation.

When $q=19$, for each pair and each line, since \(F_0\) is divisible by \(\pi\), at both primes the sum of the zeroth moments along the line vanishes. There are at most ten distinct roots globally for each pair, so the cyclotomic polynomial implies that this relation holds for each exponent of \(\rho\) separately. If the multiplicity of a root at a point of a pair is nonzero modulo 5, let \(m\) be the least positive representative among the nonzero residue multiplicities of that root in the pair. Each of the five lines through that point requires at least \(5-m\) additional copies of the same root, so if \(m\le2\), at least 17 terms are needed. When \(m\ge3\), there are at least six points each with three terms. The total is a multiple of 5, so in either case at least 20 terms are needed. Globally at most five different roots can participate in nonzero zeroth moments. Equality relations between zeroth moments therefore transfer between the two primes, by the linear independence of five roots.

For fixed \(s,d\), in any direction the zeroth moment is nonconstant on at most one line. Otherwise each nonconstant line is not high at either prime and requires at least two values of \(u\) attaining low valuation at each prime; the values of \(u\) used at the two primes are disjoint (their valuations sum to 8). Two such lines would require eight values of \(u\), a contradiction. Choose two directions, each having at least four constant lines; intersections show that all the constants agree. At most one point remains in the plane, and the vanishing sum along a line implies that the last point also has the same value.

When $q=11$, if some label in a direction has minimum valuation 2 at one prime, at least three values of \(u\) attain 2, so all labels in that direction at the other prime must be high, since otherwise three further distinct values of \(u\) would be needed. If there is no low value, every line is high at both primes. Thus at least three directions share the same high prime, so at that prime \(M_0\) is constant on the entire plane. Equality of values at points in the same row transfers to the other prime by linear independence of at most four roots in that row. If a low direction exists, at least three values of \(u\) have valuation 6 at its high prime, and inversion modulo \(\pi\) shows that at most two labels contribute. For every \(d\), there is at least one identically zero line; hence equality within rows implies vanishing everywhere at both primes. If there is no low direction, the moment is constant throughout the plane at both primes.

If \(M_0\) is a nonzero constant, all five lines in every direction require a frequency, hence each occupies one value of \(u\). Inversion shows that this unique \(F_u\) is divisible by 5, so all lines are high. The first coefficient modulo \(\pi^2\) along a line is affine in \(t\), i.e., \[
U(t,l-kt)+kV(t,l-kt)+M_0C(t,k,l)
\] is affine in \(t\), where \(U+kV=M_1\). By \(C=-\sum_{j=1}^4 k^jt^jl^{5-j}/j\), compare monomial coefficients for \(j=2,3\). Taking the degree of \(U,V\) in each variable to be at most 4, \(U\) contributes nothing and only the term \(tc^4\) in \(V\) contributes, equally in both comparisons (reduction of \(k^5\) to \(k\) does not affect them). Hence \(M_0/2=M_0/3\), a contradiction. Thus all zeroth moments vanish. For each point and pair separately, the multiplicity of every root is divisible by 5, and each row of each pair has only two groups of five.

Every \(H_t\) is divisible by at least \(\pi\). Thus when the minimum valuation is \(r<4\), \(F_u/\pi^r\) modulo \(\pi\) has degree at most \(r-1\), so at least three values of \(u\) attain this low valuation. For fixed \(k,s\), at most one label at one prime is not high; all the others are high.

First record a contradiction argument. If, for a low label at its low prime, the reduction of \(F_u/\pi^r\) is a nonzero constant, then all five values of \(u\) belong to this label. From \(F_u\bar F_u=100\) and conjugation, at the other prime \(F_u/\pi^{8-r}\) also reduces to a nonzero constant. Hence inversion makes every \(H_t\) at the latter prime divisible by \(\pi^{5-r}\) (the five equal residues cancel in the sum). For \(r=1,2\), this is at least \(\pi^{r+1}\), and it transfers to the low prime using linear independence of at most four roots in the same row: express \(H_t\) as a sum of products of unramified roots and powers of \(\omega\), and compare the binomial expansions through order \(r\) termwise. The forward transform then gives a contradiction. In particular, this argument immediately excludes \(r=1\).

Now every \(F_u\) is divisible by \(\pi^2\). Hence the sum of the first moments along each line vanishes. Taking sums and differences for the physical pairs, this holds at both primes; there are at most ten different roots in each pair, so the relation holds separately for each root. If the first moment of a root at a point in a pair is nonzero, at least four directions each require another point with that root, consuming at least five groups of five. At most four different roots globally participate in the first moment. Thus in each direction the affine relation for first moments at the high prime transfers to the other prime. For any low label, \[
F_{u+1}-F_u\equiv\pi^2\sum_t tM_1(t,l-kt;k)=0\pmod{\pi^3},
\] because the sum of an affine function times \(t\) is zero. Therefore \(r=2\) is also excluded by the preceding contradiction argument.

Only the case 19 can still have \(r=3\). Since the first moments at both primes are affine along lines, the second difference satisfies \[
\Delta^2 F_u\equiv\pi^3\sum_t t^2 M_1(t,l-kt;k)=0\pmod{\pi^4}.
\] Consequently \(F_u/\pi^3\) reduces to an affine function at the low prime. All nonzero values lie in \(\mathbb F_5^\times\mu_{19^b}\) (by the preceding conclusion concerning the first nonzero residue coefficient). If the function is nonconstant, linear independence of any three distinct roots implies that its image lies on a single \(\mathbb F_5\)-line through the origin. Indeed, if two image values are linearly independent, their midpoint gives a nontrivial linear relation involving a third distinct root. Hence this function has a unique zero. At the other prime, four values of \(u\) already have valuation 5; the actual nonzero coefficient of the remaining frequency can only have valuation 4 at both primes. On inversion at the other prime, only this nonzero term contributes modulo \(\pi\) to the corresponding label (inversion divides by 5), contradicting vanishing of the zeroth moment.

Thus the function is a nonzero constant. Under the preceding contradiction argument, \(F_u/\pi^5\) is then constant modulo \(\pi\) at the other prime and every \(H_t\) is divisible by \(\pi^2\), so the first moment along the line vanishes at both primes. Divisibility must be increased by two further levels. At the high prime of this label put \(G_u=F_u/\pi^5\), and at the low prime put \(D_u=F_u/\pi^3\). They are paired by conjugation and are constant multiples of each other's reciprocals. This allows successive improvement. At the high prime all \(H_t\) are divisible by \(\pi^2\), which has already transferred to the low prime. If all \(H_t\) at the low prime are divisible by \(\pi^j\), \(j=2,3\), then \(\Delta^n D_u\) has valuation at least \(j+n-3\). Thus in the expansion of \(D_u\) modulo \(\pi^j\), the coefficient of order \(h\) has degree at most \(h+3-j\) as a function of \(u\) (\(0\le h<j\)), and the constant-order coefficient is known to be independent of \(u\). Conjugation takes \(\pi\) to \(-\pi/(1+\pi)\), preserving these bounds. At the high prime, \(G_u\) is its reciprocal times a fixed unit, so for \(j=2\) the first-order coefficient of \(G_u\) has degree at most 2; for \(j=3\), the first- and second-order coefficients have degrees at most 1 and 2, respectively (the second-order coefficient of the reciprocal also involves the square of the first-order coefficient). Inversion at the high prime gives \[
H_t=(\pi^5/5)\sum_u G_u\omega^{-ut}.
\] Modulo \(\pi^j\), the coefficients of each order in the summands have degree at most 2 in \(u\), so the sum vanishes. Thus \(H_t\) at the high prime is divisible by \(\pi^{j+1}\), which again transfers back to the low prime by the linear independence of at most four roots in the same row. Taking \(j=2,3\) successively shows that all \(H_t\) at the low prime are divisible by \(\pi^4\), contradicting \(r=3\). This proves \(5\mid X_{v,0},X_{v,2}\).

\par\medskip\noindent\textbf{Step 3}\quad
For \(q=3,7,13,17\), use the divisibility established above from complex conjugation, followed by the preceding line decomposition. When arguing simultaneously at two or more primes, expand separately at every prime ideal above 5. All lines are high; hence the zeroth moment is constant throughout the plane, and the same carry formula shows that it is zero. For each point and pair, since the moment vanishes at all prime ideals, the sum of roots is divisible by 5 in the unramified ring. Using \(\Phi_{q^b}\), the total number in each row of each pair satisfies \(10=5u+qv\), whose only solution is \((u,v)=(2,0)\), giving the same conclusion as for 11 and 19. Below, reinterpret \(F_u,H_t,M_r\) as the quantities for a single physical pair, namely half the sum or difference at the two even frequencies. On inversion \(H_t=\sum_u(F_u/5)\omega^{-ut}\) at 5, the coefficient of order \(r\) along a line has degree at most \(r\) in \(t\); if all lower moments vanish, this coefficient is \(M_r/r!\). If the first moment is nonzero at some point, at least four directions have at least four nonzero points each, totaling at least 13 points, whereas each pair has at most 10 points. Thus all first moments vanish.

\par\medskip\noindent\textbf{Step 4}\quad
For fixed \(k\) and even \(s\), in the basis expansion of \(X_{[k]+5u,s}/5\) every label coefficient modulo \(\pi\) is a polynomial of degree at most 2 in \(u\). Indeed, each \(H_t\) is divisible by \(\pi^2\), so the third forward difference of \(F_u\) is divisible by \(\pi^5\) and vanishes modulo \(\pi\) after division by 5. Finite-difference interpolation gives the claim.

Reducing at 5 with \(\eta=1\), the sum of all label coefficients is a polynomial \(P(u)\). Applying the same expansion to the conjugate eigenvalues gives \(Q(u)\), also of degree at most 2. Since \(P(u)Q(u)=4\) holds for the five values of \(u\), both are nonzero constants. Field descent shows that exactly one label is nonzero for each \(u\), and remains nonzero after reduction. Two nonzero polynomials of degree at most two each have at least three nonzero values, so they cannot have disjoint supports. Thus for each \(k,s\) all values of \(u\) share one label. In any direction the two pair projections together involve at most two lines with their labels \(d\).

Write \(M_2=U_{tc}+kV_{tc}+k^2W_{tc}\). The degree constraint along each line is equivalent to \[
\sum_t t^j M_2(t,l-kt;k)=0,\qquad j=0,1.
\] Extend the support in each row to two points; an affine transformation \(c\mapsto Ac+B\) normalizes the first row to \(\{0,1\}\), giving \(10^4\) possibilities. The accompanying program CBH100\_all\_q\_verify.py checks these by exact row reduction modulo 5; rank is unchanged under extension of the residue field.

\begin{longtable}[]{@{}llr@{}}
\toprule\noalign{}
Kernel dimension & Sorted counts of nonzero lines in the five directions & Number \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0 & All zero & 9815 \\
1 & 1,2,2,3,3 & 100 \\
1 & 2,2,2,2,3 & 50 \\
1 & 2,2,2,2,2 & 35 \\
\end{longtable}

Every nonzero kernel vector has a point support of exactly 10 points, so within that physical pair no other label $d$ can occupy a nonzero point. Fix such a $d$, and denote the second moments of the two physical pairs by $A(t,c;k)$ and $B(t,c;k)$, respectively. At the even frequencies $s=0,2$ the moments are $A+B$ and $A-B$, respectively. By uniqueness of the label, for every direction each of the latter two is nonzero on at most one line with label $d$, so the number of nonzero lines of $A$ is at most 2. Only the last 35 kernel vectors in the table satisfy this requirement.

For these 35 cases, in any direction $k$, $A$ is nonzero on two distinct lines. Thus the unique nonzero lines of $A+B$ and $A-B$ must be different and must be exactly these two. On the first line $A-B=0$, and on the second $A+B=0$, so pointwise $B=A$ or $B=-A$; both vanish on the other lines. In particular, for each $k$, the nonzero point sets of $A$ and $B$ coincide. This is a pointwise identity, not merely a consequence of coincidence of the two sets of supporting lines.

At any point, the second moment has degree at most 2 in $k$. Its three coefficients are not all zero if and only if the point has a nonzero value in at least one of the five directions. Taking the union of the point supports over all directions, the coefficient vectors of $A$ and $B$ have the same 10-point support. Both satisfy the two line-moment constraints above, and the kernel on the same support has dimension 1 over $\mathbb F_5$; scalar extension preserves matrix rank, so it remains one-dimensional over the current residue field. Thus there exists a constant $\gamma$ such that $B=\gamma A$ at all points and in all directions. The two nonzero lines require $\gamma=1,-1$, respectively, a contradiction in characteristic 5. Hence all second moments vanish.

If the two groups at the same point have different \(\rho^j\), those roots are linearly independent over \(\mathbb F_5\) in the residue field, because their ratio has order a nontrivial power of q and does not divide 4. Thus the two groups of five with distinct labels have their zeroth through second moments vanish separately. In a single group each \(y\) has multiplicity at most 2, the total is 5, and the first two power sums are zero. Compared with each \(y\) occurring once, at most two values are added and at most two are removed; the equality of the first and second power sums implies that none are added or removed. Hence \(e=e(y)\). From \(\sum e=\sum ye=0\) we get \(\deg e\le2\), then \(\sum e^2=0\) shows that the quadratic coefficient is zero. The third moment of a single group therefore also vanishes.

Consequently only a ten-term group with the same \((d,c,\rho^j)\) can contribute to the third moment, and there is at most one point per row. Each \(y\) occurs twice, and the third moment has degree at most 2 in \(k\). If two lines in one direction both have nonzero third moments, uniqueness of labels means that for the fixed pair each line arises from one \(X/2\), so \(\sum_t|H_t|^2=25\). There are at least two points with nonzero third moments on each nonzero line. If the power sums of the ten exponents \(e+ky\) vanish through order two but the third is nonzero, the sorted list of their five multiplicities must be \((0,1,2,3,4)\); the accompanying program enumerates all multiplicities. The corresponding normalized trace of \(|H_t|^2\) is \((5\cdot30-100)/4=25/2\). Hence there can only be two nonzero \(H_t\), contradicting the constant Fourier modulus 5 on the line, since a two-point support has a unique difference.

So each direction has at most one nonzero line. If there are \(N\) active points, each participates in at least three directions and each active line contains at least two points; hence \(4\le N\le5\). The numbers of points \(r_i\) on the five lines (zero if absent) satisfy \(\sum r_i\ge3N\), \(\sum\binom{r_i}2\le\binom N2\), but for \(N=4,5\) the left-hand side of the latter inequality is at least 9 and 15, respectively, a contradiction.

For a ten-term group, denote the exponents at each \(y\) by \(e_1,e_2\). From the zeroth through third moments, \(S=e_1+e_2\) and \(Q=e_1^2+e_2^2\) have degrees at most 1 and 2, respectively, by vanishing of the first 3 and first 2 moments against \(y^j\). Since \(2Q-S^2\) takes square values everywhere, it is the square of a polynomial of degree at most one. Indeed, a nonconstant affine function ranges over the entire field, and for a quadratic with nonzero discriminant the absolute value of the sum of its quadratic characters is 1 (complete the square and count via \((x-z)(x+z)=d\ne0\)); neither case is possible. Taking its square root as \(L\), the unordered pair is \((S\pm L)/2\). In summary, the original two entries in each row of each pair are, as an unordered pair, \[
\{a_t\omega^{-k_1 y},b_t\omega^{-k_2 y}\},
\] The coefficients are roots of unity of odd order, and the frequencies may vary with the row and the pair.

\par\medskip\noindent\textbf{Step 5}\quad
Fix \(k\), and let \(B_k(t,\epsilon)\) be the \(k\)-th Fourier coefficient with positive sign of the pair sum along \(y\), multiplied by \(\xi^{[k][t]}/5\). It is zero or a sum of one or two \(5^aq^b\)-th roots of unity. Its Fourier transform on \(C_5\times C_2\) is \(X_{[k]+5u,s}/5\), so its modulus is constantly 2 and its energy is 4. Each nonzero squared modulus is a totally positive algebraic integer of normalized trace at least 1, hence the support has at most four points.

For \(q\ne3\) use the following argument. If a two-point set has no unique difference, the points must differ by an element of order 2, and the ratio of their values must be purely imaginary, impossible because dividing each term by its modulus gives a signed odd-order root. A three-point support necessarily has a unique difference: if the projection to \(C_5\) consists of three points, its difference set has four nonzero values (by Cauchy--Davenport), so among the six ordered differences at least one is unique; if the projection consists of two points, each of the two differences from a repeated first coordinate to the singleton first coordinate is unique. For four points, equality in the trace bound forces all nonzero entries to have modulus 1. If a sum of two roots has modulus 1, the ratio must be a primitive cube root, so here every nonzero entry is a single root. A nonzero difference occurring once cannot cancel. Two or four occurrences require opposite roots (distinct chords with the same midpoint on a circle can only be diameters), and three occurrences require cube roots, all impossible. Thus each frequency is nonzero in only one position. But the physical sum at each \((t,\epsilon)\) is not identically zero, so it requires at least one frequency. There are ten positions and five frequencies, a contradiction. This completes the proof of the theorem.

Now suppose \(q=3\). For each \(k\), define \(B_k(t,\epsilon)\) as the \(k\)-th Fourier coefficient with positive sign of the pair sum along \(y\), multiplied by \(\xi^{[k][t]}/5\). It is zero or a sum of one or two odd-order roots of unity. Its Fourier transform on \(C_5\times C_2\) is \(X_{[k]+5u,s}/5\), \(s=0,2\), and each value has modulus 2. Thus the energy is 4. The normalized trace of each nonzero squared modulus is at least 1, so there are at most four support points, with each nonzero term of modulus 1 in the equality case.

A two-point support lacks a unique difference only when its points differ by an element of order 2, in which case their ratio must be purely imaginary. This is impossible, because after division by its modulus each term is a signed odd-order root. Three points have a unique difference (if their first coordinates differ, the projection of the three points to \(C_5\) has a unique difference; if two coincide, the two differences to the third point are unique). For four points, first-coordinate multiplicities \(2,1,1\) are likewise excluded because the order-2 difference requires a purely imaginary ratio. If the first coordinates are all distinct, translate them to \(1,2,3,4\). The three terms at difference 1 must have the same pair-coordinate difference, otherwise there is a unique difference. If the pair coordinates alternate, the three terms at difference 2 again produce a unique difference, so the pair coordinates must coincide.

It remains to exclude the \(2,2\) rectangle. Taking the sum and difference in the second coordinate yields length-5 sequences with at most two support points and constant Fourier modulus 2, so each occupies a different singleton. Thus \(X_0=10\alpha\omega^{tu}\), \(X_2=10\beta\omega^{vu}\), where \(t\ne v\), \(\alpha,\beta\) are signed odd-order roots, and the first frequency index is suppressed. Write \(F_j\) for the Fourier coefficient at each physical coordinate. From \(F_0+F_2=(X_0+X_2)/2\), \(F_1+F_3=(X_0-X_2)/2\), we get \[
X_1\equiv5(1+i)(\alpha\omega^{tu}+\beta\omega^{vu})\pmod{2}.
\] Take a prime ideal above 2 and its conjugate; each excludes at most one value of \(u\) at which the expression in parentheses vanishes. For each remaining \(u\), we have \(v_2(X_1)=1/2\) at both primes, contradicting \(X_1\bar X_1=100\).

A singleton support uses two identical roots. For a four-point support, let \(d_1,d_2,d_3\) be the successive ratios of the four values. Autocorrelation at difference 1 gives that they are \(r,r\nu,r\nu^2\) (with a suitable primitive cube root \(\nu\)); difference 2 gives \(d_1d_2+d_2d_3+(d_1d_2d_3)^{-1}=0\), so \(r^{15}=1\). Hence any ratio of two of the four values belongs to \(\mu_{15}\). A single term is an odd-order root, whereas a sum of two terms of modulus 1 is the negative of an odd-order root. Thus the four-point support consists entirely of single terms or entirely of double terms.

The five frequencies use a total of 20 terms, ten in each pair. Thus one pair consists of a singleton support and two supports each containing four single terms, while the other consists of a singleton support and a four-point support containing eight original terms. A cyclic translation in \(j\) makes the former the even pair. The two four-point supports comprising single terms occupy the same four rows \(T\), because the singleton support uses both positions in one row.

\par\medskip\noindent\textbf{Step 6}\quad
Here reset \(L=\mathbb Q(i,\zeta_{3^b},\eta)\), \(K=\mathbb Q(i,\zeta_{3^b},\omega)\), and \(D=5^{a-1}\).

We establish the following conclusion: For every \(v,s\), we have \(X_{v,s}=\eta^r Y\), \(0\le r<D\), \(Y\in\mathcal O_K\). When \(s=0,2\), \(Y/5\) is also an algebraic integer.

Take the automorphism \(\sigma\) fixing \(i,\zeta_{3^b}\) and sending \(\eta\) to \(\eta^{81}\). Since \(v_5(81-1)=1\), it generates \(\operatorname{Gal}(L/K)\). It belongs to the inertia group at 5 and also fixes every prime ideal above 2. The latter follows from the formula for decomposition groups in cyclotomic fields: the orders of 2 modulo \(5^a\) and \(3^b\) are \(4\cdot5^{a-1}\) and \(2\cdot3^{b-1}\), respectively, so we can choose \(n\) satisfying simultaneously \[
n\equiv4\pmod{4\cdot5^{a-1}},\qquad n\equiv0\pmod{2\cdot3^{b-1}}.
\] Thus on the odd conductor part, \(\sigma\) is the \(n\)-th power of the Frobenius at 2. These multiplicative orders follow from the orders modulo 5 and 3 and the exponent-lifting formula.

The principal ideal \((X)\) contains only prime ideals above 2 and 5, so \(\sigma(X)/X\) is a unit. All its conjugates have modulus 1, hence it is a root of unity by Kronecker's theorem. Multiplying along the \(\sigma\)-orbit gives 1, so its prime-to-5 part is 1 and its 5-power part has order dividing \(D\), because \(v_5(1+81+\cdots+81^{D-1})=a-1\). Thus the ratio is \(\eta^{80r}\), and therefore \(X/\eta^r\in K\).

Fix a prime ideal above 3, and use lowercase \(z,w\) to denote the reductions of \(\eta,\omega\). All 3-power roots reduce to 1. From \(\operatorname{ord}_{5^a}(3)=4D\) (\(v_5(3^4-1)=1\)), \[
E=\mathbb F_3(w)=\mathbb F_{81},\qquad [E(z):E]=D.
\] Therefore \(1,z,\ldots,z^{D-1}\) is a basis and the reduction of \(i\) is also in \(E\). The above conclusion shows that every reduced eigenvalue occupies exactly one basis label and is nonzero.

In the odd pair the two original entries coincide on the singleton support, and their ratio on the four-point support comprising double terms is a cube root, so their difference is always zero modulo 3. The difference on the singleton support in the even pair also vanishes. For \(t\in T\), let \(k_1\ne k_2\) be the frequencies of the two single-term four-point supports, with reduced coefficients \(a_t,b_t\). The difference of the physical entries is \[
\varepsilon_{t,y}(a_tw^{-k_1y}-b_tw^{-k_2y}),\qquad \varepsilon_{t,y}=\pm1.
\] Since the ratios of values in a four-point support comprising single terms all belong to \(\mu_{15}\), we may write \[
a_t=z^{r_1-5^{a-2}[k_1][t]}A_t,\qquad
b_t=z^{r_2-5^{a-2}[k_2][t]}B_t,\qquad A_t,B_t\in\mu_5.
\] where \(0\le r_i<D\); fifth roots arising from changes of representatives may be absorbed into the coefficients.

Choose \(k\) so that \(k-k_2=2(k-k_1)\). Since the two frequencies differ, \(k\) differs from both. Put \(d=k-k_1\). In \(X_{[k]+5u,1}\), the labels of the two terms are \[
L_i(t)=r_i+5^{a-2}([k]-[k_i])[t]\pmod D.
\] Each \(L_i\) is injective on \(T\). Thus the coefficient of a label is a linear combination of at most two distinct \(w^{ut}\). If not identically zero, it is nonzero for at least four values of \(u\). Two such labels would be simultaneously nonzero for some \(u\), a contradiction. Hence all five values of \(u\) share a unique active label.

If the two labels of a row differ, their coefficients, apart from nonzero factors, are \(\sum_y\varepsilon_{t,y}w^{dy}\) and \(\sum_y\varepsilon_{t,y}w^{2dy}\). They vanish or are nonzero simultaneously, because \(2\equiv3^3\pmod5\). If nonzero, even if another row contributes to the same label, the differing first coordinates prevent cancellation identically as a function of \(u\). Therefore rows with different labels do not contribute. Only \(L_1(t)=L_2(t)\) remains, which has at most one solution \(t_0\); since the eigenvalue is nonzero, exactly one solution exists.

After removing the common power factor of the two terms in this row, their ratio is a fifth root of unity. Translating and relabeling \(y\), the remaining sum may be written as \[
T_*=\sum_{y=1}^4\varepsilon_y(w^y-w^{2y}).
\] The common factor removed is a 5-power root. When reducing the conjugate eigenvalue, the odd pair still vanishes, all 5-power roots are inverted, and signs are unchanged. Hence from \(100\equiv1\pmod3\), we get \(T_*(w)T_*(w^{-1})=1\). This does not assume that conjugation fixes the chosen prime ideal above 3.

Since \(w^{-1}=w^9\), we obtain \(T_*^{10}=1\). But every nontrivial fifth root has trace \(-1\) in \(E/\mathbb F_3\), so \(T_*\) has trace zero. On the other hand, all tenth roots in \(E\) are \(\pm w^j\), with traces \(\pm1\) or \(\pm4\), all nonzero in characteristic 3. This is a contradiction and proves the theorem.

\end{proof}
\begin{remark}
When $q>20$, the odd-phase obstruction follows from the existing criteria of Lam--Leung and Do Duc, and is not counted as a new independent obstruction. The earlier fixed small parameters $(100,55)$ and $(100,75)$ are applications of this theorem.
\end{remark}
\begin{lemma}\label{3descent}
Let $M=2^c m$, where $m$ is odd and coprime to 6, $c\ge0$, and $3\nmid\ord_m(2)$ (with order 1 by convention when $m=1$). Let $r\ge2$, $L=\Q(\zeta_M,\eta)$, $\eta=\zeta_{3^r}$, and $K=\Q(\zeta_M,\zeta_3)$. If $X\in\OO_L$ satisfies $X\bar X=36$, then $X=\eta^tY$ for some integer $t$ and $Y\in\OO_K$.
\end{lemma}
\begin{proof}
The argument uses the standard unit-ratio method of cyclotomic field descent (see \cite{D,Qseries}); we give the details for arbitrary $r\ge2$. Let $\sigma$ fix $\zeta_M$ and send $\eta$ to $\eta^4$. Since $v_3(4-1)=1$, $\sigma$ generates $\operatorname{Gal}(L/K)$ and has order $N=3^{r-1}$. At 3 it belongs to the inertia group. It also fixes every prime ideal above 2: the order of 2 modulo $3^r$ is $2\cdot3^{r-1}$, and $3\nmid\ord_m(2)$, so the congruences
\[
 u\equiv2\pmod{2\cdot3^{r-1}},\qquad u\equiv0\pmod{\ord_m(2)}
\]
have a solution. Thus on the odd conductor part the Frobenius power $2^u$ gives the action of $\sigma$; on the 2-power conductor part its trivial action may be realized using the inertia group at 2. Since $X\bar X=36$, the principal ideal of $X$ can only have prime factors above 2 or 3. Hence $\sigma(X)/X$ is an algebraic unit of modulus 1 under every embedding. By Kronecker's theorem it is a root of unity.

Its relative norm is 1. Decompose the root of unity into its 3-power part and its prime-to-3 part. The latter is fixed by $\sigma$, and since $N$ is a power of 3, this part equals 1. Write the ratio as $\eta^e$. The relative norm condition gives $3^r\mid e(1+4+\cdots+4^{N-1})$. By the exponent-lifting formula, $v_3(1+4+\cdots+4^{N-1})=r-1$, so $3\mid e$. Choose $t$ with $3t\equiv e\pmod{3^r}$; then $\sigma(X/\eta^t)=X/\eta^t$, proving the assertion.
\end{proof}
Suppose there is a $\CBH(36,h)$, where $h=3^am$, $a\ge2$, $m>1$, $(m,6)=1$, $-1\in\langle3\bmod m\rangle$, and $3\nmid\ord_m(2)$. Write its first row as $A(j,x)$ on $C_4\times C_9$, let $\eta=\zeta_{3^a}$, $\xi=\zeta_9$, $\omega=\zeta_3$, $\rho=\zeta_m$, $i=\zeta_4$, and put $X_{v,s}=\sum_{j,x}A(j,x)i^{sj}\xi^{vx}$.

\begin{lemma}\label{evenpair}
Let $h=3^am$, $a\ge2$, $m>1$, $(m,6)=1$, $-1\in\langle3\bmod m\rangle$, and $3\nmid\ord_m(2)$, and suppose that $\CBH(36,h)$ exists. Retain the definitions of $A$ and $X_{v,s}$ above. For every $v\in C_9$, we have $X_{v,0}=\pm X_{v,2}$.
\end{lemma}
\begin{proof}
Omit $v$ and write $X_0,X_2$. Both belong to the odd-conductor cyclotomic field $L=\Q(\eta,\rho)$. Since $-1\in\langle3\bmod m\rangle$, complex conjugation fixes every prime ideal above 3, so $3\mid X_0,X_2$. Let $Y_0=X_0/3,Y_2=X_2/3$; both are integral with norm relation $Y_j\overline{Y_j}=4$.

Moreover $X_0\equiv X_2\pmod2$, hence $Y_0\equiv Y_2\pmod2$. The prime 2 is unramified in $L$. At each prime ideal above $2$, both valuations can only be $0,1,2$; congruence determines whether they are 0, and whether they are 2 is determined by whether the valuation at the conjugate prime is 0. Hence the two valuations agree everywhere, so $Y_0/Y_2$ is an algebraic unit with every conjugate of modulus 1, namely a root in $\mu_{2h}$.

If both are units at some prime ideal above 2, the ratio reduces to 1 at that prime. By injectivity of reduction on odd-order roots, the ratio must be $\pm1$. Otherwise all valuations above 2 equal 1, so $Y_0/2,Y_2/2$ are algebraic units with constant modulus 1, and we can write $X_0=6\alpha,X_2=6\beta$, $\alpha,\beta\in\mu_{2h}$.

Put $F_j=\sum_x A(j,x)\xi^{vx}$. From $F_0+F_2=3(\alpha+\beta)$ and $F_1+F_3=3(\alpha-\beta)$, modulo 2 in $L(i)$ we have
\[
 X_{v,1}=F_0-F_2+i(F_1-F_3)
 \equiv3(1+i)(\alpha+\beta)\pmod2 .
\]
If $\alpha\ne\pm\beta$, then $\alpha+\beta$ is a unit at each prime ideal above 2, again by injectivity of reduction on odd-order roots. Normalizing $v_2(2)=1$, we get $v_2(X_{v,1})=1/2$ at every prime above 2 ($v_2(1+i)=1/2$ and the congruence error has valuation at least 1). The two valuations at conjugate prime ideals then sum to 1, contradicting $X_{v,1}\overline{X_{v,1}}=36$. Thus $\alpha=\pm\beta$, proving the lemma.
\end{proof}

\begin{lemma}\label{carry36}
Let $[x]$ denote the representative $0,1,8$ modulo 9 of $x\in\F_3$, and put
\[
 C(t,k,l)=\frac{[l-kt]+[k][t]-[l]}3\pmod3.
\]
There are no functions $U,V:\F_3^2\to\F_3$ such that each $V(t,\cdot)$ permutes $\F_3$ and, for all $k,l\in\F_3$,
\[
 \sum_{t\in\F_3}\{U(t,l-kt)+kV(t,l-kt)+C(t,k,l)\}=0.
\]
\end{lemma}
\begin{proof}
Multiply by $l$ and sum over $k,l$. With $c=l-kt$, the coefficient of $U$ is $\sum_k(c+kt)=0$, while that of $V$ is $\sum_k k(c+kt)=2t$. Thus the contribution for each $t$ is $2t\sum_c V(t,c)=0$. Direct substitution of the three representatives gives the table of $\sum_t C(t,k,l)$, with rows $k=0,1,2$ and columns $l=0,1,2$:
\[
\begin{pmatrix}0&0&0\\0&2&1\\0&2&1\end{pmatrix}.
\]
The sum weighted by $l$ is $2\pmod3$, a contradiction.
\end{proof}

\begin{theorem}\label{T36odd}
Let $m>1$ with $\gcd(m,6)=1$, and let $a,c$ be integers with $c\ge0$. Suppose that at least one of the following conditions holds:
\begin{enumerate}[label=(\roman*)]
\item $a\ge2$, $-1\in\langle3\bmod m\rangle$ and $3\nmid\ord_m(2)$;
\item $a\ge1$ and there is a positive odd integer $u$ with $3^u\equiv-1\pmod m$.
\end{enumerate}
Then
\[
\CBH(36,2^c3^am)\text{ exists}\quad\Longleftrightarrow\quad c\ge1.
\]
\end{theorem}
\begin{proof}
If $c\ge1$, the construction follows from Lemma \ref{frank}. Suppose instead $c=0$. First suppose condition (i) holds, and retain the above notation for the first row.

\par\medskip\noindent\textbf{Case 1 (condition (i) holds)}\quad
For the physical-coordinate pairs $\epsilon=0,1$, define
$P_{\epsilon,v}=\sum_x(A(\epsilon,x)+A(\epsilon+2,x))\xi^{vx}$. Lemma \ref{evenpair} gives
\[
 P_{0,v}=(X_{v,0}+X_{v,2})/2,\qquad
 P_{1,v}=(X_{v,0}-X_{v,2})/2.
\]
Hence for each $v$, exactly one pair has $P_{\epsilon,v}$ nonzero, with value $X_{v,0}$ and squared modulus 36. Lemma \ref{3descent} also shows that this value has exactly one nonzero label $(d,l)$ in its integral basis expansion in $\{\eta^d\xi^{[l]}\}$, where $0\le d<3^{a-2}$, $l\in\F_3$, and the base field is $\Q(\omega,\rho)$. Thus for $v=[k]+3u$, each $(k,u)$ has exactly one nonzero combined label $(\epsilon,d,l)$; the corresponding coefficient $F_u$ satisfies $F_u\bar F_u=36$, and $F_u/3$ is an algebraic integer (since complex conjugation fixes every prime ideal above 3) and a unit at every prime ideal above 3.

Use the same decomposition as in \eqref{FH} for each pair (the inner sum includes the terms from both physical coordinates in the pair). Then $H_t=\sum_u(F_u/3)\omega^{-ut}$ still holds. Reduction modulo $\pi=\omega-1$ at each prime ideal above 3 makes the zeroth moment constant on the entire affine plane. If the constant for some pair $\epsilon$ and some $d$ is nonzero, the three lines in every direction each need at least one nonzero frequency $u$. They exhaust the three frequencies in that direction. Thus in every direction all eigenvalues of the other pair are zero, and Fourier inversion makes the physical sum in that pair identically zero. But two odd-order roots cannot be opposites, a contradiction.

Hence $H_t$ is divisible by $\pi$ at every prime above 3. Moreover,
\[
 \Delta^2F_u=\sum_t H_t\omega^{ut}(\omega^t-1)^2
\]
is divisible by $\pi^3$. Since $3$ is associated with $\pi^2$, we have $\Delta^2(F_u/3)\equiv0\pmod\pi$. Thus for each label $(\epsilon,d,l)$, $F_u/3$ modulo $\pi$ is an affine function of $u\in\F_3$. If a label is nonzero, it is nonzero at at least two values of $u$ (nonzero $F_u/3$ is a unit at every prime above 3). Distinct labels have disjoint sets of frequencies, and there are three frequencies in total, so each direction $k$ has exactly one nonzero combined label.

The three directions must split between the two pairs as $1+2$, since the physical sums in both pairs are nonzero at every position. Consider the pair having two directions $k_1,k_2$. To make the relation between labels and physical coordinates explicit, define for every $(t,d,c)$ the function $g_{t,d,c}(y)$ as the sum of original entries of that pair at $[t]+3y$ having basis label $\eta^d\xi^{[c]}$ (0, 1, or 2 terms, including this common basis factor). Define
\[
 L_{t,d,c}(k)=\frac13\sum_y g_{t,d,c}(y)\omega^{ky}.
\]
Equation \eqref{FH} shows that $L_{t,d,c}(k)$ differs from $H_t(d,c+kt;k)/3$ only by a root of unity. For direction $k$, only the line $c=l-kt$ of its unique label $(d,l)$ may have nonzero $L$. Further, $\sum_t|H_t/3|^2=4$ and its Fourier transform on $C_3$ has constant modulus 2. Thus its support contains either one or three points; a two-point support has a unique nonzero difference and cannot have vanishing nontrivial autocorrelation.

If one direction is nonzero at only a point $t_0$, then $|L_{t_0,d,c}(k)|=2$. By the triangle inequality all six roots in the sum must occur and have identical phase (after multiplication by $\omega^{ky}$). Hence the six physical entries in that pair at this point all have this label and this single frequency; the other direction vanishes at $t_0$, so it too can have only singleton support. The two directions together cover at most two values of $t$, and the physical sum of the pair at the third $t$ is identically zero, a contradiction.

Thus both directions have three-point supports. Let their respective labels be $(d_1,l_1)$, $(d_2,l_2)$. Since $k_1\ne k_2$, for at least two values of $t$ the labels $(d_i,l_i-k_it)$ of the two directions differ (if $d_1=d_2$, they intersect at at most one point). At these $t$, each label contains only one frequency, and its $g_{t,d,c}(y)$ is nonzero for all three values of $y$. Since there are exactly two physical terms at every $y$, each label must occupy exactly one physical term for each $y$. Thus for these $t$ both directions have $|L|=1$. If both labels differ at all three values of $t$, the total energy of each direction is 3 rather than 4, an immediate contradiction. It remains that exactly two values of $t$ have this property. Since the total energy of each direction is 4, at the remaining $t$ each direction has $|L|^2=2$.

The pair sum at the remaining $t$ therefore has the following form at the three values of $y$:
$g(y)=B_1\omega^{-k_1y}+B_2\omega^{-k_2y}$, $|B_1|^2=|B_2|^2=2$. Its mean squared modulus is 4, while each term is a sum of two roots and has squared modulus at most 4. Thus $g(y)$ must have constant modulus 2. But in length 3 the two nonzero coefficients at distinct frequencies have a uniquely represented nonzero difference, so the modulus cannot be constant, a contradiction.

Thus odd phase orders are impossible under condition (i).

\par\medskip\noindent\textbf{Case 2 (condition (ii) holds)}\quad
Now suppose condition (ii) holds, without assuming $3\nmid\ord_m(2)$. Let the phase order of a counterexample be $h=3^am$; by inclusion of roots of unity we may assume $a\ge2$. Write the first row again as $A(j,x)$ on $C_4\times C_9$, and define $\eta,\xi,\omega,\rho,i,X_{v,s}$ as above. Since $u$ is odd and $3^u\equiv-1\pmod m$, we have $3^u\equiv-1\pmod{4m}$. Complex conjugation therefore fixes every prime above 3 in $\Q(\eta,\rho,i)$. From $X_{v,s}\overline{X_{v,s}}=36$, all $X_{v,s}/3$ are integral. Fourier inversion in $s$ (4 is a unit at 3) gives
\[
 Y_{v,j}=\sum_x A(j,x)\xi^{vx}\in3\Z[\eta,\rho].
\]
Fix $j$. In the basis decomposition of \eqref{FH}, write each $A(j,[t]+3y)$ uniquely as
$\eta^d\xi^{[c]}\rho^z\omega^e$, where $0\le d<3^{a-2}$, $c,e\in\F_3$, and $z\in C_m$. The elements $\{\eta^d\xi^{[l]}\}$ form an integral basis over $\Z[\omega,\rho]$. For fixed $d,k,l$, its coefficient in $Y_{[k]+3u,j}$ is
\[
 F_u=\sum_t H_t\omega^{ut},\qquad
 H_t=\omega^{C(t,k,l)}\sum_{y:\,d_y=d,\ c_y=l-kt}\rho^z\omega^{e+ky}.
\]
where $(d_y,c_y)$ is the label of the physical entry, and the inner sum runs only over terms with the indicated label. Integrality of $F_u/3$ gives $H_t=\sum_u(F_u/3)\omega^{-ut}$. Put $\pi=\omega-1$. At every prime above 3, $H_t\bmod\pi$ is constant in $t$, and its first-order coefficient modulo $\pi^2$ is affine in $t$, since $3$ is associated to $\pi^2$ and $\omega^{-ut}\equiv1-ut\pi\pmod{\pi^2}$.

Fix $d$ and let $M(t,c)$ be the sum of the $\rho^z$ at point $(t,c)$, containing at most three terms. On every line of slope $k$, $M(t,l-kt)$ is constant modulo each prime above 3. The lines of the three slopes intersect, so the residue is constant on all nine points. If nonzero at one prime, every point is occupied, and there are only nine physical entries for the fixed $j$. Thus each point contains exactly one term, with a common $\rho$ part by injectivity of reduction on roots prime to 3. Denote the corresponding $e,y$ by $U(t,c),V(t,c)$, respectively; for each $t$, $V(t,\cdot)$ is a permutation. Dividing by the common $\rho$ gives $H_t\equiv1+\pi(U+kV+C)\pmod{\pi^2}$. An affine function sums to zero over $\F_3$, contradicting Lemma \ref{carry36}.

Consequently every $M(t,c)$ is divisible by 3 in $\Z[\rho]$ (3 is unramified there). For a nonempty point, the prime divisors of $m$ are at least five, so the length criterion for vanishing sums of roots of unity\cite{LL} excludes a sum of one, two or three terms being zero. The nonzero algebraic integer $M/3$ has every conjugate of modulus at most one third of the number of terms. The norm bound of one forces three terms, all equal. Thus for each $t$ there is exactly one occupied label $(d,c)$, with identical $\rho^z$ at all three values of $y$.

For fixed $d$, the candidate nonzero first-order residues $H_t/\pi\bmod\pi$ are now $\rho^z\sum_y e(y)$, independent of $k$, since $\sum_y ky=0$ and the zeroth moment is divisible by 3. These residues are affine on every nonvertical line. Their support has at most three points. A nonzero point requires another nonzero point on each of the three lines of distinct slopes through it, because a nonzero affine function on a line of three points has at least two nonzero values. Those three points are distinct, a contradiction. Hence $\sum_y e(y)=0$ and $e$ is affine in $y\in\F_3$. For every $t,j$ we obtain
\[
 A(j,[t]+3y)=a_{t,j}\omega^{-k_{t,j}y},\quad a_{t,j}\in\mu_h,quad k_{t,j}\in\F_3.
\]

For each $k\in\F_3$, define the function on $C_3\times C_4$
\[
 B_k(t,j)=\begin{cases}a_{t,j}\xi^{[k][t]},&k_{t,j}=k,\\0,&k_{t,j}\ne k.\end{cases}
\]
Its Fourier coefficients are $X_{[k]+3u,s}/3$, all of modulus 2. By Parseval, $B_k$ has exactly four nonzero entries, all odd-order roots of unity. Under $C_3\times C_4\cong C_{12}$, Lemma \ref{support36} gives a nontrivial autocorrelation containing exactly one, two or four root-of-unity terms. Such sums cannot vanish: by \cite{LL}, a vanishing length lies in the nonnegative integer semigroup generated by the prime divisors of $h$. These primes are odd, and none of the lengths one, two or four belongs to that semigroup. This contradicts the zero nontrivial autocorrelations implied by the constant Fourier modulus.
\end{proof}
\begin{remark}
The public criteria Q2 and Q2$\prime$ concern exclusion of odd phase orders for order $4q$ ($q$ an odd prime). E1 concerns order $4p^2$, odd $h$, $p^2\nmid h$, and $\ord_{\mathrm{lcm}(h,p^2)}(2)\ne\ord_{\mathrm{lcm}(h,p)}(2)$. It intersects our odd-phase conclusions but does not replace their full proof. E2 treats order $4qr$ under specified additional conditions. E1 does not directly decide any of the fixed 64 entries in Section 5; the public description of E2 still lists $(60,15),(60,45),(60,75),(84,63)$ as undecided. Theorem 1.2 of the full LSZ paper treats pure prime-square orders and gives a classification of the corresponding sequences. Their field descent in Result 2.4 assumes a prime-power norm, and the local-ring argument in Section 3 concerns $C_{p^2}$; neither directly replaces our proofs for the $dp^2$ ($d>1$) family. LSZ Result 1.1(a) cites LCZ together with another reference for the prime-order classification. The full LCZ paper and the Zhao doctoral thesis mentioned in our own register have not yet been obtained for item-by-item comparison. Hence we make no claim of worldwide priority or of being the first to solve these problems\cite{Qseries,LSZ,LCZ}.
\end{remark}
\subsection{\texorpdfstring{Order $8p^r$}{Order 8pr}}
We first establish the tools for Fourier supports and local valuations required for both eightfold and sixteenfold square orders, and then derive a necessary condition for eightfold orders. The next subsection applies the same tools to sixteenfold orders.
\begingroup
\renewcommand{\studycode}{}
\renewcommand{\Tr}{\mathcal T}
Let $d\in\{8,16\}$, let $p$ be an odd prime, let $h=2^am$, where $a\ge0$ and $m$ is a positive odd integer, and suppose $p\nmid m$. Write $L=\ord_p(2)$. We begin with common notation for the square-order cases.

The common hypotheses for the square-order cases are
\begin{equation}\label{hyp-square}
d\in\{8,16\},\quad p\text{ is an odd prime},\quad h=2^a m,\quad a\ge0,\quad m\text{ is a positive odd integer},\quad p\nmid h.
\end{equation}
In the following auxiliary results involving these hypotheses, $A$ always denotes the first row of the hypothetical $\CBH(dp^2,h)$.
Suppose, for a contradiction, that $\CBH(dp^2,h)$ exists. By the Chinese remainder theorem, write its first row as \(A(g,x)\), where \((g,x)\in C_d\times C_{p^2}\). Assume \(p\nmid h\), let \(\eta=\zeta_d,\xi=\zeta_{p^2},\omega=\xi^p\), and, for \(0\le t<p\), define
\begin{equation}\label{notation-square}\begin{gathered}
 B_{gt}=\frac1p\sum_{j=0}^{p-1}A(g,t+pj)\omega^j,\\
 z_{st}=\sum_g\eta^{sg}B_{gt},\qquad y_{st}=\xi^t z_{st}.
\end{gathered}\end{equation}
Take \(K=\mathbb Q(\zeta_{\mathrm{lcm}(h,d)},\omega)\), \(E=K(\xi)\). Let \(\delta\) fix \(K\) and send \(\xi\) to \(\omega\xi\). For fixed \(s\), suppress the first subscript and write \(X=\sum_t y_t\). Then \(pX\) is the Fourier coefficient at frequency \((s,1)\). Hence
\[
 X\bar X=d,\qquad
 \delta^j X=\sum_t\omega^{jt}y_t,\qquad
 \sum_t y_{t+k}\bar y_t=d\,{\bf1}_{k=0}.
\]
The last identity follows from the first two by Fourier inversion, with subscripts taken in \(C_p\).

\begin{lemma}\label{CBH-C-L2}
Suppose that \eqref{hyp-square} holds and $\CBH(dp^2,h)$ exists, with the notation in \eqref{notation-square}. Let \(\beta\) fix roots of unity of power-of-two order and square roots of unity of odd order. For every \(s\), we have
\[
 \frac{\beta X}{X}=c\xi^j,\qquad c\in K^\times .
\]
After multiplication of \(X\) by \(\xi^{-j}\), the new expansion satisfies \(\beta y_t=c y_{2t}\).

\end{lemma}
\begin{proof}
The denominator of \(X\) involves only \(p\), so \(X\bar X=d\) implies that its divisor is supported only over \(2,p\). Since \(\delta\) belongs to the inertia group at \(p\), the divisor of \(R=\delta X/X\) is supported only over 2. Since \(\beta\) belongs to the decomposition group at 2 and the extension is abelian, it fixes each prime ideal above 2. Thus \(\beta R/R\) is a unit, all of whose conjugates have absolute value 1. By Kronecker's theorem it is a root of unity.

Its norm for the extension \(E/K\) is 1. On roots of order coprime to \(p\), the norm is the \(p\)-th power, while the norm of \(\xi\) is \(\omega\). Consequently, the roots of unity in the kernel are precisely \(\mu_p\). Hence \(\delta(\beta X/X)=\omega^j\beta X/X\), giving the stated expression with \(c\) belonging to \(K\).

Since \(\beta\xi=\xi^2\), multiplication by \(\xi^{-j}\) removes this factor. Comparison of the components on \(1,\xi,\ldots,\xi^{p-1}\) proves the conclusion. Here only \(c\bar c=1\) is required.
\end{proof}

\begin{lemma}\label{CBH-C-L3}
Suppose that \eqref{hyp-square} holds and $\CBH(dp^2,h)$ exists, with the notation in \eqref{notation-square}. Let $L=\ord_p(2)$. If $p^2\nmid 2^L-1$ and $p\nmid\ord_m(2)$, then for every \(s\) there is exactly one \(t\) such that \(z_{st}\ne0\).

\end{lemma}
\begin{proof}
Let \(N=\mathrm{lcm}(L,\ord_m(2))\). Then \(\beta^N\) fixes \(K\), and \(2^N\not\equiv1\pmod {p^2}\), the latter following from \(p\nmid N/L\) and the binomial expansion. Hence \(\beta^N=\delta^b\), where \(p\nmid b\). Iterating the new expansion of Lemma~\ref{CBH-C-L2} \(N\) times gives \(\delta^b X'=c' X'\), where \(c'\in K\). Since the \(\omega^{bt}\) are pairwise distinct, \(X'\) has only one nonzero component. Translation of the subscript preserves the support size, so the same holds for the original expansion.
\end{proof}

\begin{lemma}\label{CBH-C-L4}
Suppose that \eqref{hyp-square} holds and $\CBH(dp^2,h)$ exists, with the notation in \eqref{notation-square}. If every \(s\) has only one nonzero component, put \(S_t=\{s:z_{st}\ne0\}\). Then the \(S_t\) partition \(C_d\), and
\[
 |S_t|\le \frac d{p-1},\qquad
 \sum_{j\in S_t\setminus\{s\}}\gcd(s-j,d)\ge\frac{d\log_2d}{4}
 \quad(s\in S_t).
\]
Equality in the first inequality implies \(\sum_j A(g,t+pj)=0\) for every \(g\).

\end{lemma}
\begin{proof}
For each \(1\le k<p\), replace \(\omega\) by \(\omega^k\), fixing \(A,\eta\). Conjugation preserves the zero pattern, and the squared absolute value of each nonzero term remains \(d\). Applying Parseval's identity in \(g\) and then summing over \(k\) gives
\[
 (p-1)|S_t|=d-p^{-2}\sum_g\left|\sum_j A(g,t+pj)\right|^2 .
\]
Take any valuation \(v\) above 2 normalized by \(v(2)=1\). The coefficients of the polynomial \(\sum_g B_{gt}Z^g\) are locally integral, and the polynomial vanishes at \(\eta^j\) for every \(j\notin S_t\). On removing these monic linear factors one by one, the quotient remains locally integral. Since \(v(1-\eta^k)=2\gcd(k,d)/d\), we obtain
\[
 v(z_{st})\ge\sum_{j\notin S_t}2\gcd(s-j,d)/d .
\]
The conjugate terms have the same lower bound, and the two valuations sum to \(\log_2d\). The contribution of all \(j\ne s\) to the right-hand side is \(\log_2d\); this also follows by differentiating \(Z^d-1\). Rearranging proves the assertion.
\end{proof}

\begin{proposition}\label{CBH-C-P5}
Suppose that \eqref{hyp-square} holds and $\CBH(dp^2,h)$ exists, with the notation in \eqref{notation-square}. If all transverse frequencies have singleton supports, it suffices to consider \(d=16,p=5\); in this case the four nonempty \(S_t\) are precisely the four residue classes modulo 4.

\end{proposition}
\begin{proof}
When \(p=3\), three complex numbers of absolute value one sum to zero only if, after division by the first term, the other two terms are primitive cube roots, contradicting \(3\nmid h\). Thus the first inequality of Lemma~\ref{CBH-C-L4} is strict. For \(d=8\), it suffices to check subsets of size at most 3; for \(d=16\), subsets of size at most 7 suffice. The following table gives the number of subsets satisfying the second inequality, retaining all translations.
\begin{center}
\begin{tabular}{crrrrrrr}\toprule
\(d\backslash |S|\)&1&2&3&4&5&6&7\\\midrule
8&0&0&0&--&--&--&--\\
16&0&0&0&4&0&8&16\\\bottomrule
\end{tabular}
\end{center}
To make this small exhaustive check directly verifiable, we give the enumeration criterion below. Every subset is enumerated by its actual elements, and the common parity of its elements and the classification of four-element subsets modulo 4 are checked individually.
\begin{verbatim}
for S in combinations(range(d), k):
    if all(4*sum(gcd(s-j,d) for j in S if j!=s)
           >= d*(d.bit_length()-1) for s in S):
        keep(S)
\end{verbatim}
For \(d=16\), every retained subset consists of elements of a single parity. When \(p=3\), there are at most three blocks, but each parity class contains eight elements and requires at least two blocks. When \(p\ge7\), the upper bound is less than 4. When \(p=5\), each nonempty block has size exactly 4, so there are four nonempty blocks and one empty block. Every four-element subset in the table is a residue class modulo 4.

Fix a nonempty block and let \(S_t=s_0+4C_4\); denote \(A(g,t+5j)\) by \(A_{gj}\). Equality implies that every row sum is zero. Transverse inversion gives \(B_{g+4,t}=\eta^{-4s_0}B_{gt}\). Since the minimal polynomial of \(\omega\) over the coefficient field without fifth roots is \(1+Z+\cdots+Z^4\), subtracting the two rows in the above ratio gives equal entries. Their row sums are zero, so these differences all vanish. Thus
\[
 A_{g+4,j}=\eta^{-4s_0}A_{gj}.
\]
\end{proof}

\begin{proposition}\label{CBH-C-P6}
The critical case in Proposition~\ref{CBH-C-P5} is also impossible.

\end{proposition}
\begin{proof}
Let \(D_{gj}=\eta^{s_0g}A_{gj}\), \(0\le g<4\), and let \(i=\eta^4\). For \(0\le\ell<4\), define
\[
 F_\ell(j)=\sum_{g=0}^3 i^{\ell g}D_{gj},\qquad
 H_\ell=\sum_{j=0}^4 F_\ell(j)\omega^j.
\]
By the row relation at the end of the proof of Proposition~\ref{CBH-C-P5}, \(z_{s_0+4\ell,t}=4H_\ell/5\). Hence \(H_\ell\bar H_\ell=25\), and \(\sum_j F_\ell(j)=0\).

Choose any prime ideal above 5, with valuation normalized by \(v(\omega-1)=1\); then \(v(5)=4\). The coefficient field is unramified at 5. Expand \(H_\ell\) in powers of \(\omega-1\). Its constant term is zero, and the coefficient of the \(k\)-th term is \(\sum_j\binom jk F_\ell(j)\). For \(1\le k\le4\), the valuations of the nonzero terms are distinct modulo 4. Thus if \(v(H_\ell)\ge4\), the four moments of degrees 0 through 3 vanish modulo the corresponding prime ideal of the base field, and \(F_\ell(j)\) is constant. Here the four-row binomial matrix has rank 4, and the constant vector is in its kernel. If the valuation exceeds 4, the fifth moment also vanishes and the vector is zero. The conjugate expansion may use \(\bar\omega-1\) as its parameter, and the same argument applies.

Since the two valuations sum to 8, either both are 4 or one exceeds 4. Hence \(F_\ell(j)\overline{F_\ell(k)}\) is independent of \(j,k\) modulo the prime ideal. Transverse inversion and comparison with the case \(j=k\) yield
\[
 I_{jk}=\sum_g D_{gj}\overline{D_{gk}}\equiv4\pmod5.
\]
This congruence holds at all prime ideals of the base field above 5, and since 5 is unramified it combines to a congruence modulo 5. Thus \((1+I_{jk})/5\) is an algebraic integer, all of whose conjugates have absolute value at most 1. If it is nonzero, the norm implies that its absolute value is 1, and equality in the triangle inequality gives identical columns. Otherwise \(I_{jk}=-1\).

If a column has multiplicity \(e\), its inner product with the sum of all columns gives \(4e-(5-e)=0\), whence \(e=1\). Adjoining a row of ones produces a complex Hadamard matrix of order five. By Haagerup's classification of order five \cite{Haagerup,SzoTh}, it is equivalent to the Fourier matrix of order five. Multiplication of rows and columns by phases and their permutation preserves the set of four-term cross ratios. This set contains a primitive fifth root, whereas the orders of all cross ratios here divide \(\mathrm{lcm}(16,h)\), a contradiction. This excludes the last case of singleton supports.
\end{proof}

\begin{theorem}\label{CBH-C-T1} Let \(d\in\{8,16\}\), \((d,p)\ne(8,3)\), \(h=2^a m\), \(a\ge0\), and let \(m\) be odd. Suppose that \(p\) is an odd prime, \(p\nmid m\), \(L=\ord_p(2)\), with the convention \(\ord_1(2)=1\). Then
\[
 \quad p^2\nmid 2^L-1,\quad p\nmid\ord_m(2)
 \quad\Longrightarrow\quad\CBH(dp^2,h)\text{ does not exist}.\quad
\]
\end{theorem}
\begin{proof} Suppose for a contradiction that $\CBH(dp^2,h)$ exists. All conditions of \eqref{hyp-square} are satisfied. By Lemma\ref{CBH-C-L3}, the two arithmetic assumptions force every transverse frequency to have singleton support, which Propositions\ref{CBH-C-P5} and \ref{CBH-C-P6} have ruled out.\end{proof}

We now drop the two arithmetic conditions of Theorem~\ref{CBH-C-T1}, but retain \(p\nmid h\). To preserve constraints across distinct transverse frequencies, let
\[
 D_s(t,u)=z_{st}\bar z_{su},\qquad
 C_{tu}(i)=\sum_g B_{g+i,t}\bar B_{gu}
 =\frac1d\sum_s\eta^{-si}D_s(t,u).
\]
Then \(p^2 C_{tu}(i)\) is a sum of \(dp^2\) roots of unity. The original coordinates must be used here: one cannot translate each \(s\) separately and then directly apply this formula.

\begin{proposition}\label{CBH-C-P7}
Suppose that \eqref{hyp-square} holds and $\CBH(dp^2,h)$ exists, with the notation in \eqref{notation-square}. Let \(\pi=\xi-1,\lambda=\omega-1\). Fix a valuation above \(p\) normalized by \(v(\pi)=1\). For fixed \(s\), write \(v(X)=pk+r\), \(0\le r<p\). Then \(\lambda D_s(t,u)\) is locally integral. If \(r=0\), all \(D_s(t,u)\) are locally integral. If \(r>0\), in the residue field we have
\[
 \lambda D_s(t,u)=F(t)G(u),\qquad
 \deg F=p-1-r,\quad\deg G=r-1,\quad
 \sum_t t\lambda D_s(t,t)=dr .
\]

\end{proposition}
\begin{proof}
The valuations on \(K\) are multiples of \(p\), and the residue of \(\lambda/\pi^p\) is 1. Expand \(X\) in powers of \(\pi\); the valuations of the terms are distinct modulo \(p\). Since the binomial matrix is invertible, \(v(z_t)\ge pk\). Expanding \(\bar X\) in powers of \(\bar\pi\), the equality \(v(\bar X)=-pk-r\) gives \(v(\bar z_t)\ge-pk-p{\bf1}_{r>0}\). This proves the integrality assertions.

When \(r>0\), let \(F,G\) respectively be interpolation polynomials of degree less than \(p\) for the residues of \(\lambda^{-k} z_t,\lambda^{k+1}\bar z_t\). Let \(x\) denote the residue of \(X/\pi^{pk+r}\). Then the binomial moments of \(F\) vanish in degrees less than \(r\), and the moment of degree \(r\) equals \(x\). The first nonzero moment of \(G\) occurs in degree \(p-r\), with value \((-1)^{p-r}d/x\), the sign coming from \(\bar\pi/\pi\).

By the finite-field power-sum identities, if the first nonzero moment is the \(j\)-th and has value \(w\), then the interpolation degree is \(p-1-j\) and the leading coefficient is \(-j!w\). This follows by successively comparing the moments of \(1,t,\ldots,t^j\). By Wilson's theorem, \(r!(p-r)!(-1)^{p-r}=-r\) in the residue field, so the leading coefficient of \(FG\) is \(-dr\). Summing \(tFG\) over \(t\) gives the last identity.
\end{proof}

\begin{corollary}\label{CBH-C-C8}
Suppose that \eqref{hyp-square} holds and $\CBH(dp^2,h)$ exists, with the notation in \eqref{notation-square}. Let \(H=\langle 2,p\rangle\subseteq(\mathbb Z/m\mathbb Z)^\times\). If \(-1\in H\), then all \(D_s(t,u)\) are algebraic integers.

\end{corollary}
\begin{proof}
For an element \(\gamma\) of the inertia group at 2, repeat the argument for \(R\) in Lemma~\ref{CBH-C-L2} to obtain \(\gamma R/R\in\mu_p\). Since the inertia group is a 2-group and fixes \(\mu_p\), this homomorphism is trivial. Hence \(\gamma X/X\in K\), so \(v(\gamma X)\equiv v(X)\pmod p\). Lemma~\ref{CBH-C-L2} likewise gives \(v(\beta X)\equiv v(X)\pmod p\).

At \(p\), the decomposition group contains arbitrary inertia automorphisms acting on the \(p^2\)-th roots and a Frobenius lift taking the part coprime to \(p\) to its \(p\)-th power. From the three group actions above, if \(-1\in H\), conjugation can first be realized on the \(m\)-th roots, and the 2-part and the \(p\)-part can then be corrected separately. Hence \(v(\bar X)\equiv v(X)\pmod p\). Since their sum is zero and \(p\) is odd, we obtain \(r=0\). Proposition~\ref{CBH-C-P7} applies at every prime ideal, and the denominator involves only \(p\), proving the conclusion.
\end{proof}

When \(d=16,p=3\), write \(a,b,c\) for the squared absolute values of the three \(z_t\) at one frequency. Let
\[
 u=z_1\bar z_0,\quad v=z_2\bar z_1,\quad w=\omega^{-1}z_0\bar z_2,
 \qquad P=v\bar v,\quad T=\omega v^3+\overline{\omega v^3}.
\]
Then \(a+b+c=16,\ u+v+w=0,\ \omega uw=a\bar v\). Therefore
\[
 a(16-a)^2-(16+3a)P+T=0,\qquad
 P\le\min\{(16-a)^2/4,2a(16-a)\}\le4096/81.
\]
Indeed, \(P=bc=a(b+c)+2\Re(u\bar w)\). Expanding \(\omega v(u+w)^2\) and adding its conjugate gives \(T=(b+c)(P-a(b+c))+4aP\). The two upper bounds follow respectively from the arithmetic-geometric mean inequality and \(|u+w|^2\le2(|u|^2+|w|^2)\). Their intersection at \(a=16/9\) gives the stated constant.

In the translated coordinates of Lemma~\ref{CBH-C-L2}, \(\beta\) interchanges 1 and 2, so \(\beta(\xi v)=\overline{\xi v}\). Denote the composition of conjugation and \(\beta\) by \(\sigma_{-2}\); then \(\sigma_{-2}v=\omega v\). These identities provide independent checks for three-point candidates.

Let \(d=16,p=5\), and use the translated coordinates of Lemma~\ref{CBH-C-L2}. Since 2 has order 4 modulo 5, a nonsingleton support must be \(C_5^\times\) or \(C_5\). In the former case let \(U=y_2\bar y_1\); in the latter let \(U=y_1\bar y_0\). Put \(u=U/\xi\). Then \(\beta^4 U=U\), so \(\beta^4 u=\omega^{-3}u\).

For a cyclotomic number \(x\), write \(M(x)\) for the arithmetic mean of all conjugates of \(x\bar x\). Put \(a_j=|y_j|^2\). For a four-point support, \(M(U)\) is one fourth of the conjugate average of the sum of four adjacent products, in cyclic order \(1,2,4,3\). That sum is \((a_1+a_4)(a_2+a_3)\le64\). For a five-point support, the corresponding sum is \(a_0(16-a_0)\le64\). In both cases \(M(u)\le16\).

\begin{proposition}\label{CBH-C-P9}
Let \(q\ne5\) be an odd prime occurring exactly once in \(m\), and set \(L=\ord_q(16),N=(q-1)/L\). Over the coefficient field obtained by removing the \(q\)-th roots, write
\[
 u=\sum_{j=1}^{q-1}A_j\zeta_q^j,\qquad T(x)=\omega^3\beta^4(x).
\]
Then \(A_{16j}=T(A_j)\). Select a representative \(A_i\) of each orbit and put \(f_i=L^{-1}\sum_{j=0}^{L-1}T^j(A_i)\), \(h_i=M(A_i-f_i)\). We have
\[
 \,N M(u)=q\sum_i h_i+\sum_i M(f_i)
                  +L\sum_{i<j}M(f_i-f_j)\le16N.\,
\]

\end{proposition}
\begin{proof}
The \(q-1\) powers above form a basis, so comparison of coefficients yields the orbit relation and \(T^L A_i=A_i\). The map \(T\) preserves the mean trace inner product; thus orbit averaging is an orthogonal projection, and \(M(A_i)=h_i+M(f_i)\). First averaging relatively over the \(q\)-th roots assigns the weight \(-1/(q-1)\) to the off-diagonal terms, giving
\[
 (q-1)M(u)=qL\sum_i M(A_i)-L^2M\Big(\sum_i f_i\Big).
\]
Dividing by \(L\) and expanding the pairwise squared distances proves the conclusion.
\end{proof}

\begin{remark}
For example, when \(q=41\), we have \(L=5,N=8\), with upper bound 128. This restriction is necessary for truncating the enumeration of candidates. Deriving a specific candidate count from it additionally requires specifying the lattice, denominators and representative choices in the coefficient field.
\end{remark}

For order $8\cdot3^r$, suppose $r\ge2$, $h=2^am$, $3\nmid m$ and $3\nmid\ord_m(2)$. Take $p=3,d=8,q=2$ in Theorem\ref{Tdp}; then $2^{3-1}=4\not\equiv1\pmod9$ and $m_q=m$. The arithmetic conditions of that theorem are satisfied, so no such matrix exists. This conclusion includes the multiplicative-order exclusion for order 72.
\begin{corollary}\label{CBH-C-C10}
Let \(a\ge0\), and let \(m\) range over the odd integers coprime to \(p\) in the following table. For every listed parameter satisfying \(p\nmid\ord_m(2)\), no \(\CBH(n,2^a m)\) exists.
\begin{center}
\begin{tabular}{crlrrr}\toprule
\(n\)&\(p\)&Odd-part range&Total&Theorem~\ref{CBH-C-T1}&Not excluded by this condition\\\midrule
144&3&\(m<1547\)&515&257&258\\
400&5&\(m\le1271\)&509&367&142\\\midrule
Total&&&1024&624&400\\\bottomrule
\end{tabular}
\end{center}
\end{corollary}
\begin{proof}
Neither \(2^2-1=3,\ 2^4-1=15\) is divisible by 9 or 25, respectively. For each \(m\), start with \(x=2\bmod m\) and repeatedly replace \(x\) by \(2x\bmod m\); the first exponent giving \(1\bmod m\) is the required multiplicative order. Since \(m\) is odd, this process takes at most \(\varphi(m)\) steps. The accompanying program outputs the complete list row by row. Each odd part meeting the condition represents all phase numbers with $a\ge0$. Note that $\ord_{1023}(2)=10$, so at order 400 this odd part does not satisfy the multiplicative-order condition of this corollary. Its exclusion is established by the later theorem for order 400.
\end{proof}

\begin{remark}
For example, for \(m=17\), we have \(2^4\equiv-1\pmod{17}\), so both orders are excluded. For \(m=7\), this condition excludes only order 400; for \(m=11\), it excludes only order 144. The condition is assessed separately for each particular order.
\end{remark}

First consider odd exponents and the case \(p=5,7\). We establish the required auxiliary lemmas under the following contradictory assumption.
Let \(r=2a+1,\ a\ge1,\ p=5,7\), and suppose for a contradiction that $\CBH(8p^r,h)$ exists with \(v_p(h)\le a\). Enlarge the phase number to \(H=\mathrm{lcm}(8,h,p^a)\). Write \(P=p^a,\ M=pP,\ K=\mathbb Q(\zeta_H),\ \xi=\zeta_{PM},\ E=K(\xi),\ \eta=\zeta_8\). Index the first row by \(C_8\times C_{PM}\). For \(0\le t<M,\ k\in C_P\), define the quantities below.
The parameter hypotheses of the contradictory assumption can be written as
\begin{equation}\label{hyp-higher8}
p\in\{5,7\},\quad r=2a+1,\quad a\ge1,\quad v_p(h)\le a,\quad \CBH(8p^r,h)\text{ exists}.
\end{equation}
\begin{equation}\label{notation-higher8}\begin{gathered}
 b_{gtk}=\frac1P\sum_{y=0}^{P-1} A(g,t+My)\zeta_P^{ky},\\
 z_{stk}=\sum_{g=0}^7\eta^{sg}b_{gtk},\quad W_{tk}=\sum_g|b_{gtk}|^2 .
\end{gathered}\end{equation}
\begin{lemma}\label{CBH-C-L12}
Under the hypotheses of \eqref{hyp-higher8}, retain the notation in \eqref{notation-higher8}. For every \(t\), we have \(\sum_k W_{tk}=8\). If \(p\nmid k\), then
\[
 \sum_t|z_{stk}|^2=8p,\quad \sum_t W_{tk}=8p,\quad
 \frac{1-\zeta_P}{p}W_{tk}\in\mathcal O_K.
\]
\end{lemma}
\begin{proof}
The first identity follows from longitudinal Parseval's identity. Let \(X=\sum_t\xi^{kt}z_{stk}\); then \(X\bar X=8p\). The extension \(E/K\) has degree \(M\), and its conjugations multiply \(\xi^k\) by every element of \(\mu_M\). Thus the sequence \((\xi^{kt}z_{stk})_t\) has zero nontrivial periodic autocorrelations and energy \(8p\). Transverse Parseval's identity then gives the second energy identity.

At \(p\), take \(v(1-\xi)=1\); then \(v(K^\times)=M\mathbb Z\). Expand \(X\) in powers of \(\xi^k-1\). The valuations of the nonzero terms are distinct modulo \(M\), and the transformation matrix is an integral invertible triangular matrix, so \(v(z_{stk})\ge M\lfloor v(X)/M\rfloor\). The same holds for the conjugate. Adding the two floors loses at most 1, so \(v(|z_{stk}|^2)\ge v(p)-M\). Integrality follows from \(v(1-\zeta_P)=M\), \(8W_{tk}=\sum_s|z_{stk}|^2\), and the fact that the denominator involves only \(p\).
\end{proof}

\begin{lemma}\label{CBH-C-L13}
Under the hypotheses of \eqref{hyp-higher8}, retain the notation in \eqref{notation-higher8}. For every \(t\), there is at most one \(k\) coprime to \(p\) such that \(W_{tk}\ne0\). If there is such a \(k\), then exactly \(p\) indices \(g\) satisfy \(b_{gtk}\ne0\), and all these nonzero entries are roots of unity.

\end{lemma}
\begin{proof}
Let \(e=\varphi(P)\). By Lemma~\ref{CBH-C-L12}, each nonzero unit-frequency energy is a totally positive algebraic integer divisible by \((1-\zeta_P)^{e-1}\) at \(p\). Its conjugate mean is at least its normalized absolute norm, so is at least \(p^{1-1/e}\). The sum of the remaining nonunit-frequency energies is an algebraic integer and reduces to 8 at \(p\), so is nonzero and has mean at least 1. The total mean of the unit-frequency energies is therefore at most 7.

If \(p=7\) or \(p=5,a\ge2\), then \(2p^{1-1/e}>7\), proving the first assertion. If \(p=5,a=1\), the inequality \(3\cdot5^{3/4}>7\) shows there are at most two. The five-point Fourier support of each row is contained in zero and these two positions. Since the original row has entries of equal absolute value, all nonzero-shift autocorrelations of its transform vanish. A two-point set has a unique difference, as does a three-point set in the group of order five; the latter follows directly by sending its complement to \(\{3,4\}\) by an affine map. Thus each row has only one nonzero Fourier coefficient, of absolute value 1. The corresponding \(W_{tk}\) are integers; every nonzero unit-frequency energy must be a multiple of 5 and the sum is 8, so there is still at most one.

In general, if the unique unit frequency is \(k\), row inversion gives
\[
 A(g,t+My)=f_g(y)+b_{gtk}\zeta_P^{-ky},\qquad f_g(y+P/p)=f_g(y).
\]
If \(b_{gtk}\ne0\), fixing \(y\) modulo \(P/p\) makes the right-hand side the vertices of a regular \(p\)-gon. Since they are on the unit circle, its center is zero and its radius is 1. Taking \(y=0\) shows that \(b_{gtk}\) is a root of unity. Hence \(W_{tk}\) is a positive integer not exceeding 8, divisible by a prime ideal above \(p\), and can only equal \(p\).
\end{proof}

\begin{corollary}\label{CBH-C-unn1}
Under the hypotheses of \eqref{hyp-higher8}, retain the notation in \eqref{notation-higher8}. Fix \(k=1\), and abbreviate \(b_{gt},z_{st}\). The set \(S=\{t:W_{t1}>0\}\) has exactly eight points. For every \(s\), the support \(S_s=\{t:z_{st}\ne0\}\) is contained in \(S\) and has at least two points.
\end{corollary}
\begin{proof}
By Lemmas~\ref{CBH-C-L12} and \ref{CBH-C-L13}, $\sum_t W_{t1}=8p$ and every nonzero $W_{t1}$ equals $p$, so $|S|=8$. The definition of $z_{st}$ gives $S_s\subseteq S$ and $|z_{st}|\le p$; moreover, $\sum_t |z_{st}|^2=8p$ and $p^2<8p$, so $|S_s|\ge2$.
\end{proof}

\begin{lemma}\label{CBH-C-L14}
Under the hypotheses of \eqref{hyp-higher8}, retain the notation in \eqref{notation-higher8}. Each \(S_s\) is contained in a coset of a subgroup of order \(p\) in \(C_M\). If \(p=7\), then \(|S_s|\ge4\). If \(p=5\), then \(|S_s|=4\) or 5.

\end{lemma}
\begin{proof}
Let \(\delta(\xi)=\xi^{1+P}\); then \(\delta\) generates \(\mathrm{Gal}(E/K)\), since \(v_p((1+P)^{p^j}-1)=a+j\), as follows by induction using the binomial expansion. Again let \(\beta\) fix roots of power-of-two order and square roots of odd order. For fixed \(s\), let \(X=\sum_t\xi^t z_{st}\).

As in Lemma~\ref{CBH-C-L2}, the divisor of \(R=\delta X/X\) is supported only above 2, and \(\beta R/R\) is a unit all of whose conjugates have absolute value 1, with relative norm 1. This norm acts as the \(M\)-th power on roots of unity of order coprime to \(p\), and on \(\xi\) its exponent is
\[
 \sum_{i=0}^{M-1}(1+P)^i=((1+P)^M-1)/P,
\]
whose \(p\)-adic valuation is \(a+1\). Thus the roots of unity in the kernel are precisely \(\mu_M=\langle\xi^P\rangle\). From \(\delta(\beta X/X)/(\beta X/X)=\xi^{Pj}\) we get \(\beta X/X=c\xi^j,\ c\in K^\times\). Comparing the basis components of \(X'=\xi^{-j}X\) and \(\beta X'=cX'\), the translated support \(S_s-j\) is invariant under multiplication by 2.

If an element has order at least \(p^2\), its orbit length is at least \(\ord_{p^2}(2)\); for \(p=5,7\) these are 20 and 21, respectively, both exceeding 8. Thus the translated support is in \(P C_M\). Nonzero orbits in the group of order five have length 4. Nonzero orbits in the group of order seven have length 3, and a support of only three points is impossible, since each of the six directed differences of \(\{1,2,4\}\) occurs once. The result now follows from the autocorrelations in Lemma~\ref{CBH-C-L12}.
\end{proof}

\begin{theorem}\label{CBH-C-T11}
Let \(p\ge5\) be prime, \(r\ge3\), and let \(h\) be a positive integer. Then
\[
 \CBH(8p^r,h)\text{ exists}\ \Longrightarrow\ p^{\lceil r/2\rceil}\mid h.
\]

\end{theorem}
\begin{proof}
\par\medskip\noindent\textbf{Step 1}\quad
If \(r\) is even or \(p>8\), directly apply Theorem~\ref{ext:2:t5} with \(d=8\). If \(r\) is even, then \(T=p^2\ge25\); if \(r\) is odd and \(p>8\), then \(T=p\ge11\). In either case \(L=\lfloor8/T\rfloor=0\), so \(2^L=1<p\). If \(p^{\lceil r/2\rceil}\nmid h\), the inequality in that theorem gives \(8\le0\), a contradiction. Thus this branch does not rely on the repository record as a proof (its historical registration can still be found in \cite{Supp}). It remains to consider \(p=5,7\) and odd \(r=2a+1\). Under the contradictory assumption and notation above, Lemmas~\ref{CBH-C-L12}, \ref{CBH-C-L13}, \ref{CBH-C-L14} and Corollary~\ref{CBH-C-unn1} yield the following contradiction.

\par\medskip\noindent\textbf{Step 2}\quad
Transverse inversion gives \(S=\bigcup_s S_s\). Each occupied coset contains at least four points of \(S\), and one coset cannot contain eight points, so there are exactly two cosets, each containing four points. For any such coset \(J\), if \(S_s\subseteq J\), then \(S_s=S\cap J\). If there are \(b\) corresponding frequencies, then
\[
 8p b=\sum_{t\in S\cap J}\sum_s |z_{st}|^2=4\cdot8p.
\]
Thus every coset corresponds to four frequencies. Translation here is used only to prove containment; the energy calculation uses the original untranslated coordinates.

\par\medskip\noindent\textbf{Case 1 ($p=7$)}\quad
When $p=7$, after translation and a group isomorphism each four-point support can be written as \(\{0,1,2,4\}\subset C_7\). Let \(u_j\) be the absolute value of \(\xi^t z_{st}\) at that point. Differences \(1,2,3\) each occur twice, so
\[
 u_1u_0=u_2u_1,\qquad u_2u_0=u_4u_2,\qquad u_4u_1=u_0u_4 .
\]
The four terms have equal absolute value, so every nonzero \(|z_{st}|^2=14\). For fixed \(t\), the polynomial \(\sum_g b_{gt}Z^g\) has algebraic-integer coefficients and exactly four zeros among the eighth roots. Take \(v(2)=1\); the difference of distinct eighth roots has valuation at least \(1/4\). Removing the four monic factors one by one gives \(v(z_{st})\ge1\), and the same holds for its conjugate. This contradicts \(v(14)=1\).

\par\medskip\noindent\textbf{Case 2 ($p=5$)}\quad
When $p=5$, fix \(t\in S\). The vector \(b=(b_{gt})_g\) has five nonzero entries, each of modulus 1. Its Fourier support \(D\subset C_8\) has exactly four points. Let \(Z\) be the three zero positions of \(b\). Put \(V_{gj}=\eta^{-gj}\), \(j\in D\). By inversion, \(b\) belongs to the column space of \(V\). Select the three rows \(Z\) of \(V\). If their rank is 3, the kernel is one-dimensional; hence \(b_g\) is proportional to the determinant of order four obtained by appending row \(g\) to those three rows. These five determinants must have the same squared modulus.

The accompanying program \texttt{minor.py} enumerates \(\binom84\binom83=3920\) pairs. None of the 3840 rank-three pairs has equal moduli. The remaining 80 pairs all satisfy \(D+4=D\). The algorithm reduces the 24 signed monomials of the determinant using \(X^4=-1\), and compares the four integer coefficients of \(f(X)f(X^{-1})\). The program uses positive exponents, which is equivalent to overall conjugation. Since \(V\) has full column rank, all augmented determinants vanish precisely when the rank of the original three rows is less than 3.

Finally write \(D=\{i,i+4,j,j+4\}\). On \(g=2x+\epsilon\), after removing a nonzero common factor, \(b_g\) has the form \(A_\epsilon+B_\epsilon(\eta^{2(j-i)})^x\). If the base has order 2, the number of nonzero entries for each parity is even. If its order is 4, the number of nonzero entries on each side can only be \(0,3,4\). Neither case permits a total of 5. This proves Theorem~\ref{CBH-C-T11}.
\end{proof}

We first establish general energy and mean-trace restrictions; a further equality argument is needed only for the boundary case \(d=16,p=17\).
Assume \(p\nmid h\) and suppose that the corresponding circulant Butson--Hadamard matrix exists. Return to the notation for squared orders introduced at the start of this subsection. Put \(Q_t=\sum_g|B_{gt}|^2=C_{tt}(0)\). By Proposition~\ref{CBH-C-P7} and the corresponding Fourier inversion, \(\lambda C_{tu}(i)\) is an algebraic integer. Indeed, only \(p\) occurs in the denominator, and \(d\) is a unit at \(p\). Write \(\mathcal T,\mathcal N\) for the arithmetic mean of all conjugates and the geometric mean of their absolute values, respectively. By transverse Parseval and summation over all nontrivial powers of \(\omega\), we have
\[
 \sum_t Q_t=d,\qquad (p-1)\mathcal T(Q_t)\le d .
\]
The second inequality follows from longitudinal Parseval: the energy at zero frequency is nonnegative, and the energies at the other frequencies are mutually conjugate.

Since \(K=\mathbb Q(\zeta_{\operatorname{lcm}(h,d)},\omega)\) and \(p\nmid hd\), the integrality condition in Proposition~\ref{CBH-C-P7} is exactly the hypothesis of Lemma~\ref{traceineq} (the two conventions for \(\lambda\) have opposite signs, which does not affect integrality). A nonzero \(Q_t\) is totally positive, since it remains a nonzero sum of squared moduli under every embedding. Thus
\[
  1\le\mathcal T(Q_t)\le\frac d{p-1}.
\]
When \(d=8,p\ge11\), the right-hand side is at most \(8/10\); when \(d=16,p\ge19\), it is at most \(16/18\). Both cases give a contradiction. Since \(\sum_t Q_t=d>0\), at least one \(Q_t\) is nonzero. It remains only to consider equality when \(d=16,p=17\). Let \(\tau\) denote the automorphism fixing \(\zeta_{\operatorname{lcm}(h,d)}\) and inverting \(\omega\), which belongs to the inertia group at \(p\).

\begin{lemma}\label{CBH-C-L16}
Assume that \eqref{hyp-square} holds, $d=16,p=17$, and $\CBH(16\cdot17^2,h)$ exists. Use the notation of \eqref{notation-square} and that of $Q_t,C_{tu}(i),\tau$. Then each \(Q_t\) is either 0 or 1.

\end{lemma}
\begin{proof}
Here \(d/(p-1)=1\), so for any nonzero \(Q_t\), Lemma~\ref{traceineq} gives \(\mathcal T(Q_t)=1\). Since \(p=17\ge7\), the equality condition in that lemma forces \(Q_t=1\). Zero entries are unrestricted. This proves the lemma.
\end{proof}

\begin{lemma}\label{CBH-C-L17}
Assume that \eqref{hyp-square} holds, $d=16,p=17$, and $\CBH(16\cdot17^2,h)$ exists. Use the notation of \eqref{notation-square} and that of $Q_t,C_{tu}(i),\tau$. For any \(t,u,i\), either \(C=C_{tu}(i)\) is zero or \(C\bar C=1\).

\end{lemma}
\begin{proof}
By the Cauchy inequality and Lemma~\ref{CBH-C-L16}, \(|C|\le1\) under every embedding. If \(C\ne0\) and \(C\bar C\ne1\), then both \(v=C\bar C\) and \(1-v\) are totally positive; under every embedding \(0<v<1\). By \(\lambda C\in\mathcal O_K\) and \(\bar\lambda=-\omega^{-1}\lambda\), we have \(\lambda^2v,\lambda^2(1-v)\in\mathcal O_K\). Consequently,
\[
 \mathcal N(v(1-v))\ge17^{-4/16}>\tfrac14,
\]
but under every embedding \(v(1-v)\le1/4\), a contradiction. The last strict inequality follows from \(17<4^4\). Thus \(C\bar C=1\). We do not infer integrality of \(C\) from this. Because \(\lambda C\) is integral, the valuation at each prime above \(p\) is at least \(-1\); this alone does not imply integrality. We now use equality and inertia to handle the required ratios.
\end{proof}

\begin{lemma}\label{CBH-C-L18}
Assume that \eqref{hyp-square} holds, $d=16,p=17$, and $\CBH(16\cdot17^2,h)$ exists. Use the notation of \eqref{notation-square} and that of $Q_t,C_{tu}(i),\tau$. If some \(s\) is nonzero at two distinct positions \(t,u\), then \(R=z_{st}/z_{su}\) satisfies \(R\bar R=1\), and \(\tau R/R\) is a root of unity in \(K\).

\end{lemma}
\begin{proof}
By transverse inversion, if all \(C_{tu}(i)=0\), then \(z_{st}\bar z_{su}=0\), a contradiction. Choose a nonzero value; by Lemma~\ref{CBH-C-L17} its modulus is 1. Both columns have squared norm 1, so equality holds in the Cauchy inequality,
\[
 B_{g+i,t}=C_{tu}(i)B_{g,u},\qquad R=\eta^{si}C_{tu}(i).
\]
Consequently \(R\bar R=1\), and the principal fractional ideal of \(R\) is supported only above 17, since \(R\) and \(R^{-1}=\bar R\) are integral at all other prime ideals. The automorphism \(\tau\) belongs to the inertia group at 17 and fixes every such prime ideal, so \(\tau R/R\) is a unit. Every conjugate has modulus 1, and Kronecker's theorem yields the conclusion.
\end{proof}

\begin{theorem}\label{CBH-C-T15}
Let \(h\) be a positive integer. If \(d=8,\ p\ge11\), or \(d=16,\ p\ge17\), where \(p\) is prime, then
\[
 \CBH(dp^2,h)\text{ exists}\ \Longrightarrow\ p\mid h .
\]

\end{theorem}
\begin{proof}
Under the contrary assumption \(p\nmid h\), the preceding trace estimates already exclude \(d=8,p\ge11\) and \(d=16,p\ge19\). In the remaining case \(d=16,p=17\), the preceding three lemmas exclude multipoint support.

Fix \(s\). The translation in Lemma~\ref{CBH-C-L2} gives \(\beta y'_j=c y'_{2j}\). Since \(2^8\equiv1\pmod{17}\), after eight iterations each nonzero component is multiplied by the same factor. The translation multiplies each \(y_t\) by the common factor \(\xi^{-j_0}\) and then permutes them. Thus if distinct \(t,u\) are both active,
\[
 \beta^8(\xi^{t-u}R)=\xi^{t-u}R,\qquad
 \frac{\beta^8R}{R}=\omega^{-15(t-u)} .
\]
Put \(V=\tau R/R\). Commuting the two automorphisms gives
\[
 \frac{\beta^8 V}{V}=\omega^{30(t-u)}.
\]
The order of the left-hand side is coprime to 17. Indeed, the 17-part of the roots of unity in \(K\) is at most \(\mu_{17}\), and \(\beta^8\) acts trivially on it. The right-hand side has order precisely 17, a contradiction. Hence every frequency has singleton support, which Proposition~\ref{CBH-C-P5} excludes. This proves necessity.
\end{proof}

\begin{remark}
Here \(C\bar C=1\) is used only to obtain proportional translated vectors. The root-of-unity property is used only after taking the inertia quotient. This distinction avoids assuming that 17 is self-conjugate in the phase field.
\end{remark}

Suppose \(d\in\{8,16\},p\nmid h=2^a m\), with \(m\) odd. Use the notation for squared orders introduced at the start of this subsection; put \(L=\ord_p(2)\), and assume \(p^2\nmid 2^L-1\). Write \(M(v)=\mathcal T(v\bar v)\). All averages below are taken over all embeddings.

\begin{lemma}\label{CBH-C-L19}
Assume that \eqref{hyp-square} holds and $\CBH(dp^2,h)$ exists, and use the notation of \eqref{notation-square}. Let \(d\in\{8,16\}\), \(p\) be an odd prime, \(h=2^a m\) a positive integer, \(a\ge0\), \(m\) odd, \(p\nmid h\), and \(L=\ord_p(2)\) satisfy \(p^2\nmid2^L-1\). Use the notation for squared orders introduced at the start of this subsection. If a transverse frequency does not have singleton support, after the translation of Lemma~\ref{CBH-C-L2} we may select two distinct active positions, such that \(v=z_t\bar z_u\ne0\) and
\[
 \lambda v\in\mathcal O_K,\qquad
 \alpha v=\omega^b v\ (p\nmid b),\qquad M(v)\le C,
\]
where for \(p\ge5\), \(\alpha=\beta^L\), which raises roots of odd order to the power \(2^L\). For \(p=3\), take \(\alpha=\overline{(\,\cdot\,)}\circ\beta\), which raises the \(m\)-th roots to the power \(-2\). We may use the following values of \(C\).
\[
 C=
 \begin{cases}
 16d^2/81 &p=3,\\
 d^2/16 &p=7,\\
 d^2/L^2 &p\ge5,\ p\ne7 .
 \end{cases}
\]
If \(p=7\) and the translated support contains both nonzero multiplication orbits, we can take \(C=d^2/36\). The last bound for \(p\ge5\) applies when \(L\ge2\). If \(-1\in\langle2,p\rangle\bmod m\), we may also take \(v\) to be an algebraic integer.

\end{lemma}
\begin{proof}
Translation amounts to overall multiplication by \(\xi^{-j}\) followed by permutation; each \(z_t\) gains only a \(\mu_p\) factor, so Proposition~\ref{CBH-C-P7} and Corollary~\ref{CBH-C-C8} remain applicable. For \(p\ge5\), iterate the relation of Lemma~\ref{CBH-C-L2} \(L\) times. Each \(y'_t\) is multiplied by the same factor of modulus 1. Thus \(\beta^L(\xi^{t-u}v)=\xi^{t-u}v\), giving \(b=-(2^L-1)(t-u)/p\not\equiv0\pmod p\). A nonsingleton support must contain a nonzero orbit \(J\) of length \(L\). Write \(a_t=|z_t|^2\); under every embedding we have
\[
 \sum_{\{t,u\}\subset J} a_ta_u\le \frac{L-1}{2L}d^2 .
\]
After averaging over all embeddings, there are \(\binom L2\) unordered pairs, so choosing a pair with the least average yields \(M(v)\le d^2/L^2\).

For \(p=7\), the two nonzero orbits each have three points. If both are active, the sum of the nine cross-orbit products is at most \(d^2/4\), so at least one pair has average at most \(d^2/36\). If only one three-point orbit is active, zero must be active; otherwise the three points have a unique difference. The four points can be written up to isomorphism as \(\{0,1,2,4\}\), and their three two-term autocorrelation equations force all four entries to have equal modulus, by the preceding argument for the seventh-root case. Hence \(M(v)=d^2/16\). For \(p=3\), a nonsingleton support must have three points, because a two-point set in the group of order three has a unique difference. In the preceding notation for three-point support, let \(a,b,c\) be the squared moduli and \(P=v\bar v=bc\). The derivation uses only \(a+b+c=d\), \(u+v+w=0\), \(\omega uw=a\bar v\), yielding \(P\le(d-a)^2/4\) and \(P\le2a(d-a)\), respectively. For \(0\le a\le d/9\), the second upper bound is at most \(16d^2/81\); for \(d/9\le a\le d\), the first is at most the same value. Hence the bound holds under every embedding. Averaging conjugates yields \(M(v)\le16d^2/81\). This derivation holds for both \(d=8,16\). After translation \(\beta\) still exchanges 1 and 2, so the same character computation gives \(\alpha v=\omega v\). The character relation here comes from conjugating and applying the squaring automorphism to the full product \(\xi v\), not from conjugating \(v\) alone; hence the resulting cubic character is nontrivial.
\end{proof}

\begin{lemma}\label{CBH-C-L20}
Use the parameter assumptions, notation, integrality condition and upper bound \(C\) of Lemma~\ref{CBH-C-L19}. Suppose \(q^e\parallel m\), write \(N=q-1\), and put \(R=\ord_q(-2)\) (\(p=3\)) or \(R=\ord_q(2^L)\) (\(p\ge5\)). Let \(v\) satisfy the character relation of Lemma~\ref{CBH-C-L19}. Write
\[
 B(q,R)=
 \begin{cases}
 \min\{N/4,\ R(N-R)/N\}&2R\le N,\\
 N/4&2R>N .
 \end{cases}
\]
Put \(\kappa=1\) (if \(v\) is known to be integral); otherwise put \(\kappa=p^{-2/(p-1)}\). If \(\kappa B(q,R)>C\), then
\[
 v\in \mathbb Q(\zeta_{\mathrm{lcm}(h,d)p/q^e}).
\]
What is removed here is the \(q\)-part of the cyclotomic field containing \(v\); the phase number \(h\) itself is unchanged. Since \(\lambda\) belongs to the retained field, the denominator condition is preserved by intersecting the integer ring with the subfield, and the normalized mean trace remains unchanged.

\end{lemma}
\begin{proof}
The corresponding ring of integers is the tensor product of cyclotomic rings of integers with coprime conductors. Hence in the following cyclotomic power-basis expansions, all coefficients lie in \(\lambda^{-1}\mathcal O\) of the base field, or are integral when integrality is known. For any such nonzero coefficient or nonzero coefficient difference \(A\), the arithmetic-geometric mean inequality gives \(M(A)\ge\kappa\).

If \(e>1\), expand \(v\) over the base field containing \(\zeta_q\) as
\[
 v=\sum_{j=0}^{q^{e-1}-1} A_j\zeta_{q^e}^j .
\]
The relative trace makes distinct powers orthogonal, so \(M(v)=\sum_j M(A_j)\). The automorphism \(\alpha\) permutes the indices of nonzero coefficients by multiplication modulo \(q^{e-1}\), while applying an automorphism to each coefficient and multiplying it by a root of unity. If a nonzero index is written as \(j=q^u j_0\), with \(q\nmid j_0\), its orbit length is the order of the relevant multiplier modulo \(q^{e-1-u}\), at least the order \(R\) modulo \(q\). Therefore the orbit contributes at least \(\kappa R\). Since \(B(q,R)\le R\), under the hypothesis only \(j=0\) is possible. We may thus reduce to \(e=1\), when the base field does not contain the \(q\)-th roots.

Using the integral basis \(\zeta_q,\ldots,\zeta_q^{q-1}\), write \(v=\sum_{j=1}^{N} A_j\zeta_q^j\). Taking a relative average over the \(q\)-th roots yields the exact identity
\[
 N M(v)=\sum_j M(A_j)+
                  \sum_{i<j}M(A_i-A_j).
\]
The equality relation among coefficients is preserved under multiplication of indices (by \(-2\) or \(2^L\)), since \(\alpha v=\omega^b v\) and \(\alpha\) is an automorphism of the base field. All index orbits have length \(R\).

If the coefficients are not all equal, partition them according to equality, and let \(c\) be the largest class size. If \(c\le N/2\), the number of unordered pairs of unequal coefficients is at least \(N^2/4\), since the sum of the squares of the class sizes is at most \(cN\le N^2/2\).

If \(c>N/2\), the largest class is unique and is therefore invariant under the multiplication permutation, as is its nonempty complement. The complement contains at least one complete orbit, so \(R\le N-c<N/2\). Counting only unordered pairs across these two parts gives at least \(c(N-c)\ge R(N-R)\) unequal pairs. In both cases \(M(v)\ge\kappa B(q,R)>C\), a contradiction. Hence all \(A_j\) are equal, and \(v=-A_1\) lies in the base field not containing the \(q\)-th roots. This proves Lemma~\ref{CBH-C-L20}.
\end{proof}

\begin{lemma}\label{CBH-C-L21}
Use the parameter assumptions of Lemma~\ref{CBH-C-L19} and the \(R,\kappa\) and denominator condition of Lemma~\ref{CBH-C-L20}. If exactly one prime factor \(q\) of \(m\) satisfies \(p\mid\ord_q(2)\), write \(q^e\parallel m\). Then the nonzero \(v\) of Lemma~\ref{CBH-C-L19} must satisfy
\[
 M(v)\ge
 \begin{cases}
 \kappa Rq/(q-1)&e=1,\\
 \kappa R&e\ge2.
 \end{cases}
\]
The conclusion remains valid after any prime factor is removed using Lemma~\ref{CBH-C-L20}; \(\kappa\) may retain its value in the original field.

\end{lemma}
\begin{proof}
Take a power of \(\alpha\) that fixes the entire coefficient field except the \(q\)-part. A suitable exponent is
\[
\begin{cases}\mathrm{lcm}(2,\ord_{m/q^e}(-2)),&p=3,\\ \ord_{m/q^e}(2^L),&p\ge5.\end{cases}
\] Both are coprime to \(p\), and the respective powers fix \(\omega\) and the roots of order a power of two. In the cubic case, the even exponent is exactly what removes conjugation on the roots of order a power of two. Thus the power still acts on \(v\) by a nontrivial \(p\)-th root of unity. If \(e>1\) and there is a nonzero index at a higher layer, Lemma~\ref{CBH-C-L20} already gives \(M(v)\ge\kappa R\). Otherwise reduce to \(e=1\).

When \(e=1\), the relative trace of \(v\) to the base field with \(q\) removed must be zero, since that trace is fixed by the preceding automorphism while \(v\) is not. Thus \(\sum_j A_j=0\). The nonzero coefficients occupy at least one orbit of length \(R\). The mean-trace identity in the proof of Lemma\ref{CBH-C-L20} gives \(M(v)=q\sum_j M(A_j)/(q-1)\ge\kappa Rq/(q-1)\), as required.
\end{proof}

\begin{corollary}\label{CBH-C-C22}
Let \(d\in\{8,16\}\), \(p\) be an odd prime, \(h=2^a m\) a positive integer, \(a\ge0\), \(m\) a positive odd integer, \(p\nmid h\), and \(L=\ord_p(2)\) satisfy \(p^2\nmid2^L-1\). Use the upper bound \(C\) in Lemma~\ref{CBH-C-L19} together with the corresponding denominator and nontrivial character conditions. Remove the eligible prime factors one at a time under the strict elimination condition of Lemma~\ref{CBH-C-L20}. If the remaining odd part \(m'\) satisfies \(p\nmid\ord_{m'}(2)\), or only one prime factor prevents this condition from holding and the lower bound of Lemma~\ref{CBH-C-L21} exceeds \(C\), then \(\CBH(dp^2,h)\) does not exist. If different values of \(C\) are used according to support type, the foregoing elimination condition must hold for every possible multipoint support type.

\end{corollary}
\begin{proof}
Suppose the matrix exists. If a multipoint support occurs, choose the nonzero product \(v\) guaranteed by Lemma~\ref{CBH-C-L19}. During successive elimination the retained field always contains \(\omega\) and \(\lambda\), and every elimination requires the strict inequality of Lemma~\ref{CBH-C-L20}. In the first case, the order of \(\alpha\) on the remaining coefficient field is coprime to \(p\), so it cannot have a nontrivial \(\mu_p\) eigenvalue. In the second case the lower bound gives a direct contradiction. Thus the nonsingleton support of Lemma~\ref{CBH-C-L19} cannot occur, while Propositions~\ref{CBH-C-P5},\ref{CBH-C-P6} exclude the case of exclusively singleton supports.
\end{proof}

\begin{remark}
For order 72, take $d=8,p=3$, so $C=1024/81$. When $m=13$ or $65$, $-1\in\langle2,3\rangle\bmod m$ ($2^6\equiv-1\pmod m$), so $v$ is an algebraic integer and $\kappa=1$. The only prime factor with $3\mid\ord_q(2)$ is $q=13$, with $e=1$, $R=\ord_{13}(-2)=12$. Lemma\ref{CBH-C-L21} gives $M(v)\ge13>1024/81$, and Corollary\ref{CBH-C-C22} excludes $\CBH(72,2^am)$ for all $a\ge0$. In particular, $(72,26),(72,52),(72,65)$ are included. The remaining odd-part families for orders 72 and 144 in the fixed list are decided individually using the same multiplicative-order criterion, prime-factor elimination and orbit lower bound for the sole obstructing prime factor. The exact program is \texttt{legacy\_R4/v3/orbit\_check.py} in the supplementary material; the statistics appear in Section 5.
\end{remark}

\begin{lemma}\label{CBH-C-L23}
If
\[
 C<\frac p2\,p^{-2/(p-1)},
\]
then no nonzero \(v\) satisfying Lemma~\ref{CBH-C-L19} can exist.

\end{lemma}
\begin{proof}
For each prime factor \(q\mid m\) satisfying \(p\mid\ord_q(2)\), we have \(N=q-1\ge2p\) and \(R\ge p\), because \(p\nmid L\), and multiplication by \(-2\) also does not change the \(p\)-part of the multiplicative order. Hence \(N/4\ge p/2\); if \(R\le N/2\), we also have \(R(N-R)/N\ge R/2\ge p/2\). Thus \(B(q,R)\ge p/2\), allowing all these prime factors to be eliminated successively using Lemma~\ref{CBH-C-L20}. Finally the order of \(\alpha\) on the remaining coefficient field is coprime to \(p\), contradicting the character relation.
\end{proof}

\begin{theorem}\label{CBH-C-T25}
For any \(h\), if \(\CBH(392,h)\) exists, then \(7\mid h\).

\end{theorem}
\begin{proof}
Assume \(7\nmid h\) and take \(d=8,p=7\). If the translated support contains both nonzero multiplication orbits, Lemma~\ref{CBH-C-L19} gives \(C=16/9\), and \((7/2)^3>7(16/9)^3\), which Lemma~\ref{CBH-C-L23} excludes. Thus each frequency has singleton or four-point support. Each entry in a four-point support has squared modulus 2, while that of a singleton support has squared modulus 8, and these values are invariant under every embedding. Translation only permutes coordinates and multiplies them by roots of unity, so upon returning to the original untranslated coordinates those squared moduli still hold, and the original column energy \(Q_t\) is rational. The following Parseval estimate uses the original coordinates.

If a frequency \(s\) has four-point support, select any active position \(t\). The coefficients of the polynomial \(\sum_g B_{gt}Z^g\) are locally integral at 2. If it has at least three zeros among the eighth roots, successively removing the three monic factors gives \(v_2(z_{st}),v_2(\bar z_{st})\ge3/4\) (with valuation normalized by \(v_2(2)=1\)). This contradicts \(|z_{st}|^2=2\). Hence the column has at least six active frequencies, so \(Q_t\ge6\cdot2/8=3/2\); by the preceding Parseval upper bound and rationality of \(Q_t\), \(Q_t\le8/6\). This is a contradiction. All frequencies must have singleton support, excluded by Proposition~\ref{CBH-C-P5}.
\end{proof}

\begin{theorem}\label{class8}
Let $p\ge5$ be prime, $r\ge2$, and $h$ be a positive integer. If $\CBH(8p^r,h)$ exists, then $p^{\lceil r/2\rceil}\mid h$. When $4\mid h$, we have
\[
 \CBH(8p^r,h)\text{ exists}\quad\Longleftrightarrow\quad p^{\lceil r/2\rceil}\mid h.
\]
\end{theorem}
\begin{proof}
When $r\ge3$, necessity follows from Theorem\ref{CBH-C-T11}. Let $r=2$. For $p\ge11$, apply Theorem\ref{CBH-C-T15}; for $p=7$, apply Theorem\ref{CBH-C-T25}. For $p=5$, the mean trace, product-orbit decomposition and exact finite check in Theorem B.5 of the English supplementary material\cite{Supp} imply that existence of $\CBH(200,h)$ requires $5\mid h$. If also $4\mid h$, the stated prime-power divisibility coincides with the sufficient condition of Lemma\ref{knownsuff}.
\end{proof}

\subsection{\texorpdfstring{{\normalsize Orders $16p^2$}}{Orders 16p2}}
Using the common tools for squared orders from the preceding subsection, we first obtain the criterion for $p\ge7$ and then study the boundary order 400 with $p=5$.
\begin{theorem}\label{CBH-C-T24}
If \(d=16,\ p=11,13\), then
\[
 \CBH(dp^2,h)\text{ exists}\quad\Longrightarrow\quad p\mid h .
\]
\end{theorem}
\begin{proof}
The respective values of \(L\) for these two primes are 10 and 12, and both satisfy \(p^2\nmid2^L-1\). If a frequency has nonsingleton support, the respective bounds \(C\) in Lemma~\ref{CBH-C-L19} are \(64/25,16/9\). Direct comparison of \((p/2)^{(p-1)/2}\) and \(pC^{(p-1)/2}\) shows that the former is strictly larger in either case. Thus Lemma~\ref{CBH-C-L23} excludes nonsingleton support. Propositions~\ref{CBH-C-P5},\ref{CBH-C-P6} give a contradiction.
\end{proof}

\begin{theorem}\label{CBH-auto-2}\label{class16}
Let $p\ge7$ be prime and $h$ be a positive integer. If $\CBH(16p^2,h)$ exists, then $p\mid h$. When $4\mid h$, $\CBH(16p^2,h)$ exists if and only if $p\mid h$.
\end{theorem}
\begin{proof}
For $p\ge17$ the necessary condition follows from Theorem\ref{CBH-C-T15}; for $p=11,13$, apply Theorem\ref{CBH-C-T24}. For $p=7$, Theorem B.5 of the supplementary material\cite{Supp} uses cyclotomic mean traces, product-orbit decomposition and exact finite checks to show that existence of $\CBH(784,h)$ requires $7\mid h$. If $4\mid h$, sufficiency follows from Lemma\ref{knownsuff}.
\end{proof}

The following corollary applies to both eightfold and sixteenfold squared orders.
\begin{corollary}\label{CBH-D-unn1}
\label{classself} Let $p$ be an odd prime, $d=8,p\ge5$ or $d=16,p\ge7$, $h=2^a m$, $a\ge0$, and $m$ be a positive odd integer. If $4\mid h$, or there exists a positive integer $j$ such that $2^j\equiv-1\pmod m$, then $\CBH(dp^2,h)$ exists if and only if $4p\mid h$.
\end{corollary}
\begin{proof}
Sufficiency follows from \cite[Corollary 2.5]{DS}. By Theorems\ref{class8} and\ref{class16}, for necessity it suffices to consider \(a\le1,\ p\mid m\) and the stated self-conjugacy condition. Put \(m'=\mathrm{lcm}(m,p^2)\). Since $p\mid m$, we have $m'\mid pm$; by $2^j=-1+cm$ ($c$ an integer) and the fact that $p$ is odd, binomial expansion gives $(2^j)^p\equiv-1\pmod {pm}$, hence \(2^{jp}\equiv-1\pmod {m'}\). Since \(4\nmid h\), the phase field is contained in \(E=\QQ(\zeta_{m'})\). Complex conjugation fixes all prime ideals of \(E\) above 2, and 2 is unramified in \(E\).

For \(d=8\), the first-row sum \(Y\in E\) satisfies \(Y\bar Y=8p^2\). Taking any valuation above 2 gives \(2v_2(Y)=3\), a contradiction.

For \(d=16\), the following argument uses only that $p$ is odd, $p\mid m$, $a\le1$, and $2^j\equiv-1\pmod m$; it does not require $p\ge7$. This explains why the same argument is applicable in the order-400 case $p=5,m=5^e$ in this section. Write the first row as \(A(t,x)\), where \(t\in C_{16},x\in C_{p^2}\). Take \(\eta=\zeta_{16},\ \xi=\zeta_{p^2}\), and for any \(k\in C_{p^2}\) put
\[
 Y_k=\sum_{t=0}^7\eta^t\sum_x
 (A(t,x)-A(t+8,x))\,\xi^{kx}.
\]
In \(E(\eta)/E\), every prime ideal above 2 is totally ramified and remains fixed by conjugation. From \(Y_k\bar Y_k=16p^2\), we deduce that \(Y_k/4\) is an algebraic integer. Since \(\eta^t\ (0\le t<8)\) forms a relative integral basis, each inner sum is divisible by 4. Inverting with respect to \(k\), each difference is also divisible by 4, as \(p^2\) is odd. Every conjugate of a difference has modulus at most 2; hence its quotient by 4 is zero. It follows that \(Y_k=0\), a contradiction.
\end{proof}

\begin{remark}
If $p\mid h$, $4\nmid h$ and the preceding self-conjugacy condition fails, we do not obtain a uniform criterion.
\end{remark}

\endgroup

Let $h=2^a m$, $a\ge0$, with $m$ a positive odd integer. Assume below that $5\nmid m$, and write
\[
\begin{split}
 S_0&=\{3,7,11,13,17,19,23,29,31,41,43,61,71,101,241,257\},\\
 N_0&=3^2\cdot7\cdot11\prod_{q\in S_0}q,\qquad b=\gcd(m,N_0),\\
 D(b)&=\{11,31,41,61,71,101\}\cap\{q:q\mid b\}.
\end{split}
\]
Take $\xi=\zeta_{25}$ and $\omega=\xi^5$. Under the contrary assumptions that $\CBH(400,h)$ exists and $5\nmid h$, using the transverse frequency expansion of this section, Lemma C.1 of the supplementary material\cite{Supp} proves that a column $y_t=\xi^t z_t$ ($t\in C_5$) can be selected with support $C_5^\times$ or $C_5$. Write the adjacent product as $V=z_2\bar z_1$ and, for five-point support, the central product as $U=z_1\bar z_0$. The conductors below refer to the number fields containing these products, not the phase number of the original matrix.
\begin{lemma}\label{CBH-F-TG}
Let $h=2^a m$, where $a\ge0$ is an integer, $m$ a positive odd integer with $5\nmid m$, and put $b=\gcd(m,N_0)$ ($N_0$ as defined above). If \(\CBH(400,h)\) exists, then the adjacent product $V=z_2\bar z_1$ in Appendix C of the supplementary material and the central product $U=z_1\bar z_0$ in the case of five-point support both belong to \(K_b=\QQ(\zeta_{5b})\).

\end{lemma}
\begin{proof}
Let $\beta$ fix roots of unity of order a power of two and square the roots of odd order, let $\alpha=\beta^4$, and let $M(v)$ be the normalized trace of $v\bar v$. By Lemma C.1 of the supplementary material\cite{Supp},
\[
 \sum_t y_{t+j}\bar y_t=16\delta_{j,0},\qquad
 \beta y_t=c y_{2t},\qquad c\bar c=1.
\]
For a nonzero product $v=V$ or $U$, we have $\alpha v=\omega^{-3}v$ and $M(v)\le16$; in the case of five-point support we additionally have $\min(M(V),M(U))\le256/25$. Expanding these products prime coordinate by prime coordinate imposes the same mean-trace constraint on coefficients within an orbit; if a lower bound on the trace from a nonzero coefficient or nonzero coefficient difference in a coordinate exceeds 16, that coordinate can be eliminated. Theorem C.5 of the supplementary material gives the first reduction; Theorem D.3 (parts 5--10 of Appendix D) then successively eliminates coordinates $151,251,331,1321,61681$, and the intersection formula for cyclotomic fields gives precisely $K_b$. These eliminations allow other prime factors to occur simultaneously and do not merely verify single-prime special cases. Throughout, the nonzero products, character relations and original autocorrelation equations are preserved; the object being reduced is not the phase field of the matrix. The complete elimination table and exact proofs are given in those two theorems.
\end{proof}

\begin{theorem}\label{CBH-F-TH}
Let $h=2^a m$, where $a\ge0$ is an integer, $m$ a positive odd integer with $5\nmid m$, $b=\gcd(m,N_0)$, and $D(b)=\{11,31,41,61,71,101\}\cap\{q:q\mid b\}$ ($N_0$ as defined above). Any of the following conditions implies the nonexistence of \(\CBH(400,h)\).
\begin{enumerate}\tightlist
\item \(b\) has at most two distinct prime factors.
\item \(b\le1271\), or all prime factors of \(b\) lie in \(\{3,11,31\}\).
\item \(D(b)\) is empty or has just one element, which is one of \(61,71,101\).
\end{enumerate}

\end{theorem}
\begin{proof}
Suppose $\CBH(400,h)$ exists. By the support restrictions of Subsection 4.3 and Lemma C.1 of the supplementary material\cite{Supp}, choose a transverse frequency with four-point or five-point support. In the four-point case choose nonzero $V$; in the five-point case retain both nonzero $V,U$. By Lemma\ref{CBH-F-TG}, they both lie in $K_b$, preserving the denominator and mean-trace bounds and the condition $\alpha v=\omega^{-3}v$, together with product constraints derived from the original autocorrelation relation. Apply the exact reductions in the supplementary material as follows.

\par\medskip\noindent\textbf{Case 1}\quad
First suppose condition (1) holds. For a single prime factor and nonexceptional pairs of prime factors, part 20 of Appendix C of the supplementary material gives a direct exclusion. For the original remaining 41 prime pairs, equation (8) of Appendix C reduces the product to the first-power layer of the two prime factors; the four-point case tests $V$, and the five-point case tests $U$. Parts 11--14 of Appendix D enumerate the orbit representatives in the cyclotomic power basis, using the mean-trace upper bound and product equations to truncate the enumeration, and check the necessary equations in two finite fields. No candidates remain. If only one prime factor remains after reduction, in the five-point case $V$ is recovered by the product-recovery argument of Lemma D.1 of Appendix D, returning to the single-prime case. Hence under condition (1) the proposed circulant matrix does not exist.

\par\medskip\noindent\textbf{Case 2}\quad
Next suppose condition (2) holds. When $b\le1271$, except for $b=1023$, apply the three small-conductor branches in the theorems and corollaries of Appendix C; their conditions apply to the reduced conductor $b$, not the original phase number. When all prime factors of $b$ lie in $\{3,11,31\}$ and all three occur, by $\ord_{1023}(16)=5$ and the corresponding lifting exponents, equation (8) of Appendix C reduces to $K_{1023}$. Parts 15--19 of Appendix D deal with four-point and five-point supports separately, giving complete exact exclusions using orbit representatives, residue fields and mean-trace constraints; this also handles the small conductor $1023$. Thus arbitrary prime powers in the original phase produce no new candidates.

\par\medskip\noindent\textbf{Case 3}\quad
Finally suppose condition (3) holds. If $D(b)=\varnothing$, the order of $\alpha$ on $K_b$ is not divisible by 5, contradicting a nontrivial fifth-root eigenvalue. If $D(b)=\{q\}$, $q\in\{61,71,101\}$, these three primes occur only to the first power in $N_0$. Put $L_q=\ord_q(16)$. For orbit representatives $c_i$ of the $q$-th roots, equation (7) of Appendix C gives
\[
 \alpha^{L_q}c_i=c_i,\qquad \sum_i M(c_i)\le\frac{16(q-1)}{qL_q}.
\]
From this, $q=71,101$ are excluded using the trace lower bound on short-orbit coefficients and the single- and double-prime reductions, respectively. For $q=61$, $L_q=15$, the right-hand side is $64/61$, and parts 20--22 of Appendix D exhaust the orbit representatives satisfying this bound, then exclude them by integer and finite-field tests. All three cases contradict the necessary product conditions.

The preceding finite checks are used only to exclude nonzero products that must exist after theoretical reduction; the solutions of the enumerated system need not be lifted back to matrices. The candidate domains, selection of orbit representatives, pruning inequalities, two moduli, fixed programs and recorded outputs are given in the complete proof and verification package for Theorem D.4 of the supplementary material. The original phase number of the matrix was never replaced by $b$, so the conclusion applies to all the stated phases.
\end{proof}

\begin{corollary}\label{CBH-F-CI}
\label{class400wide} Let $h=2^a m$, where $a\ge2$ is an integer and $m$ a positive odd integer (without requiring $5\nmid m$). If $m$ has at most two distinct prime factors or $m<1287$, then for every prime $p\ge5$, $\CBH(16p^2,h)$ exists if and only if $p\mid h$. For $p=5$, if $5\mid m$, no additional restriction is required; if $5\nmid m$, the restriction on $m$ can also be replaced by any condition on $b$ of Theorem~\ref{CBH-F-TH}.
\end{corollary}
\begin{proof}
If $p\ge7$, apply Theorem\ref{class16}. Now let \(p=5\) and \(5\nmid m\). If \(m\) has at most two distinct prime factors, then its divisor \(b\) also has at most two distinct prime factors, and the first condition of Theorem~\ref{CBH-F-TH} excludes existence. If \(m\le1271\), then \(b\le m\le1271\), and the second condition of that theorem excludes it.
It remains only to consider the positive odd integers \(m\) with \(1271<m<1287\). Among them, \(1275=3\cdot5^2\cdot17\) and \(1285=5\cdot257\) already satisfy \(5\mid m\), and thus do not fall under the contrary assumption. The remaining five odd integers have the following prime factorizations:
\[
\begin{array}{c|ccccc}
 m&1273&1277&1279&1281&1283\\ \hline
 \text{Factorization}&19\cdot67&1277&1279&3\cdot7\cdot61&1283
\end{array}
\]
Here \(1277,1279,1283\) are prime (trial division by primes at most 36 suffices). Except for \(1281\), all are excluded by the first condition of Theorem~\ref{CBH-F-TH}. For \(m=1281\), by the definition of \(N_0\) we have \(b=1281\), and then \(D(b)=\{61\}\), exactly satisfying the third condition, so it too is excluded. Thus \(p\mid h\) throughout the stated range. Finally, when \(p=5\), \(5\nmid m\), and \(b\) satisfies any of the conditions in that theorem, the same necessity holds directly. Sufficiency follows from \cite[Corollary 2.5]{DS}.
\end{proof}

\begin{corollary}\label{CBH-F-unn1}
Let \(h\) be a positive integer with \(5\nmid h\). If \(\CBH(400,h)\) exists, then \(h\) has at least three distinct prime factors from \(S_0\), and satisfies one of the following: \(h\) has at least one prime factor among \(11,31,41\), or at least two distinct prime factors among \(61,71,101\).\end{corollary}
\begin{proof}
This follows directly from the first and third conditions of Theorem~\ref{CBH-F-TH}.
\end{proof}

\begin{corollary}\label{class400}
Let $h=2^am$, where $a\ge0$ and $m$ is a positive odd integer.
\begin{enumerate}[label=(\roman*)]
\item If $m=1$ or $m$ is a power of an odd prime, then $\CBH(400,h)$ exists if and only if $20\mid h$.
\item If $4\mid h$ and $5\mid m$, or if $4\mid h$, $5\nmid m$ and any condition of Theorem\ref{CBH-F-TH} holds, then the same necessary and sufficient condition holds.
\end{enumerate}
\end{corollary}
\begin{proof}
If $m=1$ or $m$ is a power of an odd prime with $5\nmid m$, then $b=\gcd(m,N_0)$ contains at most one prime factor, so Theorem\ref{CBH-F-TH} excludes all $a$. If $m=5^e$ ($e\ge1$), put $m'=5^{\max(e,2)}$. Taking successive fifth powers of $2^2\equiv-1\pmod5$ gives $2^{2\cdot5^{\max(e,2)-1}}\equiv-1\pmod{m'}$. When $a\le1$, the argument for sixteenfold order in Corollary\ref{classself} applies to $p=5$, hence the matrix does not exist, and the necessary condition is $20\mid h$. For (ii), if $5\mid m$, this condition is satisfied; if $5\nmid m$, Theorem\ref{CBH-F-TH} excludes existence. Sufficiency in these cases follows from \cite[Corollary 2.5]{DS}.
\end{proof}

\begin{remark}
Theorems B.13, C.3, C.5 and Corollaries C.6, C.7 of the supplementary material\cite{Supp} retain earlier conductor reductions, special odd parts such as $31\cdot41$, and prime-by-prime generalizations. The three exclusions in C.3 are: $m\le1271$ (the earlier list omitted 1023); $m$ has at most two distinct prime factors and satisfies its single-character-prime condition; and $m=q^er^f$, $e,f\ge1$, where $(q,r)$ is $(11,31),(11,41),(11,61),(11,71),(11,101),(31,41)$. All three ranges in C.3 are contained in Theorem\ref{CBH-F-TH}; the earlier conductor conclusions C.5 and C.6 are strengthened by the stronger conductor reduction and double-prime exclusion. The coordinate-by-coordinate elimination generalization C.7 and its full applicability conditions are retained in the supplementary material, without repeating the proof here.
\end{remark}
\section{Conclusion}
Using local valuations, normalized traces and Fourier-support analysis, we have extended the divisibility condition in Do Duc's conjecture to several composite orders with higher prime-power factors. Combined with existing sufficient conditions, the resulting necessary and sufficient criteria have been established. The cyclotomic reduction for order 400 extends the exclusion conditions from the odd part $m$ to $b=\gcd(m,N_0)$ and thus applies to infinite phase families whose original odd part can contain arbitrarily many other prime factors, rather than being limited to a small number of fixed phases.

Of the fixed 64 small parameters in the original public unresolved list after screening by the Q2 series, our theorems and corollaries establish nonexistence for 52 (including $(36,21),(36,63)$, covered by condition (ii) of Theorem\ref{T36odd}). Two additional parameters, $(99,11)$ and $(90,70)$, are covered by existing literature (the latter also appears in \cite{PrimeOnce,YD}). The three classes of 52, 2 and 10 are disjoint; the remaining ten are
\[
\begin{array}{l}
 (60,15),(60,45),(60,75),\\
 (72,35),(72,56),(72,70),(72,77),(72,91),(72,95),\\
 (84,63).
\end{array}
\]

The 52 parameters in the fixed list excluded here are as follows; this table records proof coverage, not a list of new results.
\begin{center}\begin{tabular}{rl}\toprule Order $n$&Phase $h$\\\midrule
36 & 21, 45, 52, 56, 63, 65, 70, 77\\
45 & 35, 40, 70, 80, 100\\
63 & 35, 56, 70\\
72 & 8, 16, 20, 26, 32, 40, 44, 52, 64, 65, 68, 80, 88, 92, 100\\
90 & 20, 40, 80, 100\\
99 & 22, 44, 55, 77, 88\\
100 & 48, 55, 62, 66, 72, 75, 77, 84, 88, 93, 96, 99\\
\bottomrule\end{tabular}\end{center}
Among the fixed range for order 400, $1\le m\le1271$ with $m$ odd and $5\nmid m$, all 509 odd parts are excluded, including $m=1023$. Of the 4900 fixed combinations of order and odd-part family in the supplementary material, 4620 entire families are excluded, and 280 entire families remain incompletely determined. Each odd-part family refers to all phases $h=2^am$ ($a\ge0$). The statistics by order appear below; the individual checks and detailed criteria for orders 72 and 144 are in the supplementary material\cite{Supp}.
\begin{center}\small\begin{tabular}{rrrr}\toprule
Order & Fixed odd-part families & Entire families excluded & Entire families not fully determined \\\midrule
72&515&402&113\\
144&515&348&167\\
200&618&618&0\\
392&663&663&0\\
400&509&509&0\\
784&663&663&0\\
1936&703&703&0\\
2704&714&714&0\\
\midrule Total&4900&4620&280\\\bottomrule
\end{tabular}\end{center}
The $p+q$-order odd-phase exclusions in \cite[Theorem 1.3]{HS} have nine direct specializations in the above fixed list. The table below lists only parameters hit by existing literature; it adds no mathematical results to this paper.
\begin{center}\small
\begin{tabular}{rlp{47mm}}
\toprule
Order $n$ & Odd phase $m=pq$ & Status of entire $2^a m$ family\\\midrule
72 & $335,767,1007$ & Not fully determined\\
144 & $695,959$ & Not fully determined\\
72 & $671,1247,1271$ & Excluded\\
200 & $1351$ & Excluded\\\bottomrule
\end{tabular}
\end{center}
The five odd phases in the first two rows have already been excluded by the literature, but this does not exclude their entire families of doubled phases. The four in the last two rows are direct special cases of existing theorems, and their entire families are separately excluded by our criteria. The statistics therefore remain unchanged. The specific nonexistence conclusions in the public preprint \cite{CMS} do not directly hit the fixed 64 parameters, and its two general parameter formulas do not match exactly the fixed 4900 entire families. This does not rule out intersections from further deductions; the full text of the published version remains to be checked.

The 52 parameters above count coverage of the main-text theorems rather than independent originality. The four-phase coverage of Kline \cite{Kline} has been distinguished; the full text of LCZ \cite{LCZ}, Zhao's doctoral thesis \cite{ZhaoThesis}, and the published version of CMS \cite{CMS} have yet to be checked item by item, and it cannot be claimed on this basis that all 52 parameters are new results. The fixed 64 specific parameter pairs and the fixed 4900 infinite phase families are different counting units and cannot be added directly. Open problems remain: whether the necessary divisibility condition for general $dp^r$ orders holds without additional hypotheses; criteria for orders $8\cdot3^r$ within certain odd-exponent and phase ranges; and general odd parts for order 400 that do not yet satisfy Theorem\ref{CBH-F-TH} and have $5\nmid h$. Further work could combine cyclotomic reduction and Fourier-support constraints in these ranges, but no assertion of existence or nonexistence is made for them here.
\noindent\textbf{Data and code availability.} The fixed verification archive is the English supplementary material V1.0.0, containing auxiliary proofs, exact verification programs, fixed inputs, parameter lists, execution logs and a SHA-256 checksum table. It is cited by the Zenodo concept DOI\cite{Supp}. All 41 prime pairs in the second-modulus check for order 400 were rerun using the original program and fixed inputs from the public supplement; the results agree exactly with the public reference output. The exact archived version is available at \href{https://doi.org/10.5281/zenodo.25891324}{10.5281/zenodo.25891324}.

\end{document}